\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1.05in,top=1in,bottom=1.1in,footskip=.45in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{libertinus-type1}
\usepackage[libertinus]{newtxmath} 
\usepackage{microtype}

\usepackage{graphicx,booktabs,tikz,caption,enumitem}

\usepackage{titlesec}

\usepackage{thm-restate}
\usepackage[backend=biber,style=alphabetic,maxbibnames=99,maxalphanames=4,minalphanames=3]{biblatex}
\usepackage{hyperref}
\usepackage{cleveref}

\newcommand{\QMA}{\textup{QMA}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\s}{\mathbf s}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ket}[1]{\lvert #1\rangle}

\definecolor{ink}{HTML}{1E2938}
\definecolor{sea}{HTML}{08676B}
\definecolor{rust}{HTML}{BD4C12}
\definecolor{slate}{HTML}{415366}
\definecolor{cloud}{HTML}{EDF5F5}
\definecolor{mist}{HTML}{B9D2D7}
\definecolor{greybox}{HTML}{526678}
\definecolor{purple}{HTML}{693B94}

\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{problem}{Problem}
\crefname{problem}{problem}{problems}
\Crefname{problem}{Problem}{Problems}

\titleformat{\section}{\Large\bfseries}{\thesection}{.7em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{.7em}{}
\titleformat{\paragraph}[runin]{\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{3.2ex plus 1ex minus .2ex}{1.5ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2.8ex plus .8ex minus .2ex}{1.1ex plus .2ex}
\titlespacing*{\paragraph}{0pt}{2ex plus .6ex minus .2ex}{.8em}
\setlist{itemsep=.35ex,topsep=.7ex}
\setlist[enumerate,1]{leftmargin=2.9em}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,
  pdftitle={QMA-completeness of unit-weight Quantum Max Cut on the triangular lattice}}

\newcommand{\affil}[1]{\textsuperscript{\normalfont #1}}
\makeatletter
\newcommand{\affiliations}[1]{\gdef\@affiliations{#1}}
\affiliations{}
\renewcommand{\@maketitle}{%
  \null\vskip 1.5em
  \begin{center}
    {\LARGE\bfseries\@title\par}%
    \ifx\@author\@empty\else\vskip 1em{\large\lineskip.5em
      \begin{tabular}[t]{c}\@author\end{tabular}\par}\fi
    \ifx\@affiliations\@empty\else\vskip .7em{\small\@affiliations\par}\fi
    \ifx\@date\@empty\else\vskip .6em{\small\@date\par}\fi
  \end{center}\par\vskip .8em}
\makeatother
\renewenvironment{abstract}
  {\begin{center}\bfseries\abstractname\end{center}%
   \vspace{-.6em}\list{}{\leftmargin=2.2em\rightmargin=\leftmargin}\item\relax\small}
  {\endlist\vspace{.4em}}

\allowdisplaybreaks[1]
\title{QMA-completeness of unit-weight Quantum Max Cut\\on the triangular lattice\thanks{This manuscript presents a preliminary version of our results. We are currently preparing an updated version with a clearer exposition of the proof and the underlying ideas.}}

\author{Sevag Gharibian\affil{1} \qquad Carsten Hecht\affil{2} \qquad Chaithanya Rayudu\affil{3}\\
  Dorian Rudolph\affil{1} \qquad Jun Takahashi\affil{4}}
\affiliations{%
  \affil{1}\,Department of Computer Science and Institute for Photonic Quantum Systems (PhoQS),\\
  Paderborn University, Germany\\
  \affil{2}\,Paderborn University, Germany\\
  \affil{3}\,University of Cambridge, UK\\
  \affil{4}\,Institute for Solid State Physics, University of Tokyo, Japan}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The quantum Heisenberg anti-ferromagnet, also known as Quantum Max Cut (QMC), is a canonical Hamiltonian used to model magnetism. Estimating its ground state energy is known to be QMA-hard, even on a triangular lattice, as long as one makes the assumption of varying weights on interaction terms/edges. This assumption, however, is highly non-physical ---  when one refers to ``the anti-ferromagnet'', one typically means with unit weights. We show essentially the strongest hardness result possible: QMC remains QMA-hard even with  unit weights on (a degree-3 induced subgraph of) the triangular lattice. The degree is optimal, in that unit-weight QMC on degree-$2$ graphs is not QMA-hard unless the Polynomial Hierarchy collapses. The construction itself is relatively simple; the challenge is in the analysis. At its heart is a building  block consisting of a variable-length degree-$3$ chain of ``diamonds'', whose spectral gap is bounded using an analysis similar to the recent proof of the Haldane conjecture.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Max Cut problem is a canonical NP-complete problem~\cite{Karp}, which roughly asks: \emph{Given an undirected graph, how close to bipartite is it?} More formally, given an undirected graph, one aims to color its vertices with two colors so as to maximize the number of cut edges, meaning edges whose endpoints receive different colors. Despite its NP-completeness, Max Cut \emph{can} be solved in polynomial time on \emph{planar} graphs~\cite{Hadlock}. Here, we will show that if one considers the physically motivated quantum generalization of Max Cut, dubbed Quantum Max Cut (QMC)~\cite{GP}, the picture changes dramatically, even on arguably among the ``simplest'' families of planar graphs. 

To begin, recall that a classical edge $ij$ (meaning a Max Cut constraint) contributes $(1-Z_iZ_j)/2$ to the cut, where $Z_i,Z_j\in\{1,-1\}$ denote the endpoint colors. In \emph{Quantum Max Cut}, one rewards disagreement along each of the three Pauli axes. With a convenient normalization, the resulting operator on an edge is
\[
 q_{ij}=\frac{I-X_iX_j-Y_iY_j-Z_iZ_j}{4}
        =\ket{\psi^-}\!\langle\psi^-|_{ij},
 \quad\text{where}\quad \ket{\psi^-}:=\frac{\ket{01}-\ket{10}}{\sqrt 2}.
\]
Thus, a single edge is easily satisfied by placing its endpoints in a singlet, $\ket{\psi^-}$, but multiple edges connected together can no longer be simultaneously satisfied due to monogamy of entanglement. This model, or more accurately its ``flipped'' version, the Heisenberg anti-ferromagnet (AFHM)\footnote{In the AFHM, clauses are of form $X_iX_j-Y_iY_j-Z_iZ_j$, and one aims to \emph{minimize} the overlap with each clause, rather than maximize as in QMC. Note that in terms of additive approximations, QMC and AFHM are equivalent in complexity. In terms of \emph{relative} approximations, which is not our focus here, they are not necessarily the same.}, has been used in modeling magnetism for almost a century~\cite{betheZurTheorieMetalle1931}, and is notoriously difficult to solve. Indeed, \emph{if one allows weights} $w_{ij}$ on each edge $q_{ij}$, then on general graphs the model was first shown\footnote{Quantum Merlin Arthur (QMA) is a quantum generalization of NP with a quantum proof and quantum verifier.} QMA-complete by Cubitt and Montanaro~\cite{cubittComplexityClassificationLocal2016}. These first results were computationally strong, but unphysical in that when one refers to the ``Heisenberg antiferromagnet'', one typically means with unit weights on a constant-degree lattice-type interaction graph. Towards this goal, Piddock and Montanaro~\cite{PM} first improved~\cite{cubittComplexityClassificationLocal2016} by showing QMA-completeness with only positive weights $w_{ij}>0$, and Piddock~\cite[Theorem~4.16]{Piddock} subsequently improved the choice of graph down to a triangular lattice (i.e. of degree at most $6$). However, the main question remained open~\cite{gharibianGuestColumn72024}: \emph{Is QMC with unit weights on a constant-degree lattice, i.e. the Heisenberg anti-ferromagnet, QMA-hard?}

\paragraph{Our result.}
We answer this question positively in essentially the strongest manner possible: QMC with unit weights is QMA-hard, even on a degree-$3$ induced subgraph of the triangular lattice. The degree is optimal, in that unit-weight QMC on graphs of maximum degree $2$ is not QMA-hard unless the Polynomial Hierarchy collapses (see remark (2) below).

To state the result formally, for a graph $G=(V,E)$ define the AFHM Hamiltonian
\[
 H(G)=\sum_{ij\in E}(X_iX_j+Y_iY_j+Z_iZ_j).
\]
The optimum quantum cut value (i.e. optimal value for QMC) is then $(|E|-\lambda_{\min}(H(G)))/4$.

\begin{problem}[Unit-weight Quantum Max Cut on Triangular Lattice]\label{prob:qmc}
Given a finite list of triangular-lattice sites inducing a graph $G$ of maximum degree at most three, and rational numbers $a<b$ with $b-a\ge 1/\poly(|V|)$, distinguish the following cases, promised that one holds.
\begin{enumerate}
\item[\textup{YES.}] $\lambda_{\min}(H(G))\le a$.
\item[\textup{NO.}] $\lambda_{\min}(H(G))\ge b$.
\end{enumerate}
\end{problem}

\begin{restatable}{theorem}{mainresult}\label{thm:main}
\Cref{prob:qmc} is \QMA-complete under deterministic polynomial-time many-one reductions.
\end{restatable}
\noindent 
Remarks: (1) All edges in \Cref{prob:qmc} have weight $1$, so the only input is a subset of the vertices of the triangular lattice between which interaction terms are to be placed. In other words, the problem is essentially graph theoretic. (2) Degree $3$ is optimal unless the Polynomial Hierarchy collapses. Indeed, a graph of maximum degree $2$ is a disjoint union of paths and cycles, and its ground energy is the sum of the ground energies of its components. With unit weights, each component is determined by its type and its length. A polynomial-size advice string can therefore list the ground energies of all paths and cycles on at most $n$ vertices to polynomially many bits, which places the problem in P/poly. If it were QMA-hard, or even just NP-hard, then NP would be contained in P/poly and the Polynomial Hierarchy would collapse~\cite{karpConnectionsNonuniformUniform1980}. (3) A formal proof of \Cref{thm:main} in Lean~4 is available at~\cite{Lean}.

\paragraph{Techniques.} One of the main challenges of this work is that, in contrast to e.g. Cao and Nagaj~\cite{caoPerturbativeGadgetsStrong2015} (see Related work on QMC below for more details), which shows how to generally trade strong perturbation theory interactions in local Hamiltonians for weak interactions, our goal here is to capture specifically the (1) QMC constraint with (2) exactly unit weights and (3) on a degree-$3$ graph. To our knowledge, \cite{caoPerturbativeGadgetsStrong2015} does not allow any of (1), (2), or (3), and for (3) in particular requires interaction graphs of \emph{polynomial} degree for QMA-hardness\footnote{More precisely, in~\cite{caoPerturbativeGadgetsStrong2015} the number of auxiliary qubits and the number of interactions per qubit grow polynomially in $1/\eps$, where $\eps$ is the desired precision. Since QMA-hardness requires $\eps=1/\poly(n)$, the degree grows polynomially in the system size.}. Polynomial degree interaction graphs are typically not physically motivated. Our construction is relatively simple to describe, and achieves (1), (2), and (3).


\begin{figure}[tp]
\centering
\resizebox{.86\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round]
\foreach \a/\b in {0/1.35,4.11/5.55,8.31/9.75,12.51/13.86}{\draw[rust,very thick] (\a,0)--(\b,0);}
\foreach \x/\n in {1.35/1,5.55/2,9.75/3}{
\draw[ink,thick,fill=sea!8](\x,0)--++(1.38,.8)--++(1.38,-.8)--++(-1.38,-.8)--cycle;
\draw[sea,very thick](\x+1.38,.8)--++(0,-1.6);
\foreach \a/\b in {0/0,1.38/.8,1.38/-.8,2.76/0}{\fill[ink](\x+\a,\b)circle(2.4pt);}
\ifnum\n=1
\node[above] at (\x+1.38,.86){$A$};
\node[below] at (\x+1.38,-.86){$B$};
\node[below left] at (\x,0){$C$};
\node[below right] at (\x+2.76,0){$D$};
\fi}
\foreach \x/\lab in {0/u,13.86/v}{\fill[rust](\x,0)circle(4pt) node[below=5pt]{$\lab$};}
\end{tikzpicture}%
}
\caption{A wire of three diamonds between two endpoint qubits $u$ and $v$, called \emph{centers}. The two triangles in each diamond share the edge $AB$. The orange edges are connectors. Every edge has weight one.}\label{fig:wire}
\end{figure}

Our starting point is the weighted triangular-lattice problem of~\cite{Piddock}. After rescaling and rounding, we may assume that the weights are polynomially bounded nonnegative integers. Our basic building block is the diamond wire in \Cref{fig:wire}, which at low energies acts like a single interaction between its two ends. To simulate a weight of, say, three, we would like to use three wires between distinct pairs of qubits. The difficulty is that all three qubits on either side must act as the \emph{same} logical qubit.\\

\vspace{-1mm}
\noindent \emph{Encoding a qubit.}
Each vertex of the weighted source graph is replaced by two paths $A$ and $B$, shown in \Cref{fig:paths}. The vertices of a path are qubits, namely the centers of \Cref{fig:wire}, and its edges are wires. The path $A$ has $s$ qubits and $B$ has $s-1$, where $s$ is a large integer, chosen in \Cref{sec:construction} to leave room for all contacts. One more edge, drawn in orange, joins the first qubits of the two paths. For now we treat every edge as a single Heisenberg interaction whose sign and strength we can choose; how a wire supplies these is explained below. The edges inside the paths are the strongest and negative, hence ferromagnetic. The orange edge is weaker and positive. The contacts to other vertices, introduced below, are the weakest and positive.

The logical qubit is not any single one of these qubits. Ferromagnetic edges favor symmetric states, so at low energies each path behaves like one large spin: $A$ has spin $s/2$ and $B$ has spin $(s-1)/2$. The orange edge is antiferromagnetic and selects the smallest possible total spin of the two. Because the two spins differ by exactly $1/2$, this smallest total spin is $1/2$ and occurs exactly once. The resulting two-dimensional space, spread over all qubits of $A$ and $B$, is the logical qubit. This is why $B$ has one qubit fewer than $A$: with equal lengths the smallest total spin would be zero, a singlet, which is one-dimensional and encodes nothing.

By symmetry, every qubit of $A$ acts on the logical qubit in the same way, as a fixed multiple of its spin operators. An edge attached to any qubit of $A$ therefore couples to the logical qubit in the same way. Three contacts of the weakest strength, joining three distinct interior qubits of $A$ to three distinct interior qubits of the longer path of the neighboring vertex, thus realize a weight of three while keeping the degree at most three (\Cref{fig:paths}).

To accommodate all six possible neighbors, we bend each pair of paths into nested hexagons (\Cref{fig:tiles}). Each side of the outer hexagon then faces one neighbor on the triangular lattice.\\

\begin{figure}[tbp]
\centering
\resizebox{.76\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round]
\draw[rust,ultra thick](0,0)--(0,-1.65);
\foreach \i in {3,4,5}{\draw[purple,very thick] (1.2*\i,0)--++(0,1) ;}
\foreach \y/\last/\name in {0/9/A,-1.65/8/B}{
\draw[sea,ultra thick] (0,\y)--(1.2*\last,\y);
\foreach \i in {0,...,\last}{\fill[ink] (1.2*\i,\y)circle(3pt);}
\node[anchor=east] at (-.3,\y){$\name$};}
\node[anchor=west,rust] at (.24,-.82){$J$};
\node[purple] at (4.8,1.38){Contacts to another encoding};
\node[sea] at (8.4,.53){$s$ centers};
\node[sea] at (7.5,-2.14){$s-1$ centers};
\end{tikzpicture}%
}
\caption{Encoding one qubit by two paths $A$ and $B$ of $s$ and $s-1$ centers. Each dot represents a center and each line a wire as in \Cref{fig:wire}. The orange link couples the first sites of the two paths, and the logical qubit is carried by the two paths together. The three purple contacts, attached to three distinct sites on $A$, lead to another encoding and give an edge of weight three. The path lengths are schematic.}\label{fig:paths}
\end{figure}

\vspace{-1mm}
\noindent\emph{Obtaining three strengths from one.}
Where do the different signs and strengths come from? We replace each edge of the preceding construction by a \emph{wire} of $m$ diamonds, as in \Cref{fig:wire}. We show that its effective coupling has sign $(-1)^m$ and magnitude roughly $\rho^m$ for some $0<\rho<1$ common to all wires. Thus, adding one diamond flips the sign, while adding an even number of diamonds weakens the coupling without changing its sign, which lets us separate the energy scales. We use lengths logarithmic in the size of the construction, so the weakest coupling is still bounded below by an inverse polynomial. The geometry allows us to vary the number of diamonds while holding both endpoints fixed.\\

\vspace{-1mm}
\noindent\emph{Why is it difficult to analyze a wire?}
There are two distinct issues. First, showing that the ends of a long wire have exponentially little influence on each other gives only an \emph{upper} bound on the coupling. For the reduction we also need a lower bound. Indeed, a wire with zero coupling would satisfy the upper bound perfectly. To obtain the lower bound we close the wire into a ring, where a difference of two traces can be written as a sum of nonnegative terms. We then compare this sum to the singlet--triplet splitting of the open wire with a qubit attached at each end. The key is to make the comparison with the endpoint interactions present in only a few factors of a product expansion. This limits the loss in passing from the ring to the open wire.

Second, two wires may share an endpoint. Even a precise analysis of each wire in isolation leaves open how large the additional interactions can be when we join many wires. We expand the network according to the set of wires on which the two ends remain correlated. Rotation symmetry forces every nonscalar term to involve the part of a wire that contributes to the singlet--triplet splitting. Terms involving several wires incur a further exponential suppression. For the scalar term we use a separate expansion over connected sets of wires, which allows us to compute the shift needed for the decision thresholds.

\paragraph{Related work on Quantum Max Cut.}
QMC (equivalently AFHM) has long been studied in the physics literature, e.g. in Bethe's 1931 paper~\cite{betheZurTheorieMetalle1931} which gives the ``Bethe ansatz'' for solving the 1D case. Mirroring the role of Max Cut's central position in approximation algorithms research, Gharibian and Parekh~\cite{GP} proposed Quantum Max Cut as a quantum Hamiltonian testbed for approximation algorithms development. Both its exact and its approximate versions have since received much attention.\\

\vspace{-1mm}
\noindent\emph{Exact complexity.}
With weights of either sign, QMA-completeness follows from the classification of Cubitt and Montanaro~\cite{cubittComplexityClassificationLocal2016} and, as discussed above, positive weights already suffice, even on the triangular lattice~\cite{PM,Piddock}. On bipartite graphs with positive weights, in contrast, a local change of basis makes the Hamiltonian stoquastic, which places the problem in StoqMA~\cite{cubittComplexityClassificationLocal2016,PM}. Recent work based on Lee--Yang zero-freeness improves this upper bound to BQP~\cite{BGLW,RT}, and Chen and Liu~\cite{CL} have since given a classical randomized algorithm that approximates the optimal value to relative error $\eps$ in time polynomial in the input size and $1/\eps$ on every bipartite graph, which places the problem in BPP. Earlier classical algorithms covered restricted families, such as star-like graphs~\cite{TSC} and dense balanced expanders~\cite{WJK}. The QMA-hardness results above use weights that grow with the system size. Cao and Nagaj~\cite{caoPerturbativeGadgetsStrong2015} showed how to avoid strong interactions in perturbative gadgets by simulating a strong interaction with many weak ones. This does not give what we need, for two reasons. First, their gadgets introduce interactions of a different type on auxiliary qubits, so they do not yield hardness for a single fixed interaction such as the unit-weight Heisenberg model. Second, and crucially, both the number of auxiliary qubits and the number of interactions per qubit grow polynomially in the inverse of the desired precision. The resulting interaction graphs therefore have unbounded degree, whereas \Cref{thm:main} requires maximum degree three. For unit weights, apart from the concurrent work discussed below, we know only of NP-hardness results: optimizing over product states is NP-complete~\cite{KPTWY}, and approximating the optimum within some constant factor is NP-hard even on graphs of bounded degree~\cite{PidNP}. Whether unit weights still give QMA-hardness was left open~\cite{gharibianGuestColumn72024}. \Cref{thm:main} shows that they do, even on the triangular lattice.\\

\vspace{-1mm}
\noindent\emph{Approximation.}
Here one maximizes $\sum_{ij\in E}w_{ij}q_{ij}$ with $w_{ij}\ge0$. On a single edge a product state earns at most half of the optimum. Gharibian and Parekh~\cite{GP} gave a $0.498$-approximation using product states, and Parekh and Thompson~\cite{PT22} reached $1/2$, which is optimal for this ansatz. Anshu, Gosset and Morenz~\cite{AGM} used entangled states to go beyond $1/2$. Later improvements came from higher levels of the quantum Lasserre hierarchy~\cite{PT21}, from variational circuits~\cite{Lee} and from matchings~\cite{LP,GSS,ALMPS}. The best ratio currently known is $0.614$, obtained by combining an eigenvalue bound of Bakshi et al.~\cite{BBKL} with algorithms of Apte, Parekh and Sud~\cite{APS}. Triangle-free and bipartite graphs have also been treated separately~\cite{King,GSS}, with a ratio of $0.816$ in the bipartite case. On the other side, assuming the Unique Games Conjecture, it is NP-hard to achieve a ratio above roughly $0.956$. Hwang et al.~\cite{HNPTW} showed this under a conjectured vector-valued Borell inequality, and Heilman~\cite{Heilman} has recently announced a proof that assumes only the Unique Games Conjecture.\\

\vspace{-1mm}
\noindent\emph{Relaxations and exact solutions.}
Other work develops semidefinite hierarchies adapted to the $\mathrm{SU}(2)$ symmetry and identifies families of graphs for which the optimum can be computed exactly~\cite{Watts,TRZ}.

\paragraph{Concurrent work.}
In concurrent and independent work, Grinko~\cite{Grinko} also proves that unit-weight Quantum Max Cut is QMA-complete. The two results concern different graphs. Grinko's hardness result holds on triangle-free graphs supplied with a proper three-coloring, with an explicit promise gap of $1/(14N)$ on $N$ vertices. The maximum degree of these graphs grows with $N$, and hardness on graphs of bounded degree is left as an open question. \Cref{thm:main} answers this question in the affirmative, with maximum degree three and on induced subgraphs of the triangular lattice, which are in particular planar and three-colorable. On the other hand, our graphs contain triangles, so neither result implies the other.

The techniques also differ. Both proofs round the weights to integers and realize each unit of weight by a separate gadget that induces a weak interaction. Grinko's gadget is a complete bipartite graph $K_{s,s}$ with one edge removed. It induces a coupling of order $1/s$ because the relevant excitations cost energy of order $s$, which relies on vertices of degree about $s$. The analysis turns second-order perturbation theory into an operator inequality for each gadget. Our diamond wires have constant degree, and their coupling instead decays exponentially with their length, so that logarithmic length suffices. In exchange, we must bound the coupling of a long chain from below as well as from above.

\paragraph{Use of generative AI.}
We used Astra~6.0 to develop the original QMA-hardness proof for unit-weight Quantum Max Cut on general graphs. With Astra~6.2 and Gemini Carbon, we extended the result to graphs of bounded degree and then to planar graphs of bounded degree. Using the same models, we established hardness on the triangular lattice, first for general subgraphs and then for induced subgraphs. With Astra~6.3, we refined the construction to simplify the analysis, arriving at the diamond wires presented here.

\paragraph{Organization.}
After the preliminaries, \Cref{sec:reduction} proves the main theorem assuming the wire estimate. Sections~\ref{sec:active}--\ref{sec:add} prove that estimate, first for a fixed number of centers, then for a single wire and finally for the full network. Appendix~\ref{sec:boot} proves a spectral gap used in that analysis, and Appendix~\ref{sec:routing} gives the lattice embedding.

\section{Preliminaries}\label{sec:prelim}

To use a wire as an adjustable edge, we need to describe its effect at low energies. We recall how to recognize an encoded qubit by its spin and how to bound the error of restricting to a low-energy space. We then state the wire estimate.

\paragraph{Notation.}
We identify the triangular lattice with $\mathbb Z^2$. Two sites are adjacent if their difference is one of $\pm(1,0)$, $\pm(0,1)$, or $\pm(1,-1)$. We write $E(H)=\lambda_{\min}(H)$ and use \emph{spin units} throughout the proof, i.e.,
\[
 \s_i=(X_i,Y_i,Z_i)/2,\qquad H=H(G)/4=\sum_{ij\in E(G)}\s_i\cdot\s_j.
\]
We write $\|\cdot\|$, $\|\cdot\|_1$ and $\|\cdot\|_{\HS}$ for the operator, trace and Hilbert--Schmidt norms, respectively. All logarithms are natural unless indicated otherwise.

\paragraph{Spin addition.}

For a group of qubits write $\mathbf S=\sum_i\s_i$. A spin-$j$ space is one copy of the $(2j+1)$-dimensional representation of simultaneous qubit rotations. It has $\mathbf S^2=j(j+1)I$ and $S^z$ eigenvalues $-j,-j+1,\ldots,j$. One such copy is called a multiplet. We use the spin addition rule
\[
 j_1\otimes j_2=\bigoplus_{j=|j_1-j_2|}^{j_1+j_2}j,\qquad
 2\mathbf A\cdot\mathbf B=(\mathbf A+\mathbf B)^2-\mathbf A^2-\mathbf B^2 .
\]
Two qubits give a spin-zero singlet and a spin-one triplet. Their respective eigenvalues of $\s_i\cdot\s_j$ are $-3/4$ and $1/4$. Thus
\[
 \s_i\cdot\s_j=\tfrac12\mathrm{Swap}_{ij}-\tfrac14I,\qquad
 q_{ij}=\tfrac14I-\s_i\cdot\s_j .
\]
Positive coefficients favor the singlet and negative coefficients favor the triplet. All our dot products commute with simultaneous rotations, so they preserve total spin and its $z$ component, called magnetization. Each eigenvalue in the spin-$j$ sector occurs for all $2j+1$ magnetizations. When there are several copies of a spin, a rotation-invariant operator acts as identity on the spin coordinates times an arbitrary matrix on the copy labels, by Schur's lemma.

We use one other consequence of rotation symmetry repeatedly. If three operators on an encoded qubit transform as the three spin components under rotations, they equal $\alpha\mathbf S$ for some scalar $\alpha$. Indeed a half-turn about $x$ fixes the first operator and a half-turn about $y$ negates it, so its Pauli expansion contains only $X$. Rotations permuting the axes force the same coefficient for $Y$ and $Z$.

\paragraph{Eigenvalue estimates.} For eigenvalues ordered nondecreasingly with multiplicity, the gap above the lowest $k$ states is $\lambda_{k+1}-\lambda_k$. We use the variational formula for ordered eigenvalues,
\[
 \lambda_k(H)=\min_{\dim V=k}\ \max_{\psi\in V,\ \norm\psi=1}\langle\psi,H\psi\rangle .
\]
In particular $|\lambda_k(H+V)-\lambda_k(H)|\le\norm V$ for any Hermitian perturbation $V$.

For the reduction we will need the following elementary estimate twice. It bounds the error incurred by restricting a perturbation to the ground space of a gapped Hamiltonian.

\begin{lemma}[Projection bound]\label{lem:projection}
Let $H_0$ have ground energy zero, ground space projector $P$ and gap $g>0$. If $V$ is Hermitian with $v=\|V\|<g/2$ and $\mu$ is the smallest eigenvalue of $PVP$ on the range of $P$, then
\[
 \mu-\frac{v^2}{g-2v}\le E(H_0+V)\le\mu.
\]
\end{lemma}
\begin{proof}
A minimizing vector for the restriction gives the upper bound. For the lower bound write $z=\|(I-P)\psi\|$ for a unit vector $\psi$. Since $|\mu|\le v$, we have

\[
 \langle H_0+V\rangle_\psi
 \ge gz^2+(1-z^2)\mu-vz^2-2vz
 \ge\mu+(g-2v)z^2-2vz .
\]

Minimizing over $z$ proves the claim.
\end{proof}

\subsection{Diamond wires}\label{sec:wire}

Call the endpoint qubits in \Cref{fig:wire} \emph{centers}. We want to replace each wire by a coupling between its centers, even when several wires meet. \Cref{lem:wire} shows that the length and the two endpoint degrees suffice to determine this coupling.

\begin{definition}[Diamond wire]
A \emph{diamond} is the graph on vertices $A,B,C,D$ with edges $AB,AC,BC,AD,BD$. We call $AB$ the diagonal and $C,D$ the tips. A wire of length $m$ between two centers $u,v$ consists of $m$ disjoint diamonds and the additional edges
\[
 uC_1,\qquad D_iC_{i+1}\quad(1\le i<m),\qquad D_mv.
\]
We call these $m+1$ edges the connectors. Distinct wires may share centers but have disjoint interiors.
\end{definition}

Thus each wire adds $4m$ qubits and $6m+1$ edges. Every new qubit has degree three, so the degrees of the centers determine whether the graph satisfies our degree bound. At this point we work with abstract graphs. We address the induced subgraph requirement separately in Appendix~\ref{sec:routing}.

\begin{lemma}[Wire estimate]\label{lem:wire}
There are constants $C_0,d>0$ and $0<r_-<r_+<1$ with the following property. Let $G_0$ be a simple graph on $N$ centers with degrees $d_i\in\{1,2,3\}$. Replace each edge $ij$ by a wire of length $m_{ij}\in[L,2L]$, where $L\ge C_0\log(N+2)$, and let $H$ be the resulting Hamiltonian in spin units. There is a common $\rho=\rho_L\in[r_-,r_+]$, a shift $z$ and coefficients $J_{ij}=J(m_{ij},d_i,d_j)$ such that
\begin{gather}
 J_{ij}=(-1)^{m_{ij}}\rho^{m_{ij}} e^{O(\sqrt L)},\label{eq:wire-strength}\\
 \left|E(H)-z-E\left(\sum_{ij\in E(G_0)}J_{ij}\s_i\cdot\s_j\right)\right|
 \le e^{-dL}\rho^L .\label{eq:wire-error}
\end{gather}
The exponent in \eqref{eq:wire-strength} is uniform over the allowed lengths and degrees. For $L=O(\log N)$ the shift and all coefficients can be computed to any inverse-polynomial precision in deterministic polynomial time.
\end{lemma}

The factor $e^{O(\sqrt L)}$ in \eqref{eq:wire-strength} suffices to separate three strengths because we compute the actual couplings when setting the thresholds. The additive error in \eqref{eq:wire-error} covers the \emph{whole graph}. We keep all three lengths close enough to $L$ that this error is smaller than the weakest interaction.

\section{QMA-completeness of unit-weight Quantum Max Cut}\label{sec:reduction}

Assuming \Cref{lem:wire}, we can encode a qubit with many places to attach wires. An integer edge weight will count how many wires join two such encodings. We prove the wire estimate in Sections~\ref{sec:active}--\ref{sec:add}.

\mainresult*

\paragraph{Containment in QMA.}
Let $M=|E(G)|>0$, and let $M'$ be the smallest power of two at least $M$. The verifier receives one qubit per vertex and chooses a uniformly random index in $\{1,\ldots,M'\}$. It rejects indices larger than $M$. Otherwise it measures the corresponding singlet projector and accepts on outcome one. The maximum acceptance probability is

\[
 \frac{\lambda_{\max}(\sum q_{ij})}{M'}=\frac{M/4-E(H)}{M'}.
\]
The promise gap is at least $(b-a)/(4M')$, so standard QMA amplification applies. An empty graph has energy zero.

\subsection{Construction}\label{sec:construction}

Three wires would already exhaust the degree of one center. We therefore round weights to integer counts and spread the corresponding contacts along a path of centers (\Cref{fig:tiles}). We use three wire lengths to distinguish the roles of the edges.

\paragraph{Integer weights.}
Our source problem is to estimate the ground energy of the antiferromagnetic Heisenberg Hamiltonian on the triangular lattice with nonnegative, polynomially bounded weights. This problem is QMA-complete~\cite[Theorem~4.16]{Piddock}. Write $w_e$ for the weights in spin units, $M$ for the number of source edges, and $\Delta$ for the promise gap. Multiply the weights and thresholds by $c=\lceil 10(M+1)/\Delta\rceil$ and round each $cw_e$ to the nearest integer $k_e$. The change due to rounding has norm at most

\[
 \sum_e |k_e-cw_e|\,\norm{\s_i\cdot\s_j}\le 3M/8 .
\]
Raise the scaled YES threshold by this amount and lower the scaled NO threshold by the same amount. The resulting integer instance $H_*=\sum_e k_e\s_i\cdot\s_j$ has gap $b_*-a_*\ge c\Delta-3M/4>1$. The integers are polynomially bounded. Trivial thresholds outside the spectral range can be handled directly.

\paragraph{The graph on the centers.}
Set $q=12+\max(\{0\}\cup\{k_e\})$ and $s=6q-5$. At each source vertex place two paths $A,B$ on $s,s-1$ centers, respectively, and link their first sites. For each source edge $e$ place $k_e$ contacts between distinct pairs of facing interior sites of the longer paths, as in \Cref{fig:tiles}. The six sides of a hexagon accommodate the six possible directions of a source edge. No center participates in two contacts. Write $N$ for the total number of centers.

\begin{figure}[tbp]
\centering
\resizebox{.65\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round,scale=0.82]
\draw[sea,thick] (-0.1019,-0.5886)--(-0.1068,-0.3279)--(-0.1117,-0.0673)--(-0.1165,0.1934)--(-0.1214,0.4540)--(-0.1262,0.7147)--(-0.1311,0.9753)--(-0.1359,1.2360)--(-0.1408,1.4966)--(-0.1456,1.7573)--(-0.1505,2.0179)--(-0.3786,2.1440)--(-0.6068,2.2702)--(-0.8350,2.3963)--(-1.0631,2.5224)--(-1.2913,2.6485)--(-1.5194,2.7746)--(-1.7476,2.9008)--(-1.9757,3.0269)--(-2.2039,3.1530)--(-2.4320,3.2791)--(-2.6602,3.4052)--(-2.8883,3.5314)--(-3.1165,3.6575)--(-3.3447,3.7836)--(-3.5728,3.9097)--(-3.7961,3.7752)--(-4.0194,3.6407)--(-4.2427,3.5061)--(-4.4660,3.3716)--(-4.6893,3.2371)--(-4.9126,3.1026)--(-5.1359,2.9680)--(-5.3592,2.8335)--(-5.5825,2.6990)--(-5.8058,2.5644)--(-6.0291,2.4299)--(-6.2524,2.2954)--(-6.4757,2.1609)--(-6.6990,2.0263)--(-6.9223,1.8918)--(-6.9175,1.6312)--(-6.9126,1.3705)--(-6.9078,1.1099)--(-6.9029,0.8492)--(-6.8981,0.5886)--(-6.8932,0.3279)--(-6.8883,0.0673)--(-6.8835,-0.1934)--(-6.8786,-0.4540)--(-6.8738,-0.7147)--(-6.8689,-0.9753)--(-6.8641,-1.2360)--(-6.8592,-1.4966)--(-6.8544,-1.7573)--(-6.8495,-2.0179)--(-6.6214,-2.1440)--(-6.3932,-2.2702)--(-6.1650,-2.3963)--(-5.9369,-2.5224)--(-5.7087,-2.6485)--(-5.4806,-2.7746)--(-5.2524,-2.9008)--(-5.0243,-3.0269)--(-4.7961,-3.1530)--(-4.5680,-3.2791)--(-4.3398,-3.4052)--(-4.1117,-3.5314)--(-3.8835,-3.6575)--(-3.6553,-3.7836)--(-3.4272,-3.9097)--(-3.2039,-3.7752)--(-2.9806,-3.6407)--(-2.7573,-3.5061)--(-2.5340,-3.3716)--(-2.3107,-3.2371)--(-2.0874,-3.1026)--(-1.8641,-2.9680)--(-1.6408,-2.8335)--(-1.4175,-2.6990)--(-1.1942,-2.5644)--(-0.9709,-2.4299)--(-0.7476,-2.2954)--(-0.5243,-2.1609)--(-0.3010,-2.0263);
\fill[sea] (-0.1019,-0.5886) circle(1.12pt);
\fill[sea] (-0.1068,-0.3279) circle(1.12pt);
\fill[sea] (-0.1117,-0.0673) circle(1.12pt);
\fill[sea] (-0.1165,0.1934) circle(1.12pt);
\fill[sea] (-0.1214,0.4540) circle(1.12pt);
\fill[sea] (-0.1262,0.7147) circle(1.12pt);
\fill[sea] (-0.1311,0.9753) circle(1.12pt);
\fill[sea] (-0.1359,1.2360) circle(1.12pt);
\fill[sea] (-0.1408,1.4966) circle(1.12pt);
\fill[sea] (-0.1456,1.7573) circle(1.12pt);
\fill[sea] (-0.1505,2.0179) circle(1.12pt);
\fill[sea] (-0.3786,2.1440) circle(1.12pt);
\fill[sea] (-0.6068,2.2702) circle(1.12pt);
\fill[sea] (-0.8350,2.3963) circle(1.12pt);
\fill[sea] (-1.0631,2.5224) circle(1.12pt);
\fill[sea] (-1.2913,2.6485) circle(1.12pt);
\fill[sea] (-1.5194,2.7746) circle(1.12pt);
\fill[sea] (-1.7476,2.9008) circle(1.12pt);
\fill[sea] (-1.9757,3.0269) circle(1.12pt);
\fill[sea] (-2.2039,3.1530) circle(1.12pt);
\fill[sea] (-2.4320,3.2791) circle(1.12pt);
\fill[sea] (-2.6602,3.4052) circle(1.12pt);
\fill[sea] (-2.8883,3.5314) circle(1.12pt);
\fill[sea] (-3.1165,3.6575) circle(1.12pt);
\fill[sea] (-3.3447,3.7836) circle(1.12pt);
\fill[sea] (-3.5728,3.9097) circle(1.12pt);
\fill[sea] (-3.7961,3.7752) circle(1.12pt);
\fill[sea] (-4.0194,3.6407) circle(1.12pt);
\fill[sea] (-4.2427,3.5061) circle(1.12pt);
\fill[sea] (-4.4660,3.3716) circle(1.12pt);
\fill[sea] (-4.6893,3.2371) circle(1.12pt);
\fill[sea] (-4.9126,3.1026) circle(1.12pt);
\fill[sea] (-5.1359,2.9680) circle(1.12pt);
\fill[sea] (-5.3592,2.8335) circle(1.12pt);
\fill[sea] (-5.5825,2.6990) circle(1.12pt);
\fill[sea] (-5.8058,2.5644) circle(1.12pt);
\fill[sea] (-6.0291,2.4299) circle(1.12pt);
\fill[sea] (-6.2524,2.2954) circle(1.12pt);
\fill[sea] (-6.4757,2.1609) circle(1.12pt);
\fill[sea] (-6.6990,2.0263) circle(1.12pt);
\fill[sea] (-6.9223,1.8918) circle(1.12pt);
\fill[sea] (-6.9175,1.6312) circle(1.12pt);
\fill[sea] (-6.9126,1.3705) circle(1.12pt);
\fill[sea] (-6.9078,1.1099) circle(1.12pt);
\fill[sea] (-6.9029,0.8492) circle(1.12pt);
\fill[sea] (-6.8981,0.5886) circle(1.12pt);
\fill[sea] (-6.8932,0.3279) circle(1.12pt);
\fill[sea] (-6.8883,0.0673) circle(1.12pt);
\fill[sea] (-6.8835,-0.1934) circle(1.12pt);
\fill[sea] (-6.8786,-0.4540) circle(1.12pt);
\fill[sea] (-6.8738,-0.7147) circle(1.12pt);
\fill[sea] (-6.8689,-0.9753) circle(1.12pt);
\fill[sea] (-6.8641,-1.2360) circle(1.12pt);
\fill[sea] (-6.8592,-1.4966) circle(1.12pt);
\fill[sea] (-6.8544,-1.7573) circle(1.12pt);
\fill[sea] (-6.8495,-2.0179) circle(1.12pt);
\fill[sea] (-6.6214,-2.1440) circle(1.12pt);
\fill[sea] (-6.3932,-2.2702) circle(1.12pt);
\fill[sea] (-6.1650,-2.3963) circle(1.12pt);
\fill[sea] (-5.9369,-2.5224) circle(1.12pt);
\fill[sea] (-5.7087,-2.6485) circle(1.12pt);
\fill[sea] (-5.4806,-2.7746) circle(1.12pt);
\fill[sea] (-5.2524,-2.9008) circle(1.12pt);
\fill[sea] (-5.0243,-3.0269) circle(1.12pt);
\fill[sea] (-4.7961,-3.1530) circle(1.12pt);
\fill[sea] (-4.5680,-3.2791) circle(1.12pt);
\fill[sea] (-4.3398,-3.4052) circle(1.12pt);
\fill[sea] (-4.1117,-3.5314) circle(1.12pt);
\fill[sea] (-3.8835,-3.6575) circle(1.12pt);
\fill[sea] (-3.6553,-3.7836) circle(1.12pt);
\fill[sea] (-3.4272,-3.9097) circle(1.12pt);
\fill[sea] (-3.2039,-3.7752) circle(1.12pt);
\fill[sea] (-2.9806,-3.6407) circle(1.12pt);
\fill[sea] (-2.7573,-3.5061) circle(1.12pt);
\fill[sea] (-2.5340,-3.3716) circle(1.12pt);
\fill[sea] (-2.3107,-3.2371) circle(1.12pt);
\fill[sea] (-2.0874,-3.1026) circle(1.12pt);
\fill[sea] (-1.8641,-2.9680) circle(1.12pt);
\fill[sea] (-1.6408,-2.8335) circle(1.12pt);
\fill[sea] (-1.4175,-2.6990) circle(1.12pt);
\fill[sea] (-1.1942,-2.5644) circle(1.12pt);
\fill[sea] (-0.9709,-2.4299) circle(1.12pt);
\fill[sea] (-0.7476,-2.2954) circle(1.12pt);
\fill[sea] (-0.5243,-2.1609) circle(1.12pt);
\fill[sea] (-0.3010,-2.0263) circle(1.12pt);
\draw[ink,thick] (-0.3301,-0.4624)--(-0.3350,-0.2018)--(-0.3398,0.0589)--(-0.3447,0.3195)--(-0.3495,0.5802)--(-0.3544,0.8408)--(-0.3592,1.1014)--(-0.3641,1.3621)--(-0.3689,1.6227)--(-0.3738,1.8834)--(-0.6019,2.0095)--(-0.8301,2.1356)--(-1.0583,2.2618)--(-1.2864,2.3879)--(-1.5146,2.5140)--(-1.7427,2.6401)--(-1.9709,2.7662)--(-2.1990,2.8924)--(-2.4272,3.0185)--(-2.6553,3.1446)--(-2.8835,3.2707)--(-3.1117,3.3968)--(-3.3398,3.5230)--(-3.5680,3.6491)--(-3.7913,3.5145)--(-4.0146,3.3800)--(-4.2379,3.2455)--(-4.4612,3.1110)--(-4.6845,2.9764)--(-4.9078,2.8419)--(-5.1311,2.7074)--(-5.3544,2.5729)--(-5.5777,2.4383)--(-5.8010,2.3038)--(-6.0243,2.1693)--(-6.2476,2.0347)--(-6.4709,1.9002)--(-6.6942,1.7657)--(-6.6893,1.5050)--(-6.6845,1.2444)--(-6.6796,0.9837)--(-6.6748,0.7231)--(-6.6699,0.4624)--(-6.6650,0.2018)--(-6.6602,-0.0589)--(-6.6553,-0.3195)--(-6.6505,-0.5802)--(-6.6456,-0.8408)--(-6.6408,-1.1014)--(-6.6359,-1.3621)--(-6.6311,-1.6227)--(-6.6262,-1.8834)--(-6.3981,-2.0095)--(-6.1699,-2.1356)--(-5.9417,-2.2618)--(-5.7136,-2.3879)--(-5.4854,-2.5140)--(-5.2573,-2.6401)--(-5.0291,-2.7662)--(-4.8010,-2.8924)--(-4.5728,-3.0185)--(-4.3447,-3.1446)--(-4.1165,-3.2707)--(-3.8883,-3.3968)--(-3.6602,-3.5230)--(-3.4320,-3.6491)--(-3.2087,-3.5145)--(-2.9854,-3.3800)--(-2.7621,-3.2455)--(-2.5388,-3.1110)--(-2.3155,-2.9764)--(-2.0922,-2.8419)--(-1.8689,-2.7074)--(-1.6456,-2.5729)--(-1.4223,-2.4383)--(-1.1990,-2.3038)--(-0.9757,-2.1693)--(-0.7524,-2.0347)--(-0.5291,-1.9002)--(-0.3058,-1.7657)--(-0.3107,-1.5050)--(-0.3155,-1.2444)--(-0.3204,-0.9837)--(-0.3252,-0.7231);
\fill[ink] (-0.3301,-0.4624) circle(1.12pt);
\fill[ink] (-0.3350,-0.2018) circle(1.12pt);
\fill[ink] (-0.3398,0.0589) circle(1.12pt);
\fill[ink] (-0.3447,0.3195) circle(1.12pt);
\fill[ink] (-0.3495,0.5802) circle(1.12pt);
\fill[ink] (-0.3544,0.8408) circle(1.12pt);
\fill[ink] (-0.3592,1.1014) circle(1.12pt);
\fill[ink] (-0.3641,1.3621) circle(1.12pt);
\fill[ink] (-0.3689,1.6227) circle(1.12pt);
\fill[ink] (-0.3738,1.8834) circle(1.12pt);
\fill[ink] (-0.6019,2.0095) circle(1.12pt);
\fill[ink] (-0.8301,2.1356) circle(1.12pt);
\fill[ink] (-1.0583,2.2618) circle(1.12pt);
\fill[ink] (-1.2864,2.3879) circle(1.12pt);
\fill[ink] (-1.5146,2.5140) circle(1.12pt);
\fill[ink] (-1.7427,2.6401) circle(1.12pt);
\fill[ink] (-1.9709,2.7662) circle(1.12pt);
\fill[ink] (-2.1990,2.8924) circle(1.12pt);
\fill[ink] (-2.4272,3.0185) circle(1.12pt);
\fill[ink] (-2.6553,3.1446) circle(1.12pt);
\fill[ink] (-2.8835,3.2707) circle(1.12pt);
\fill[ink] (-3.1117,3.3968) circle(1.12pt);
\fill[ink] (-3.3398,3.5230) circle(1.12pt);
\fill[ink] (-3.5680,3.6491) circle(1.12pt);
\fill[ink] (-3.7913,3.5145) circle(1.12pt);
\fill[ink] (-4.0146,3.3800) circle(1.12pt);
\fill[ink] (-4.2379,3.2455) circle(1.12pt);
\fill[ink] (-4.4612,3.1110) circle(1.12pt);
\fill[ink] (-4.6845,2.9764) circle(1.12pt);
\fill[ink] (-4.9078,2.8419) circle(1.12pt);
\fill[ink] (-5.1311,2.7074) circle(1.12pt);
\fill[ink] (-5.3544,2.5729) circle(1.12pt);
\fill[ink] (-5.5777,2.4383) circle(1.12pt);
\fill[ink] (-5.8010,2.3038) circle(1.12pt);
\fill[ink] (-6.0243,2.1693) circle(1.12pt);
\fill[ink] (-6.2476,2.0347) circle(1.12pt);
\fill[ink] (-6.4709,1.9002) circle(1.12pt);
\fill[ink] (-6.6942,1.7657) circle(1.12pt);
\fill[ink] (-6.6893,1.5050) circle(1.12pt);
\fill[ink] (-6.6845,1.2444) circle(1.12pt);
\fill[ink] (-6.6796,0.9837) circle(1.12pt);
\fill[ink] (-6.6748,0.7231) circle(1.12pt);
\fill[ink] (-6.6699,0.4624) circle(1.12pt);
\fill[ink] (-6.6650,0.2018) circle(1.12pt);
\fill[ink] (-6.6602,-0.0589) circle(1.12pt);
\fill[ink] (-6.6553,-0.3195) circle(1.12pt);
\fill[ink] (-6.6505,-0.5802) circle(1.12pt);
\fill[ink] (-6.6456,-0.8408) circle(1.12pt);
\fill[ink] (-6.6408,-1.1014) circle(1.12pt);
\fill[ink] (-6.6359,-1.3621) circle(1.12pt);
\fill[ink] (-6.6311,-1.6227) circle(1.12pt);
\fill[ink] (-6.6262,-1.8834) circle(1.12pt);
\fill[ink] (-6.3981,-2.0095) circle(1.12pt);
\fill[ink] (-6.1699,-2.1356) circle(1.12pt);
\fill[ink] (-5.9417,-2.2618) circle(1.12pt);
\fill[ink] (-5.7136,-2.3879) circle(1.12pt);
\fill[ink] (-5.4854,-2.5140) circle(1.12pt);
\fill[ink] (-5.2573,-2.6401) circle(1.12pt);
\fill[ink] (-5.0291,-2.7662) circle(1.12pt);
\fill[ink] (-4.8010,-2.8924) circle(1.12pt);
\fill[ink] (-4.5728,-3.0185) circle(1.12pt);
\fill[ink] (-4.3447,-3.1446) circle(1.12pt);
\fill[ink] (-4.1165,-3.2707) circle(1.12pt);
\fill[ink] (-3.8883,-3.3968) circle(1.12pt);
\fill[ink] (-3.6602,-3.5230) circle(1.12pt);
\fill[ink] (-3.4320,-3.6491) circle(1.12pt);
\fill[ink] (-3.2087,-3.5145) circle(1.12pt);
\fill[ink] (-2.9854,-3.3800) circle(1.12pt);
\fill[ink] (-2.7621,-3.2455) circle(1.12pt);
\fill[ink] (-2.5388,-3.1110) circle(1.12pt);
\fill[ink] (-2.3155,-2.9764) circle(1.12pt);
\fill[ink] (-2.0922,-2.8419) circle(1.12pt);
\fill[ink] (-1.8689,-2.7074) circle(1.12pt);
\fill[ink] (-1.6456,-2.5729) circle(1.12pt);
\fill[ink] (-1.4223,-2.4383) circle(1.12pt);
\fill[ink] (-1.1990,-2.3038) circle(1.12pt);
\fill[ink] (-0.9757,-2.1693) circle(1.12pt);
\fill[ink] (-0.7524,-2.0347) circle(1.12pt);
\fill[ink] (-0.5291,-1.9002) circle(1.12pt);
\fill[ink] (-0.3058,-1.7657) circle(1.12pt);
\fill[ink] (-0.3107,-1.5050) circle(1.12pt);
\fill[ink] (-0.3155,-1.2444) circle(1.12pt);
\fill[ink] (-0.3204,-0.9837) circle(1.12pt);
\fill[ink] (-0.3252,-0.7231) circle(1.12pt);
\draw[rust,ultra thick] (-0.1019,-0.5886)--(-0.3301,-0.4624);
\fill[rust] (-0.1019,-0.5886) circle(2.2pt);
\fill[rust] (-0.3301,-0.4624) circle(2.2pt);
\node[ink] at (-3.5000,0.0000){\large $u$};
\draw[sea,thick] (6.8981,-0.5886)--(6.8932,-0.3279)--(6.8883,-0.0673)--(6.8835,0.1934)--(6.8786,0.4540)--(6.8738,0.7147)--(6.8689,0.9753)--(6.8641,1.2360)--(6.8592,1.4966)--(6.8544,1.7573)--(6.8495,2.0179)--(6.6214,2.1440)--(6.3932,2.2702)--(6.1650,2.3963)--(5.9369,2.5224)--(5.7087,2.6485)--(5.4806,2.7746)--(5.2524,2.9008)--(5.0243,3.0269)--(4.7961,3.1530)--(4.5680,3.2791)--(4.3398,3.4052)--(4.1117,3.5314)--(3.8835,3.6575)--(3.6553,3.7836)--(3.4272,3.9097)--(3.2039,3.7752)--(2.9806,3.6407)--(2.7573,3.5061)--(2.5340,3.3716)--(2.3107,3.2371)--(2.0874,3.1026)--(1.8641,2.9680)--(1.6408,2.8335)--(1.4175,2.6990)--(1.1942,2.5644)--(0.9709,2.4299)--(0.7476,2.2954)--(0.5243,2.1609)--(0.3010,2.0263)--(0.0777,1.8918)--(0.0825,1.6312)--(0.0874,1.3705)--(0.0922,1.1099)--(0.0971,0.8492)--(0.1019,0.5886)--(0.1068,0.3279)--(0.1117,0.0673)--(0.1165,-0.1934)--(0.1214,-0.4540)--(0.1262,-0.7147)--(0.1311,-0.9753)--(0.1359,-1.2360)--(0.1408,-1.4966)--(0.1456,-1.7573)--(0.1505,-2.0179)--(0.3786,-2.1440)--(0.6068,-2.2702)--(0.8350,-2.3963)--(1.0631,-2.5224)--(1.2913,-2.6485)--(1.5194,-2.7746)--(1.7476,-2.9008)--(1.9757,-3.0269)--(2.2039,-3.1530)--(2.4320,-3.2791)--(2.6602,-3.4052)--(2.8883,-3.5314)--(3.1165,-3.6575)--(3.3447,-3.7836)--(3.5728,-3.9097)--(3.7961,-3.7752)--(4.0194,-3.6407)--(4.2427,-3.5061)--(4.4660,-3.3716)--(4.6893,-3.2371)--(4.9126,-3.1026)--(5.1359,-2.9680)--(5.3592,-2.8335)--(5.5825,-2.6990)--(5.8058,-2.5644)--(6.0291,-2.4299)--(6.2524,-2.2954)--(6.4757,-2.1609)--(6.6990,-2.0263);
\fill[sea] (6.8981,-0.5886) circle(1.12pt);
\fill[sea] (6.8932,-0.3279) circle(1.12pt);
\fill[sea] (6.8883,-0.0673) circle(1.12pt);
\fill[sea] (6.8835,0.1934) circle(1.12pt);
\fill[sea] (6.8786,0.4540) circle(1.12pt);
\fill[sea] (6.8738,0.7147) circle(1.12pt);
\fill[sea] (6.8689,0.9753) circle(1.12pt);
\fill[sea] (6.8641,1.2360) circle(1.12pt);
\fill[sea] (6.8592,1.4966) circle(1.12pt);
\fill[sea] (6.8544,1.7573) circle(1.12pt);
\fill[sea] (6.8495,2.0179) circle(1.12pt);
\fill[sea] (6.6214,2.1440) circle(1.12pt);
\fill[sea] (6.3932,2.2702) circle(1.12pt);
\fill[sea] (6.1650,2.3963) circle(1.12pt);
\fill[sea] (5.9369,2.5224) circle(1.12pt);
\fill[sea] (5.7087,2.6485) circle(1.12pt);
\fill[sea] (5.4806,2.7746) circle(1.12pt);
\fill[sea] (5.2524,2.9008) circle(1.12pt);
\fill[sea] (5.0243,3.0269) circle(1.12pt);
\fill[sea] (4.7961,3.1530) circle(1.12pt);
\fill[sea] (4.5680,3.2791) circle(1.12pt);
\fill[sea] (4.3398,3.4052) circle(1.12pt);
\fill[sea] (4.1117,3.5314) circle(1.12pt);
\fill[sea] (3.8835,3.6575) circle(1.12pt);
\fill[sea] (3.6553,3.7836) circle(1.12pt);
\fill[sea] (3.4272,3.9097) circle(1.12pt);
\fill[sea] (3.2039,3.7752) circle(1.12pt);
\fill[sea] (2.9806,3.6407) circle(1.12pt);
\fill[sea] (2.7573,3.5061) circle(1.12pt);
\fill[sea] (2.5340,3.3716) circle(1.12pt);
\fill[sea] (2.3107,3.2371) circle(1.12pt);
\fill[sea] (2.0874,3.1026) circle(1.12pt);
\fill[sea] (1.8641,2.9680) circle(1.12pt);
\fill[sea] (1.6408,2.8335) circle(1.12pt);
\fill[sea] (1.4175,2.6990) circle(1.12pt);
\fill[sea] (1.1942,2.5644) circle(1.12pt);
\fill[sea] (0.9709,2.4299) circle(1.12pt);
\fill[sea] (0.7476,2.2954) circle(1.12pt);
\fill[sea] (0.5243,2.1609) circle(1.12pt);
\fill[sea] (0.3010,2.0263) circle(1.12pt);
\fill[sea] (0.0777,1.8918) circle(1.12pt);
\fill[sea] (0.0825,1.6312) circle(1.12pt);
\fill[sea] (0.0874,1.3705) circle(1.12pt);
\fill[sea] (0.0922,1.1099) circle(1.12pt);
\fill[sea] (0.0971,0.8492) circle(1.12pt);
\fill[sea] (0.1019,0.5886) circle(1.12pt);
\fill[sea] (0.1068,0.3279) circle(1.12pt);
\fill[sea] (0.1117,0.0673) circle(1.12pt);
\fill[sea] (0.1165,-0.1934) circle(1.12pt);
\fill[sea] (0.1214,-0.4540) circle(1.12pt);
\fill[sea] (0.1262,-0.7147) circle(1.12pt);
\fill[sea] (0.1311,-0.9753) circle(1.12pt);
\fill[sea] (0.1359,-1.2360) circle(1.12pt);
\fill[sea] (0.1408,-1.4966) circle(1.12pt);
\fill[sea] (0.1456,-1.7573) circle(1.12pt);
\fill[sea] (0.1505,-2.0179) circle(1.12pt);
\fill[sea] (0.3786,-2.1440) circle(1.12pt);
\fill[sea] (0.6068,-2.2702) circle(1.12pt);
\fill[sea] (0.8350,-2.3963) circle(1.12pt);
\fill[sea] (1.0631,-2.5224) circle(1.12pt);
\fill[sea] (1.2913,-2.6485) circle(1.12pt);
\fill[sea] (1.5194,-2.7746) circle(1.12pt);
\fill[sea] (1.7476,-2.9008) circle(1.12pt);
\fill[sea] (1.9757,-3.0269) circle(1.12pt);
\fill[sea] (2.2039,-3.1530) circle(1.12pt);
\fill[sea] (2.4320,-3.2791) circle(1.12pt);
\fill[sea] (2.6602,-3.4052) circle(1.12pt);
\fill[sea] (2.8883,-3.5314) circle(1.12pt);
\fill[sea] (3.1165,-3.6575) circle(1.12pt);
\fill[sea] (3.3447,-3.7836) circle(1.12pt);
\fill[sea] (3.5728,-3.9097) circle(1.12pt);
\fill[sea] (3.7961,-3.7752) circle(1.12pt);
\fill[sea] (4.0194,-3.6407) circle(1.12pt);
\fill[sea] (4.2427,-3.5061) circle(1.12pt);
\fill[sea] (4.4660,-3.3716) circle(1.12pt);
\fill[sea] (4.6893,-3.2371) circle(1.12pt);
\fill[sea] (4.9126,-3.1026) circle(1.12pt);
\fill[sea] (5.1359,-2.9680) circle(1.12pt);
\fill[sea] (5.3592,-2.8335) circle(1.12pt);
\fill[sea] (5.5825,-2.6990) circle(1.12pt);
\fill[sea] (5.8058,-2.5644) circle(1.12pt);
\fill[sea] (6.0291,-2.4299) circle(1.12pt);
\fill[sea] (6.2524,-2.2954) circle(1.12pt);
\fill[sea] (6.4757,-2.1609) circle(1.12pt);
\fill[sea] (6.6990,-2.0263) circle(1.12pt);
\draw[ink,thick] (6.6699,-0.4624)--(6.6650,-0.2018)--(6.6602,0.0589)--(6.6553,0.3195)--(6.6505,0.5802)--(6.6456,0.8408)--(6.6408,1.1014)--(6.6359,1.3621)--(6.6311,1.6227)--(6.6262,1.8834)--(6.3981,2.0095)--(6.1699,2.1356)--(5.9417,2.2618)--(5.7136,2.3879)--(5.4854,2.5140)--(5.2573,2.6401)--(5.0291,2.7662)--(4.8010,2.8924)--(4.5728,3.0185)--(4.3447,3.1446)--(4.1165,3.2707)--(3.8883,3.3968)--(3.6602,3.5230)--(3.4320,3.6491)--(3.2087,3.5145)--(2.9854,3.3800)--(2.7621,3.2455)--(2.5388,3.1110)--(2.3155,2.9764)--(2.0922,2.8419)--(1.8689,2.7074)--(1.6456,2.5729)--(1.4223,2.4383)--(1.1990,2.3038)--(0.9757,2.1693)--(0.7524,2.0347)--(0.5291,1.9002)--(0.3058,1.7657)--(0.3107,1.5050)--(0.3155,1.2444)--(0.3204,0.9837)--(0.3252,0.7231)--(0.3301,0.4624)--(0.3350,0.2018)--(0.3398,-0.0589)--(0.3447,-0.3195)--(0.3495,-0.5802)--(0.3544,-0.8408)--(0.3592,-1.1014)--(0.3641,-1.3621)--(0.3689,-1.6227)--(0.3738,-1.8834)--(0.6019,-2.0095)--(0.8301,-2.1356)--(1.0583,-2.2618)--(1.2864,-2.3879)--(1.5146,-2.5140)--(1.7427,-2.6401)--(1.9709,-2.7662)--(2.1990,-2.8924)--(2.4272,-3.0185)--(2.6553,-3.1446)--(2.8835,-3.2707)--(3.1117,-3.3968)--(3.3398,-3.5230)--(3.5680,-3.6491)--(3.7913,-3.5145)--(4.0146,-3.3800)--(4.2379,-3.2455)--(4.4612,-3.1110)--(4.6845,-2.9764)--(4.9078,-2.8419)--(5.1311,-2.7074)--(5.3544,-2.5729)--(5.5777,-2.4383)--(5.8010,-2.3038)--(6.0243,-2.1693)--(6.2476,-2.0347)--(6.4709,-1.9002)--(6.6942,-1.7657)--(6.6893,-1.5050)--(6.6845,-1.2444)--(6.6796,-0.9837)--(6.6748,-0.7231);
\fill[ink] (6.6699,-0.4624) circle(1.12pt);
\fill[ink] (6.6650,-0.2018) circle(1.12pt);
\fill[ink] (6.6602,0.0589) circle(1.12pt);
\fill[ink] (6.6553,0.3195) circle(1.12pt);
\fill[ink] (6.6505,0.5802) circle(1.12pt);
\fill[ink] (6.6456,0.8408) circle(1.12pt);
\fill[ink] (6.6408,1.1014) circle(1.12pt);
\fill[ink] (6.6359,1.3621) circle(1.12pt);
\fill[ink] (6.6311,1.6227) circle(1.12pt);
\fill[ink] (6.6262,1.8834) circle(1.12pt);
\fill[ink] (6.3981,2.0095) circle(1.12pt);
\fill[ink] (6.1699,2.1356) circle(1.12pt);
\fill[ink] (5.9417,2.2618) circle(1.12pt);
\fill[ink] (5.7136,2.3879) circle(1.12pt);
\fill[ink] (5.4854,2.5140) circle(1.12pt);
\fill[ink] (5.2573,2.6401) circle(1.12pt);
\fill[ink] (5.0291,2.7662) circle(1.12pt);
\fill[ink] (4.8010,2.8924) circle(1.12pt);
\fill[ink] (4.5728,3.0185) circle(1.12pt);
\fill[ink] (4.3447,3.1446) circle(1.12pt);
\fill[ink] (4.1165,3.2707) circle(1.12pt);
\fill[ink] (3.8883,3.3968) circle(1.12pt);
\fill[ink] (3.6602,3.5230) circle(1.12pt);
\fill[ink] (3.4320,3.6491) circle(1.12pt);
\fill[ink] (3.2087,3.5145) circle(1.12pt);
\fill[ink] (2.9854,3.3800) circle(1.12pt);
\fill[ink] (2.7621,3.2455) circle(1.12pt);
\fill[ink] (2.5388,3.1110) circle(1.12pt);
\fill[ink] (2.3155,2.9764) circle(1.12pt);
\fill[ink] (2.0922,2.8419) circle(1.12pt);
\fill[ink] (1.8689,2.7074) circle(1.12pt);
\fill[ink] (1.6456,2.5729) circle(1.12pt);
\fill[ink] (1.4223,2.4383) circle(1.12pt);
\fill[ink] (1.1990,2.3038) circle(1.12pt);
\fill[ink] (0.9757,2.1693) circle(1.12pt);
\fill[ink] (0.7524,2.0347) circle(1.12pt);
\fill[ink] (0.5291,1.9002) circle(1.12pt);
\fill[ink] (0.3058,1.7657) circle(1.12pt);
\fill[ink] (0.3107,1.5050) circle(1.12pt);
\fill[ink] (0.3155,1.2444) circle(1.12pt);
\fill[ink] (0.3204,0.9837) circle(1.12pt);
\fill[ink] (0.3252,0.7231) circle(1.12pt);
\fill[ink] (0.3301,0.4624) circle(1.12pt);
\fill[ink] (0.3350,0.2018) circle(1.12pt);
\fill[ink] (0.3398,-0.0589) circle(1.12pt);
\fill[ink] (0.3447,-0.3195) circle(1.12pt);
\fill[ink] (0.3495,-0.5802) circle(1.12pt);
\fill[ink] (0.3544,-0.8408) circle(1.12pt);
\fill[ink] (0.3592,-1.1014) circle(1.12pt);
\fill[ink] (0.3641,-1.3621) circle(1.12pt);
\fill[ink] (0.3689,-1.6227) circle(1.12pt);
\fill[ink] (0.3738,-1.8834) circle(1.12pt);
\fill[ink] (0.6019,-2.0095) circle(1.12pt);
\fill[ink] (0.8301,-2.1356) circle(1.12pt);
\fill[ink] (1.0583,-2.2618) circle(1.12pt);
\fill[ink] (1.2864,-2.3879) circle(1.12pt);
\fill[ink] (1.5146,-2.5140) circle(1.12pt);
\fill[ink] (1.7427,-2.6401) circle(1.12pt);
\fill[ink] (1.9709,-2.7662) circle(1.12pt);
\fill[ink] (2.1990,-2.8924) circle(1.12pt);
\fill[ink] (2.4272,-3.0185) circle(1.12pt);
\fill[ink] (2.6553,-3.1446) circle(1.12pt);
\fill[ink] (2.8835,-3.2707) circle(1.12pt);
\fill[ink] (3.1117,-3.3968) circle(1.12pt);
\fill[ink] (3.3398,-3.5230) circle(1.12pt);
\fill[ink] (3.5680,-3.6491) circle(1.12pt);
\fill[ink] (3.7913,-3.5145) circle(1.12pt);
\fill[ink] (4.0146,-3.3800) circle(1.12pt);
\fill[ink] (4.2379,-3.2455) circle(1.12pt);
\fill[ink] (4.4612,-3.1110) circle(1.12pt);
\fill[ink] (4.6845,-2.9764) circle(1.12pt);
\fill[ink] (4.9078,-2.8419) circle(1.12pt);
\fill[ink] (5.1311,-2.7074) circle(1.12pt);
\fill[ink] (5.3544,-2.5729) circle(1.12pt);
\fill[ink] (5.5777,-2.4383) circle(1.12pt);
\fill[ink] (5.8010,-2.3038) circle(1.12pt);
\fill[ink] (6.0243,-2.1693) circle(1.12pt);
\fill[ink] (6.2476,-2.0347) circle(1.12pt);
\fill[ink] (6.4709,-1.9002) circle(1.12pt);
\fill[ink] (6.6942,-1.7657) circle(1.12pt);
\fill[ink] (6.6893,-1.5050) circle(1.12pt);
\fill[ink] (6.6845,-1.2444) circle(1.12pt);
\fill[ink] (6.6796,-0.9837) circle(1.12pt);
\fill[ink] (6.6748,-0.7231) circle(1.12pt);
\draw[rust,ultra thick] (6.8981,-0.5886)--(6.6699,-0.4624);
\fill[rust] (6.8981,-0.5886) circle(2.2pt);
\fill[rust] (6.6699,-0.4624) circle(2.2pt);
\node[ink] at (3.5000,0.0000){\large $v$};
\draw[purple,ultra thick] (-0.1068,-0.3279)--(0.1214,-0.4540);
\fill[purple] (-0.1068,-0.3279) circle(2.3pt);
\fill[purple] (0.1214,-0.4540) circle(2.3pt);
\draw[purple,ultra thick] (-0.1117,-0.0673)--(0.1165,-0.1934);
\fill[purple] (-0.1117,-0.0673) circle(2.3pt);
\fill[purple] (0.1165,-0.1934) circle(2.3pt);
\draw[purple,ultra thick] (-0.1165,0.1934)--(0.1117,0.0673);
\fill[purple] (-0.1165,0.1934) circle(2.3pt);
\fill[purple] (0.1117,0.0673) circle(2.3pt);
\node[purple] at (0,-3.1500){Three contacts};
\draw[purple,thin] (0.0100,-0.5800)--(0.0100,-2.8500);
\node[sea] (outeru) at (-5.85,3.68){Outer path $A_u$};
\node[ink] (inneru) at (-4.84,1.56){Inner path $B_u$};
\draw[sea,thin,->,>=stealth,shorten >=1.6pt] (outeru.south)--(-5.5825,2.6990);
\draw[ink,thin,->,>=stealth,shorten >=1.6pt] (inneru.north)--(-5.3544,2.5729);
\node[sea] (outerv) at (5.85,3.68){Outer path $A_v$};
\node[ink] (innerv) at (4.84,1.56){Inner path $B_v$};
\draw[sea,thin,->,>=stealth,shorten >=1.6pt] (outerv.south)--(5.4806,2.7746);
\draw[ink,thin,->,>=stealth,shorten >=1.6pt] (innerv.north)--(5.2573,2.6401);
\end{tikzpicture}%
}
\caption{Two adjacent source vertices $u,v$ with $q=15$. Each tile encodes one qubit in an outer path $A$ and an inner path $B$. The orange link joins their first sites. The three purple contacts between the two outer paths represent an edge of weight three.}\label{fig:tiles}
\end{figure}

\paragraph{Choice of wires.}
We replace each of the three types of edges by a wire of a different length. Set
\[
 L=8t+2,\qquad h=2\lfloor\delta L/2\rfloor,\qquad R=\rho^L,\qquad y=\rho^h,
\]
where $t=\Theta(\log N)$ is an integer and $\delta>0$ is a small constant to be fixed below. By \Cref{lem:wire}, the couplings have the following form. The last column suppresses factors of $e^{O(\sqrt L)}$.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Connection & Diamonds & Coefficient & Signed scale\\\midrule
Successive sites of a path & $L+1$ & $-F_f$ & $-R$\\
First sites of the two paths & $L+2h$ & $J$ & $Ry^2$\\
Different source sites & $L+3h$ & $W$ & $Ry^3$\\\bottomrule
\end{tabular}
\end{center}
Every link joins centers of degrees $(2,2)$ and every contact joins centers of degrees $(3,3)$. Hence $J$ and $W$ are uniform, although the $F_f$ may vary. Appendix~\ref{sec:routing} realizes all three lengths simultaneously on an induced subgraph of the triangular lattice.

\subsection{Analysis of the encoding}

Why do contacts at different sites act on the same logical qubit? We apply \Cref{lem:projection} twice, in order of decreasing strength. The path couplings select a single large spin on each path. The link then combines these spins into one spin-$1/2$. We subtract each ground energy as we go and restore both at the end.

\paragraph{Symmetric subspaces of the paths.}

Subtracting the minimum $-F_f/4$ on each path edge gives
$H_{\rm path}=\frac12\sum_f F_f(I-\mathrm{Swap}_f)$.
Each term is positive and the common kernel is the symmetric space, since adjacent swaps generate all permutations.

Put $F=\min_f F_f$. For a unit vector $\psi$ of shifted energy $a$, each adjacent swap $U$ satisfies $\|(I-U)\psi\|^2=2\langle I-U\rangle_\psi\le4a/F$. Any permutation of a path uses at most $s^2$ such swaps. Telescoping the product and averaging over permutations gives $\|(I-P_{\rm sym})\psi\|\le2s^2\sqrt{a/F}$. Thus the gap on each path, and hence on their disjoint union, is at least $g_1=F/(4s^4)$.

Each site on a symmetric path gives the same operator after projection. Their sum is the path spin, so the two first sites act as $\mathbf A/s$ and $\mathbf B/(s-1)$. The symmetric spaces have spins $a=s/2$ and $b=(s-1)/2$.

\paragraph{One logical qubit per pair of paths.}

Set $\mathbf S=\mathbf A+\mathbf B$. The first-site link gives energy
\[
 E_j=\frac{J}{2s(s-1)}\big[j(j+1)-a(a+1)-b(b+1)\big].
\]
Since $J>0$, the minimum occurs at $j=a-b=1/2$, with one copy. Substitution gives
\[
 E_{1/2}=-J(s+2)/(4s),\qquad
 g_2=E_{3/2}-E_{1/2}=3J/[2s(s-1)] .
\]

Let $P$ project onto this spin-$1/2$ space. By rotation symmetry $P\mathbf A P=\gamma\mathbf S$ on its range. Taking the dot product with $\mathbf S$ gives
\[
 \tfrac34\gamma
 =\tfrac12\big[\tfrac34+a(a+1)-b(b+1)\big]=(s+2)/4 .
\]
Thus every site on the longer path acts as $\alpha\mathbf S$, where $\alpha=\gamma/s=(s+2)/(3s)$. The $k_e$ contacts between two encodings implement

\[
 k_e\Lambda\mathbf S_i\cdot\mathbf S_j,\qquad
 \Lambda=W\left(\frac{s+2}{3s}\right)^2\ge W/9 .
\]

\subsection{Error bounds and decision thresholds}

The projected contacts give $\Lambda H_*$. To set the thresholds we must restore the energy shifts and make the total error small compared with $\Lambda$. This explains the exponents $2$ and $3$ in the lengths. Ignoring polynomial and subexponential factors, both projection errors $J^2/F$ and $W^2/J$ are of order $Ry^4$, a factor $y$ below the desired interaction $Ry^3$.

More precisely, the two perturbation norms satisfy $v_1=O(N(J+W))$ and $v_2=O(NW)$. The ratios $v_1/g_1$ and $v_2/g_2$ are bounded by polynomial factors times $e^{O(\sqrt L)}y^2$ and $e^{O(\sqrt L)}y$, respectively. Choose a rational $0<\delta<1/32$ with $3\delta|\log r_-|<d/2$. Take $t$ a sufficiently large integer multiple of $\lceil\log_2(N+2)\rceil$, with $t\ge12$. Both ratios are then below $1/4$. Combining \eqref{eq:wire-error} with the two applications of \Cref{lem:projection} gives

\[
 \begin{aligned}
 \mathrm{err}&\le R e^{-dL}+2v_1^2/g_1+2v_2^2/g_2\\
 &\le R e^{-dL}+\poly(N)e^{O(\sqrt L)}Ry^4,\\
 \mathrm{err}/\Lambda&\le e^{-dL/2+O(\sqrt L)}+\poly(N)e^{O(\sqrt L)}y=o(1).
 \end{aligned}
\]
Indeed $y\le r_+^h$ and $y^{-3}\le e^{dL/2}$. The lower bound $\rho\ge r_->0$ and $L=O(\log N)$ give $\Lambda\ge1/\poly(N)$.

For $n$ source sites put
\[
 z'=z-\tfrac14\sum_fF_f-nJ(s+2)/(4s).
\]

With our choice of lengths, $|E(H)-z'-\Lambda E(H_*)|\le\Lambda/8$. By \Cref{lem:wire} we can compute rational approximations to
\[
 z'+\Lambda(a_*+1/4)\qquad\text{and}\qquad z'+\Lambda(b_*-1/4)
\]
to error at most $\Lambda/16$. This leaves a margin of at least $\Lambda/16$ in either case and a gap of at least $3\Lambda/8$ between thresholds since $b_*-a_*>1$.

Finally we multiply both thresholds by four to return to $H(G)$. The output has $O(NL)$ qubits and an inverse-polynomial promise gap. This proves \Cref{thm:main} subject to \Cref{lem:wire}. \hfill$\square$

\section{Low-energy states of a fixed network}\label{sec:active}

Why does a network of long wires leave one qubit per center? We begin the proof of \Cref{lem:wire} with a fixed number $q$ of centers. In the spin sector containing the ground states we will find $2^q$ low states, just as for $q$ free qubits. Their energies lie in an exponentially narrow interval, separated from the rest of that sector by a constant gap.

We use the symmetry of each diamond to turn the wire into a spin chain. A bond change has little effect far along the chain, so we can cut the wires, analyze each center separately, and count the low states when we join the pieces again.

\subsection{The spin sector of a diamond}

The tips $C,D$ of a diamond see its diagonal spins $A,B$ only through their sum $T=A+B$. Writing $AB$ for the spin dot product $\mathbf A\cdot\mathbf B$, we have
\[
 H_\diamond=AB+T(C+D)=\tfrac12(T^2-3I/2)+T(C+D).
\]
Only the tips touch the rest of the graph, so $T^2$ is conserved. A diagonal singlet would interrupt the wire by making $T$ vanish. We rule it out by a local replacement that lowers the energy while preserving the exterior state.

\begin{lemma}\label{lem:active}
If every wire has length at least four, every ground state of $H$ lies in the triplet sector of every diagonal.
\end{lemma}
\begin{proof}
Call a diamond \emph{active} if its diagonal is a triplet and \emph{inactive} otherwise. Add $7/4$ per diamond. An inactive cell now costs one. An active cell has Hamiltonian $h+2I$, where $h=T(C+D)$. Its minimum is zero, attained when the tips form a triplet and combine with $T$ to make a singlet.

\paragraph{The local comparison.}
An inactive cell frees its tips to interact with their neighbors. To see whether this can offset the extra unit of energy, consider an active cell with one or both outside bonds, omitting the shift $2I$. For outside qubits $v,w$ put
\[
 H_1=h+vC,\quad H_2=H_1+Dw,\qquad a=E(H_1),\quad b=E(H_2).
\]
We will activate the first cell of an inactive--active pair and reset the second to its isolated singlet. As we show below, this lowers the energy provided $a-b<1/4$. The margin is only about $0.00033$, so we give an exact check.

For the calculation let $A,B$ range over two unrestricted qubits. Their singlet sector has minimum $-3/4$ for $H_1$ and $-3/2$ for $H_2$, so it cannot affect the tests below. Use the bits $(A,B,C,D,v)$, appending $w$ for $H_2$. Keep the strings with three ones in lexicographic order. This magnetization occurs in every spin multiplet. On these strings form
\[
 M_1=2000H_1+4403I,\qquad M_2=2000H_2+4903I.
\]
Each bond contributes $1000\,\mathrm{Swap}-500I$ to the scaled Hamiltonian. Eliminate the strings in order, recording each pivot $p$ and replacing
$\left(\begin{smallmatrix}p&u^\top\\u&F\end{smallmatrix}\right)$ by $F-uu^\top/p$.
Exact rational arithmetic gives
\[
\begin{array}{c|c|c|c}
 &\text{dimension}&\text{all earlier pivots}&\text{last pivot}\\\hline
 M_1&10&>476&(-4,-3)\\
 M_2&20&>1121&(19,20)
\end{array}
\]
Completing the square at each step shows that $M_1$ has a negative eigenvalue and $M_2$ is positive definite. Hence $a<-4403/2000$ and $b>-4903/2000$, as required.

\paragraph{Preserving the exterior state.}
Suppose the left tip $u$ of an inactive cell is bonded to $v$. We want the energy gain from the one-bond state without disturbing any entanglement between $v$ and the exterior. Prepare the normalized ground projector $\sigma$ of $h+v'C$ on fresh spins $v',C,T,D$. Project $u,v'$ onto a singlet. Rotation symmetry gives $\sigma_{v'}=I/2$, so
\[
 \tr_{v'}[q_{uv'}(I_u\otimes I_{v'}/2)]=I_u/4 .
\]
Thus the outcome has probability $1/4$ and leaves the exterior state unchanged. We use it only to construct a trial state.

The new expectation of $h+vC$ is linear in the old state of $v,u$ and rotation invariant, so it suffices to check the singlet and triplet. On a singlet the value is $a$, since contracting $|\psi^-\rangle_{vu}|\phi\rangle_{v'}$ with $\langle\psi^-|_{uv'}$ gives $-|\phi\rangle_v/2$, transferring $\sigma$ to $v$. On a triplet the value is at most $a+1$. Indeed the $h$ expectation depends only on $u$ and is rotation invariant, hence constant, while $vC$ has spectral width one. The old bond $vu$ also costs one more on a triplet. In either case replacing $vu$ by $h+2I+vC$ costs at most $a+2+3/4$.

\paragraph{Eliminating inactive cells.}
If both types occur on a wire, orient it so an inactive cell is followed by an active one. Apply the singlet projection to the first cell's left tip and reset the second cell to an independent active singlet. Its internal term and both adjacent bonds now have expectation zero and previously cost at least $b+2$. Thus
\[
 \Delta E\le
 \underbrace{-1}_{\text{inactive cost saved}}
 +\underbrace{(a+2+3/4)}_{\text{replace left bond}}
 -\underbrace{(b+2)}_{\text{reset second cell}}
 =a-b-\tfrac14<0 .
\]
If all $m$ cells are inactive, replace them all by independent active singlets. The $m+1$ connectors can lose at most $3/4$ each, giving $\Delta E\le-m+3(m+1)/4<0$ for $m\ge4$. Hence a minimizing sector has only active cells.
\end{proof}

\paragraph{The resulting chain.} Each diagonal now contributes a constant $1/4$ and acts as a single spin one. From here on we write $D_i$ for this combined spin and $a_i,b_i$ for the left and right tips of cell $i$. Setting aside the constant, the Hamiltonian of an open wire without its centers is
\[
 B_m=\sum_{i=1}^m D_i(a_i+b_i)+\sum_{i=1}^{m-1}b_i a_{i+1},
 \qquad(a_i,D_i,b_i)\ \text{have spins }(1/2,1,1/2).
\]
The two tips are qubits, so each cell has dimension $2\cdot3\cdot2=12$.
\begin{center}
\begin{tikzpicture}[x=1.1cm,y=1cm,font=\small,line cap=round]
\foreach \x in {2.6,6.4}{\draw[rust,very thick] (\x,0)--++(1.2,0);}
\foreach \x in {0,3.8,7.6}{
 \draw[sea,very thick] (\x,0)--++(2.6,0);
 \foreach \a in {0,2.6}{\fill[ink] (\x+\a,0) circle(2.8pt);}
 \fill[sea] (\x+1.3,0) circle(4.5pt);
}
\node[above] at (0,.1){$a_1$};\node[above] at (1.3,.1){$D_1$};\node[above] at (2.6,.1){$b_1$};
\node[below] at (1.3,-.13){one cell};
\node[below,rust] at (3.2,-.13){connector};
\node[above] at (5.1,.1){$D_2$};\node[above] at (8.9,.1){$D_3$};
\end{tikzpicture}
\end{center}

\subsection{Transfer matrices and the effect of distant bonds}\label{sec:buffer}

How much can joining two chains at their tips change what we observe near a distant center? We show that the effect on the Gibbs state is exponentially small. We read the same trace in two directions. Increasing the inverse temperature suppresses excited states. Moving along the wire multiplies by one matrix per cell. On a long segment one eigenvector dominates this product, and its contribution cancels when we compare normalized expectations.

\paragraph{Step 1. The Gibbs state.}
For a Hermitian matrix $H$ with eigenvalues $E_i$ in increasing order define
\[
 Z_H(t)=\tr e^{-tH},\qquad \rho_H(t)=\frac{e^{-tH}}{Z_H(t)},\qquad
 p_i=\frac{e^{-t(E_i-E_0)}}{1+\sum_{j>0}e^{-t(E_j-E_0)}} .
\]
These are the partition function, Gibbs state and Gibbs probabilities at inverse temperature $t$, respectively. We use $Y_m(t)$ for $Z_{B_m}(t)$ and $Z_m(t)$ when we add the bond $b_ma_1$ to form a ring.

Write $\eps$ for a bound $O(e^{-cL})$ with some $c>0$ that may decrease from line to line. Thus $L^j\eps$ and $\sqrt\eps$ still qualify for fixed $j$. For now we consider a fixed number of wires with lengths between fixed positive multiples of $L$, and a fixed number of additional spins and bonds.

\paragraph{Step 2. The spatial transfer matrix.}
Use $s$ steps of size $\tau=t/s$. A step consists of cell operators followed by connector operators,
\[
 P_\tau=\prod_i e^{-\tau D_i(a_i+b_i)}
             \prod_i(I-\tau b_i a_{i+1})=I-\tau H+O(\tau^2).
\]
At fixed size, replace one factor at a time in $P_\tau^s$ by $e^{-\tau H}$. Each replacement costs $O(\tau^2)$ and the other factors have combined norm at most $e^{O(t)}$. Thus the total error $s\,O(\tau^2)e^{O(t)}$ tends to zero as $s\to\infty$.

Write $G=e^{-\tau D(a+b)}$ for the cell operator. Expand each connector into four terms,
\[
 I-\tau b a'=\sum_{\alpha=0}^3 A_\alpha(b)\otimes A_\alpha(a'),
 \qquad A_0=I,\quad A_\alpha(v)=i\sqrt\tau\,v^\alpha\quad(\alpha=1,2,3).
\]
Here $v^\alpha$ is a spin component and $i^2=-1$ supplies the minus sign.

A \emph{history} is the string of $s$ choices made on one connector. Given the left and right strings $u,v$, a cell contributes the number
\[
 (T_t)_{uv}=\tr\prod_{\ell=1}^{s}
 \big[G A_{u_\ell}(a) A_{v_\ell}(b)\big].
\]
This \emph{transfer matrix} has $4^s$ rows. We never need to store it. At a free end the history is the all-zero string, represented by $f$. For three open cells the contraction is
\begin{center}
\begin{tikzpicture}[font=\small,line cap=round]
\draw[ink,thick](0,0)--(8,0);
\foreach \x/\lab in {1.5/{0u},4/{uv},6.5/{v0}}{
 \filldraw[sea,fill=cloud,rounded corners=1.5pt](\x-.74,-.36)rectangle++(1.48,.72);
 \node[ink]at(\x,0){$(T_t)_{\lab}$};}
\foreach \x/\lab in {0/0,2.75/u,5.25/v,8/0}{
 \fill[rust](\x,0)circle(1.7pt);\node[rust,above]at(\x,0){$\lab$};}
\node[ink,anchor=west]at(8.7,0){$\displaystyle\sum_{u,v}(T_t)_{0u}(T_t)_{uv}(T_t)_{v0}=f^\top T_t^3 f$};
\end{tikzpicture}
\end{center}

Closing the wire sums over the shared end string. Suppressing the limit $s\to\infty$,
\[
 {Y_m(t)=f^\top T_t^m f,\qquad Z_m(t)=\tr T_t^m.}
\]

Tip exchange gives $T_t^\top=T_t$. For reality, split each spin one into two symmetric qubits. Complex conjugation followed by $iY$ on each qubit negates both $i$ and every spin component. It fixes each $A_\alpha$ and dot product, so the trace equals its conjugate.

The same rule works for larger pieces. At a junction use a fixed order of the extra factors in each step. The first-order formula still holds. Each exposed bond carries a shared string. We apply the matrix estimates at finite $s$, then take limits at fixed physical parameters. Appendix~\ref{sec:boot} proves that the limiting norm $\lambda_t$ exists.

\paragraph{Step 3. The leading eigenvalue.}
Take $n=4\cdot2^j$ and $t=3n$. Appendix~\ref{sec:boot} proves a constant gap for open wires. Its first bound in \eqref{eq:square-boot} gives
\[
 1-e^{-\Omega(n)}\le \frac{\lambda_{2t}^n}{Z_n(t)^2}
 \le \frac{\lambda_t^{2n}}{Z_n(t)^2}\le1 .
\]
Indeed $\lambda_{2t}\le\lambda_t^2$ and $Z_n(t)=\sum_i|\theta_i|^n$ for the eigenvalues of $T_t$ in decreasing order of magnitude. Thus $\sum_{i>1}|\theta_i/\lambda_t|^n\le e^{-cn}$ for some $c>0$, so each remaining ratio is at most $e^{-c}$. The leading eigenvalue is positive since otherwise large odd powers would have negative trace. For its unit vector $q$ we obtain
\[
 \|(T_t/\lambda_t)^m-qq^\top\|_1\le e^{-c(m-n)}e^{-cn}=e^{-cm}\qquad(m\ge n).
\]
Here and below we use the actual matrix norm at finite product-formula size. The strict estimates hold for sufficiently many steps after decreasing $c$.

\paragraph{Step 4. The open-chain energy.}
Write $e_t=-(\log\lambda_t)/t$. Dividing the first two ratios in step 3 gives
\[
 1-e^{-\Omega(n)}\le (\lambda_{2t}/\lambda_t^2)^n
 = e^{-2tn(e_{2t}-e_t)}\le 1 .
\]
Thus $0\le e_{2t}-e_t\le e^{-\Omega(t)}$. Summing over the doubling times gives a limit $e$ with $|e_t-e|\le e^{-\Omega(t)}$.

Choose $n\le m<2n$. For $j=m,m+1$ Appendix~\ref{sec:boot} gives
\[
 e^{-2tE(B_j)}=(1+O(e^{-cn}))Y_j(2t),\qquad
 Y_j(2t)=(1+O(e^{-cn}))\lambda_{2t}^{j-n}Y_n(2t).
\]
The first identity uses the ground probability at $t$, which only increases when we double $t$. Dividing the estimates for the two lengths cancels the unknown common factor. Taking logs gives $E(B_{m+1})-E(B_m)=e_{2t}+O(e^{-cn})=e+O(e^{-c'm})$. Hence $E(B_m)-me$ has summable increments. Call its limit $2b$, one $b$ per end. Summing the tail gives
\begin{equation}\label{eq:openenergy}
 E(B_m)=me+2b+O(e^{-c'm}).
\end{equation}

\paragraph{Step 5. Trace bounds for fixed networks.}
Let $M=O(L)$ count all cells in a network $H$ and let $K$ bound the sum of the norms of the extra bonds. Cutting those bonds leaves open wires and a constant number of extra spins. Every eigenvalue moves by at most $K$. Thus \eqref{eq:openenergy} gives $E(H)=Me+O(1)$, and $Y_j(t)\le\lambda_t^j$ gives, at any doubling time,
\[
 e^{-tE(H)}\le \tr e^{-tH}\le C e^{Kt}\lambda_t^M .
\]
The constant $C$ accounts for the extra spins. Take a doubling time $t_0=\Theta(\log(L+2))$ large enough that $M|e_{t_0}-e|\le1$. Then $|E(H)-Me_t|=O(1)$ for every doubling time $t\ge t_0$. Two immediate consequences are
\[
 \begin{aligned}
 e^{-O(t)}&\le \lambda_t^{-M}\tr e^{-tH}\le e^{O(t)}
       &&\text{at doubling times }t\ge t_0,\\
 \tr e^{-t(H-E(H)I)}&\le \tr e^{-t_0(H-E(H)I)}
      \le e^{O(t_0)}=\poly(L)
       &&\text{at all times }t\ge t_0.
 \end{aligned}
\]
The second line is monotonicity of each weight. In particular, at any $t=\Theta(L)$ the total weight of all levels at least $g>0$ above the minimum is at most $e^{-tg/2}\poly(L)$ by applying that line at $t/2$. For a unique ground state, replacing the Gibbs state by its projector costs at most twice this weight in trace norm.

\paragraph{Step 6. Comparison of reduced states.}
Suppose $p$ unchanged wire segments of lengths $m_i\ge\alpha L$ separate the observed region from all changes. Choose a doubling time $t\in[\eta L,2\eta L]$ for a small constant $\eta>0$ so $n=t/3\le\alpha L$. Divide each cell by $\lambda_t$. For any observable $X$ on the observed region with $\|X\|\le1$, its Gibbs expectation is $N_X/N_I$, where
\[
 N_X=\langle u_X,Kv\rangle,\qquad
 K=\bigotimes_{i=1}^p(T_t/\lambda_t)^{m_i}
 =QQ^\top+R,\qquad Q=q^{\otimes p},\quad \|R\|\le e^{-c\alpha L}.
\]
The arrays $u_X,v$ hold the two remaining pieces with their connector histories left unsummed. Only $v$ changes. The error bound follows by diagonalizing the product. Every eigenvector orthogonal to $Q$ uses a nonleading eigenvalue in at least one segment.

Step 5 bounds $1/N_I$ by $e^{O(t)}$. It also bounds $\|u_X\|,\|v\|$ by $e^{O(t)}$. Indeed summing the squared entries joins a piece to its conjugate copy along every exposed bond. By step 2 this forms ordinary bonds, with $X$ and its transformed copy inserted for $u_X$. Their product has norm at most one. Since $|\tr(PY)|\le\tr P$ for $P\ge0$ and $\|Y\|\le1$, the normalized trace of the doubled network bounds the squared norm.

Write primes for the changed network. Replacing $K$ by $QQ^\top$ in $N_X N'_I-N'_X N_I$ gives zero because both products have the same four scalar factors in a different order. Every remaining term uses $R$ at least once, giving
\[
 \left|\frac{N_X}{N_I}-\frac{N'_X}{N'_I}\right|
 \le e^{O(t)-c\alpha L}\le\eps
\]
for small enough $\eta$. Taking the supremum over $X$ bounds the trace norm distance. The exponential rate depends only on the number of cuts and the shortest separating length. The starting length can depend on the fixed upper length ratio.

\subsection{Joining stars along their free ends}\label{sec:star}

Cutting the wires in the middle leaves a \emph{star} around each center, with the open wires as its \emph{arms}. We use the preceding estimate to model each join by a unitary near the two free tips. This will let us count low states one star at a time.

A center is a qubit with one to three arms or, to close a ring later, a block $B_1$ or $B_2$ with one arm on each end. We either include all bonds to its arms ($u=1$) or omit them all ($u=0$). In both settings we prove a constant gap above a spin-$1/2$ for a qubit or a singlet for a block, and a uniform lower bound on the overlap between settings.

Take a fixed number of stars and isolated wires, each arm or wire of length in $[L,aL]$ for fixed $a$. A \emph{join} adds a unit bond between two free tips. Make $J$ joins, using each tip at most once, possibly joining a component to itself. Write $H_0,H_1$ for the Hamiltonians before and after the joins and $A_i=H_i-E(H_i)I$.

Joining can split the lowest energies, so the ground projector could lose states we want to count. The filter $F_g(x)=\max\{1-x/g,0\}$ for $x\ge0$ gives all of them weight close to one. It is $1/g$-Lipschitz and equals the ground projector when applied to a shifted Hamiltonian with gap at least $g$.

\begin{lemma}[Joining a fixed number of stars]\label{lem:stars}
In the notation above, suppose there are $q$ qubit centers. The lowest $2^q$ eigenvalues of $H_1$ lie in an interval of width $O(e^{-cL})$, separated from the rest of the spectrum by a constant gap. Their joint spectral subspace carries the same representation of rotations as $q$ free qubits. Moreover,
\[
 E(H_1)=E(H_0)-2bJ+O(e^{-cL}),
\]
where $b$ is the boundary energy in \eqref{eq:openenergy} and $c>0$ is independent of $L$.
\end{lemma}
\begin{proof}
We first compare the filters before and after the joins (steps 1--3), then prove the isolated-star bounds (steps 4--7) and count states (step 8).

\paragraph{Step 1. A unitary near one join.}
Join two $4p$-cell wires with $p=\lfloor L/6\rfloor$. Let $D_0,D_1$ be the Hamiltonians before and after the join and $\phi,\psi$ their singlet ground states. Take $I$ to be the nearest $p$ cells on either side. \Cref{sec:buffer} bounds the change outside $I$ in the Gibbs state, and the open-wire gap lets us pass to the ground states. Thus

\[
 \left\|\tr_I\big(|\phi\rangle\langle\phi|-|\psi\rangle\langle\psi|\big)\right\|_1
 \le\eps .
\]
By Uhlmann's theorem and the fidelity inequalities~\cite[Theorems 3.22 and 3.33]{Watrous}, a unitary $W_j$ on $I$ satisfies $\|W_j\phi-\psi\|^2\le\eps$. We can choose it to preserve rotations. Indeed $M=\tr_{I^c}|\phi\rangle\langle\psi|$ commutes with rotations, and maximizing the overlap means maximizing $\operatorname{Re}\tr(W_jM)$. On a spin block $M=I_{2s+1}\otimes U\Sigma V^*$, use $W_j=I_{2s+1}\otimes VU^*$ to attain the full sum of singular values.

By \eqref{eq:openenergy}, $E(D_1)-E(D_0)=-2b+O(\eps)$. Define
\[
 R_j=W_j^*D_1W_j-D_0+2bI.
\]
Then $\|R_j\phi\|\le\|D_1-E(D_1)I\|\|W_j\phi-\psi\|+O(\eps)=O(\eps)$, allowing a smaller exponential rate. Reversing the argument gives $\|R_jW_j^*\psi\|\le O(\eps)$.

\paragraph{Step 2. The joint energy estimate.}
Use $W=\prod_jW_j$. Each $R_j$ extends just one cell past $W_j$, so these regions are disjoint and agree with the reference wires. The same $W_j$ works for both settings of the distant contacts. We claim
\begin{equation}\label{eq:localjoin}
 R=W^*H_1W-H_0+2bJI=\sum_j R_j,\qquad
 |E(H_1)-E(H_0)+2bJ|\le O(\eps).
\end{equation}
To verify the energy bound, set $R^{(0)}=R$ and $R^{(1)}=WRW^*$. We first claim
\[
 \tr\big((R^{(i)})^2 e^{-tA_i}\big)\le O(\eps)
 \qquad(t\in[\eta L,2\eta L]\text{ as in \Cref{sec:buffer}}).
\]
Indeed each local square $R_j^2$ or $W_jR_j^2 W_j^*$ has exponentially small expectation in its reference state by step 1. Its norm is $O(L^2)$ and at least $3p-1$ unchanged cells remain on either side. The distant-change estimate transfers the expectation to the network Gibbs state. Use $(\sum_j R_j)^2\le J\sum_j R_j^2$ and $\tr e^{-tA_i}\le\poly(L)$ to get the claim.

In particular every ground vector has exponentially small residual. Testing the two ground spaces with $W$ and $W^*$ gives the energy bound in \eqref{eq:localjoin}.

\paragraph{Step 3. Comparison of the spectral filters.}
Take orthonormal eigenbases with $A_0|i\rangle=x_i|i\rangle$, $A_1|j\rangle=y_j|j\rangle$ and put $W_{ji}=\langle j|W|i\rangle$. Write $\mu=E(H_1)-E(H_0)+2bJ$. The entries of $WR$ are $(y_j-x_i+\mu)W_{ji}$. Thus the two traces in step 2 bound the sum
\[
 \sum_{i,j}(e^{-tx_i}+e^{-ty_j})|y_j-x_i|^2 |W_{ji}|^2\le e^{-cL}.
\]
Indeed removing $\mu$ costs at most a factor two and an additive $2\mu^2\sum_{\ell=0,1}\tr e^{-tA_\ell}$ by unitarity, still exponentially small.

If both energies exceed $g$, the two filter values coincide. Otherwise $e^{-tx_i}+e^{-ty_j}\ge e^{-tg}$. Choose any fixed $g>0$ small enough that $2\eta g<c/2$, also below the open-wire gap. The squared Frobenius norm is a sum of squared entries, so
\begin{align}
 \|F_g(A_1)W-WF_g(A_0)\|_{\HS}^2
 &=\sum_{i,j}|F_g(y_j)-F_g(x_i)|^2|W_{ji}|^2 \notag\\
 &\le g^{-2} e^{tg-cL}\le O(\eps).\label{eq:cutloss}
\end{align}
This also bounds the operator norm. Only the shortest separation and the number of cuts affect the rate and $g$. The starting length may depend on $a$.

\paragraph{Step 4. Ground states of a star.}
Take magnetization $m=1/2$ for a qubit center and $m=0$ for a block. Every spin has a vector there, so this sector sees the ground energy and the gap. With contacts on, the graph is a tree. Fix a bipartition and multiply a basis vector by $(-1)^{\sum_{i\text{ of color one}} k_i}$, where $k_i$ is the site's $z$-spin plus its spin label. Each off-diagonal move transfers one unit of $k$ across a bond, so its entry becomes negative.

The moves connect every configuration of fixed sum. To see this, give each site as many binary slots as its maximum $k_i$. Swaps inside a site preserve the counts and swaps across bonds change them by at most one. On this connected slot graph edge swaps generate all permutations.

For large $\alpha$, $\alpha I-H$ is connected and entrywise nonnegative. By Perron--Frobenius, the ground vector in this sector is unique and strictly positive. It overlaps the product of the cell singlets and, if present, an up center qubit. Indeed the isolated cell has a unique positive vector in magnetization zero by the same argument, and its ground spin is zero by spin addition.

The product has spin $m$, so the nonzero overlap forces the ground spin to be $m$. The full ground dimension is $2m+1$.

With contacts off, the center and arms are independent. The open-wire gap from Appendix~\ref{sec:boot} and the fixed size of the central block give a constant gap. The ground state in the chosen magnetization is a product and can again be taken nonnegative in the same signed basis.

\paragraph{Step 5. A sufficient positivity bound.}
Write $A$ for the contacts-on Hamiltonian minus its minimum in this signed basis. Take any two nonnegative unit vectors $x,y$ of magnetization $m$. For each vector allow either contact setting, and assume its expected energy is at most $g/100$ above the corresponding minimum. Steps 6 and 7 prove that for fixed $\tau,\beta>0$,
\begin{equation}\label{eq:positive-link}
 \langle x,e^{-\tau A}y\rangle\ge\beta .
\end{equation}
For the ground vectors with contacts on and off, respectively, $Ax=0$. Thus \eqref{eq:positive-link} immediately gives $\langle x,y\rangle\ge\beta$.

For the gap, suppose $\Delta\le g/100$. A real eigenvector of $A$ at $\Delta$ in this sector has both signs by orthogonality to the positive ground vector. Write it as $p_+-p_-$ with disjoint nonnegative parts. Since $\langle p_+,Ap_-\rangle\le0$, each part satisfies $\langle p_\pm,Ap_\pm\rangle\le\Delta\|p_\pm\|^2$. Normalize them to obtain orthogonal $x,y$. Cauchy--Schwarz for $0\le D=I-e^{-\tau A}\le\tau A$ gives
\[
 \beta\le|\langle x,Dy\rangle|
 \le\sqrt{\langle x,Dx\rangle\langle y,Dy\rangle}\le\tau\Delta .
\]
Thus \eqref{eq:positive-link} implies a gap of at least $\min(g/100,\beta/\tau)$.

\paragraph{Step 6. Localization near the center.}
Temporarily undo the basis signs on $x,y$. Cut each arm after $k=\lfloor r/4\rfloor$ cells, where $r$ is the shortest arm length. In the cut system the filter factors \emph{exactly},
\[
 F_g(A_{\rm cut})=F_g(A_{\rm inner})\otimes|\omega_k\rangle\langle\omega_k|,
\]
because exciting any detached wire costs more than $g$. Here $\omega_k$ is the product of their unique singlets. Apply \eqref{eq:cutloss} at scale $k$ and repeat on the inner star. Stop before the next $k$ falls below a sufficiently large constant $K$. Write $V$ for the ordered product of the undoing unitaries and $\omega$ for the product of detached singlets. By the triangle inequality,
\[
 \|VF_g(A)V^*-F_g(A_{\rm last})\otimes|\omega\rangle\langle\omega|\|
 \le\sum_{k\ge K}Ce^{-ck}<1/100.
\]
Each scale occurs at most once. Both contact settings use the same $V$ and $\omega$ because the cuts are far from the center.

For $z=x,y$ let $A_z$ be its own shifted Hamiltonian. Since $F_g(E)\ge1-E/g$, $\langle z,F_g(A_z)z\rangle\ge1-\langle z,A_zz\rangle/g\ge.99$. Thus $Vz$ has squared projection at least $.98$ onto the last star tensored with $\omega$. Let $x',y'$ be the normalized last-star parts of these projections. Then
\[
 O=V^*(|x'\rangle\langle y'|\otimes I)V,\qquad
 \|O\|=1,\quad |\langle x,Oy\rangle|\ge .98-.02>.9.
\]
The subtracted term bounds the overlap on the orthogonal complement by Cauchy--Schwarz.

This operator preserves magnetization, since all the cuts do and all detached states are singlets. A cut at $k$ acts between distances $5k/6$ and $7k/6$ from the center. These intervals are disjoint across cuts. Only the final cut can enlarge the support of $|x'\rangle\langle y'|$, and its radius is below $4K$. Hence $O$ acts inside the first $8K$ cells of each arm. Return to the signed basis. These signs act separately at each site and preserve the support and magnetization of $O$.

\paragraph{Step 7. A uniform overlap bound.}
Call this fixed central region $C$ and the rest $R$. Write the contacts-on Hamiltonian $H=H_C+H_R+V_\partial$ with $V_\partial$ the crossing terms. Only $H_C$ changes when contacts are off. Set $A_R=H_R-E(H_R)I$ and choose a constant $M\ge1+2(\|H_C\|+\|V_\partial\|)$ large enough for both choices of $H_C$. Then $|E(H)-E(H_R)|\le\|H_C\|+\|V_\partial\|$ and $\langle y,(I\otimes A_R)y\rangle\le M$, taking $g\le1$. With $\tau=1/(100M)$, the scalar inequality $(1-e^{-z})^2\le z$ for $z\ge0$ gives
\[
 |\langle x,(O\otimes e^{-\tau A_R})y\rangle|
 \ge .9-\sqrt{\tau M}=.8 ,
\]
where $O$ now denotes its action on $C$.

In the signed basis $-A\ge_{\rm ent}-H_C\otimes I-I\otimes A_R-MI$ entry by entry, since $-V_\partial$ has nonnegative off-diagonals. Add a common scalar identity to make both matrices entrywise nonnegative. Products preserve the order, so the exponential series gives
\[
 e^{-\tau A}\ge_{\rm ent}e^{-\tau M}e^{-\tau H_C}\otimes e^{-\tau A_R}.
\]
Within each magnetization of $C$, every entry of $e^{-\tau H_C}$ is positive by connectivity as in step 4. The minimum $\mu$ of these finitely many entries is positive and independent of the arm lengths. This matrix therefore dominates $\mu$ times the entrywise absolute values of $O$. Since $x,y,e^{-\tau A_R}$ are entrywise nonnegative,
\[
 \langle x,e^{-\tau A}y\rangle\ge .8\mu e^{-\tau M}=:\beta>0 .
\]
This proves \eqref{eq:positive-link}. The central comparison works for sufficiently long arms. The finitely many shorter stars at fixed length ratio have positive gaps and overlaps by step 4, so we can decrease the two bounds to cover them.

\paragraph{Step 8. Dimension and spin content of the low-energy space.}
With $q$ qubit centers, decrease $g$ below all the isolated gaps. Then $F_g(A_0)$ is a rank-$2^q$ projector. By \eqref{eq:cutloss}, $F_g(A_1)$ is within $\eps$ of $WF_g(A_0)W^*$. Eigenvalue perturbation gives exactly $2^q$ eigenvalues near one, the rest at most $\eps$. Thus the first $2^q$ energies are within $g\eps$ of the minimum and the rest at least $g(1-\eps)$ above it. Applying the same argument separately in each total spin gives identical spin counts because $W$ preserves rotations. The energy statement follows from \eqref{eq:localjoin}.
\end{proof}

Taking $q=0$ and joining the free ends of a bare wire shows, in particular, that the resulting ring has a unique singlet ground state and a constant gap.

\subsection{Normalization and parity of the transfer matrix}\label{sec:high}

Counting low states leaves open how far apart their energies are. We first remove their common energy by accounting for cells, free ends and centers. Then we use a half-turn to cancel the dominant contribution to the trace and expose the small term that carries the interaction. Fix a positive ratio $t/L$.

\paragraph{Bulk and boundary energies.}
For a center $v$ with $k_v$ arms and contact strength $u$ define
\[
 f_v(u)=E(\text{isolated star with all arms of length }L)-k_v(Le+b).
\]
Attaching $j=\Theta(L)$ more cells to an arm changes the minimum by
$E(B_j)-2b+O(\eps)=je+O(\eps)$ by \eqref{eq:localjoin} and \eqref{eq:openenergy}. Compare two arm lengths by extending both to a third, longer by $\Theta(L)$ than either. For a star with lengths $m_i$ the energy is therefore
$f_v(u)+\sum_i(m_i e+b)+O(\eps)$.

Each subsequent join subtracts $2b$ and uses up two ends. All low energies of a fixed joined graph are consequently within $O(\eps)$ of
\begin{equation}\label{eq:offset}
 E_*=n e+l b+\sum_v f_v(u_v).
\end{equation}
Here $n$ counts cells outside the centers and $l$ counts free tips. For example, closing an isolated wire leaves $l=0$ and no centers, giving $E_{\rm ring}(m)=me+O(\eps)$.

\paragraph{Two rotation operators.}
Use the normalized transfer matrix $M=e^{te}T_t$. In a second matrix $M_X$, insert $U=\exp(i\pi S^x_{\rm tot})$ at the end of the product inside each cell trace, using the rotation on that cell. Multiplying the insertions gives the global rotation. Both matrices are real symmetric by tip exchange and the conjugation rule of \Cref{sec:buffer}. A half-turn about $z$ multiplies the $x,y$ components by $-1$ and leaves $z$ alone. Its action on a history $v$ is
\[
 S|v\rangle=(-1)^{\#\{\ell:v_\ell=1\ \mathrm{or}\ 2\}}|v\rangle .
\]
Each whole cell has integer spin. Conjugation by the half-turn takes its $U$ to $U^{-1}=U$. Thus $SAS=A$ for either $A=M,M_X$. Inserting $S$ on one connector flips exactly the two indicated components of that bond. Call the spaces $S=+1,-1$ even and odd.

\paragraph{The dominant vector is even.}
For any $k=\Theta(L)$, the singlet ground states contribute one to the normalized traces, with or without the rotation. By the gaps, \eqref{eq:offset} and the excited-weight bound,
\[
 \tr A^k=1+O(\eps),\qquad f^\top A^k f=e^{-2tb}(1+O(\eps)).
\]
For even $k$, $\tr A^{2k}/(\tr A^k)^2=1+O(\eps)$. After dividing the eigenvalues of $A^k$ by their sum, the largest is at least their sum of squares. Hence a single eigenvalue of $A^k$ is $1+O(\eps)$ and all others sum to $O(\eps)$. The corresponding eigenvalue of $A$ is positive by the trace at $k+1$. The same bounds for odd powers follow by multiplying the previous even power by $A$, which has norm $1+O(\eps)$. Let $q$ span this unique leading line, with $\langle q,f\rangle\ge0$. For $v=e^{tb}A^k f$,
\[
 \norm v^2=e^{2tb}f^\top A^{2k}f=1+O(\eps),\qquad
 v^\top A^{2k}v=e^{2tb}f^\top A^{4k}f=1+O(\eps).
\]
Hence $|\langle q,v\rangle|^2=1+O(\eps)$. Since $v$ is even and $q$ has definite parity, $q$ is even. We have proved
\[
 {\norm{A^k-qq^\top}_1\le O(\eps),\qquad
 \norm{e^{tb}A^kf-q}\le O(\eps).}
\]
For $M$ every simultaneous rotation acts on the three nonzero labels by its ordinary real rotation matrix. The leading line is unique, so all rotations fix $q$ by continuity. For $M_X$ we only need the parity statement.

\paragraph{The odd contribution.}
Keeping only the leading projection would erase the effect we need. For example, if $A=\operatorname{diag}(1,-r)$ and $S=\operatorname{diag}(1,-1)$ with $0<r<1$, the traces of $A^k$ and $SA^k$ differ by $2r^k$ for even $k$, entirely from the second coordinate. In general, put $P_-=(I-S)/2$. For even $k$,

\[
 \tr A^k-\tr(SA^k)
 =2\tr(P_- A^k)
 =2\sum_{j:\,S_j=-1}|\lambda_j(A)|^k.
\]
Here $S$ and $A$ have a common orthonormal eigenbasis. The advantage of an even ring is that every surviving term has the same sign.

\section{The effective interaction of a single wire}\label{sec:signal}

The ring trace counts all odd directions. How much of this contribution reaches two endpoint qubits? We need both the sign and the size of their interaction as a function of length.

For degrees $d_1,d_2\in\{1,2,3\}$, join two qubits by an $m$-cell wire, $m\in[L,2L]$, and attach $d_i-1$ free arms of length $L$ to qubit $i$. Call this graph the \emph{pair}. By \Cref{lem:stars} its four low states form a singlet and a triplet with energies $E_s,E_t$. Since $\s_1\cdot\s_2$ has eigenvalues $-3/4$ and $1/4$, the coupling is
\[
 J_m=J(m,d_1,d_2)=E_t-E_s .
\]
The upper bound $|J_m|\le O(e^{-cL})$ from \eqref{eq:offset} allows $J_m=0$. For a lower bound we first measure the effect of twisting a bond on a ring, then compare the ring and the pair on their common wire.

\subsection{Measuring the decay rate with loops on a ring}

A half-turn detects the splitting without requiring an accurate common energy. Take $B$ proportional to $L$. The rotation $U=\exp(i\pi S^x_{\rm tot})$ has trace $1$ on the singlet and $-1+1-1=-1$ on the triplet. Their contribution to $\tr(Ue^{-BH})$ is
\[
 e^{-BE_s}-e^{-BE_t}=e^{-BE_s}(1-e^{-BJ_m}).
\]
On the ring, subtracting the twisted trace isolates the odd part of the transfer matrix. We will count loops that cross the twisted bond an odd number of times. Constructing one such loop gives a lower bound at one length. Comparing powers of the same matrix then gives a common decay rate $\rho$.

\paragraph{Expansion in singlet projectors.}
All graphs in this counting argument are bipartite. This is why we use rings with an even number of cells. Each spin one can be represented by two qubits restricted to their symmetric subspace. Replace every interaction with that spin by the sum of interactions with the two qubits. The sum commutes with their swap, so inserting $(I+\mathrm{Swap})/2$ once in the trace imposes exactly the required restriction.

On edge $e=ij$ let $q_e=I/4-\s_i\cdot\s_j$, the singlet projector. Changing basis by $iY$ on one color sends the singlet to $(|00\rangle+|11\rangle)/\sqrt2$ up to sign. Thus in this basis
\[
 (q_e)_{ab,cd}=\tfrac12\delta_{a,b}\delta_{c,d}.
\]
For edge strengths $w_e\ge0$, remove the common scalar $e^{-t\sum_e w_e/4}$ from the filter and expand the rest as
\[
 e^{t\sum_e w_e q_e}
 =\sum_{j\ge0}\frac{t^j}{j!}\sum_{e_1,\ldots,e_j}
 \left(\prod_{\nu=1}^j w_{e_\nu}\right) q_{e_1}\cdots q_{e_j}.
\]
A \emph{word} is an ordered list $(e_1,\ldots,e_j)$. Use the computational basis to multiply the matrices in a word. Each gate equates its two input bits and separately equates its two output bits. Every other bit is copied. The trace connects final bits to initial bits, either directly or with a swap at each split spin one.

Each bit now has two equality constraints incident on it. The resulting graph is a union of cycles, called \emph{loops}~\cite{AN}. All bits on one cycle must agree. With $b$ cycles and $s$ split spins, the weight for a fixed word and fixed swap choices in the ordinary trace is
\[
 \frac{t^j}{j!}\Big(\prod_\nu w_{e_\nu}\Big)2^{-s-j}2^b .
\]
For example, the word $(12,23)$ on three qubits takes bits $a,b,c$ to $x,x,c$ with $a=b$, then to $x,y,y$ with $x=c$. Closing the trace forces all five variables to agree. The two assignments give $\tr(q_{23}q_{12})=2/4=1/2$.

Inserting one gate reconnects two links, which can join two cycles, split one, or leave the number unchanged. Consequently the factor $2^{b-j}$ changes by a ratio between $1/4$ and $1$. We use the ordinary weights normalized to sum to one as a probability distribution.

\paragraph{Twisted bonds and global rotations.}
A \emph{twist} conjugates a specified bond by a half-turn about $z$ on just one end. The corresponding gate entries become $\tfrac12(-1)^{a+c}\delta_{a,b}\delta_{c,d}$. Each equality across this bond contributes a sign $(-1)^x$ for its bit $x$. If one cycle crosses the specified bond $r$ times, summing over its bit gives $1+(-1)^r$. Hence, for the ordinary and twisted traces $Z,\widehat Z$,
\[
 \frac{Z-\widehat Z}{Z}
 =\Pr[\text{some cycle crosses the specified bond an odd number of times}].
\]

Inserting $U$ instead of twisting a bond puts $iX$ on every qubit of the first color and $-iX$ on every qubit of the other color after the basis change. Each final-to-initial connection now flips its bit. A cycle still has two assignments if it contains an even number of flips, and none otherwise. For color sizes $n_1,n_2$ in qubits,
\[
 \frac{\tr(Ue^{-tH})}{Z}
 =i^{n_1-n_2}\Pr[\text{every cycle has an even number of flips}].
\]
In particular, surviving lists all have the same phase.

\paragraph{A lower bound from two matchings.}
Take $B=CL$ for a sufficiently large constant $C$, and let $k_0$ be even nearest $L$. Put $P_-=(I-S)/2$, the projection onto histories that change sign under $S$. On the $k_0$-cell ring at $t=B$, twisting one connector inserts $S$ in the matrix trace. We claim
\[
 \frac{2\tr(P_- M^{k_0})}{\tr M^{k_0}}=\frac{Z-\widehat Z}{Z}\ge e^{-15k_0}.
\]
Write $Q=\sum_e q_e$ on the split ring and use three separate lists for
$e^{BQ}=e^Q e^Q e^{(B-2)Q}$. Fix the last list and the swap choices. The first two lists can force the desired cycle. Go around the ring visiting $a_i$, the first qubit of $D_i$, then $b_i$ in each cell. The $3k_0$ edges on this cycle alternate between two disjoint matchings. Use each edge of the first matching once in the first list, and each edge of the second once in the second list, with no other gates in either. At the interface of the two lists, the equalities alternate between the matchings and form a whole cycle. It crosses the twisted connector exactly once.

Relative to two empty lists, all orderings of these gates have combined weight at least $4^{-3k_0}$ times the empty weight. Indeed gates in each matching act on disjoint sites, so summing orders cancels each factorial. There are $5k_0$ split bonds, so \emph{all} choices for the two lists have weight at most
\[
 \left(\sum_{j\ge0}\frac{(5k_0)^j}{j!}\right)^2=e^{10k_0}
\]
times the empty weight. The ratio is at least $e^{-(10+3\log4)k_0}\ge e^{-15k_0}$, independently of everything we fixed.

\paragraph{The rotation error.}
We need the ring signal to survive the rotation $U$ used for the pair. For either ring Hamiltonian $H$ put $G=e^{-L(H-k_0 eI)}$. We start at times $L,2L$ to obtain a bound independent of $C$. By \Cref{sec:high}, each of $\tr G$, $\tr(UG)$ and $\tr G^2$ is $1+O(e^{-cL})$. The twist leaves the leading term unchanged since $Sq=q$ at both times. For the largest eigenvalue $\lambda$ of $G$ and $C\ge1$, positivity gives
\[
 \frac{\tr G^2}{\tr G}\le\lambda\le\tr G,\qquad
 \lambda^C\le\tr G^C\le(\tr G)^C.
\]
Thus $\tr G^C=1+O(Ce^{-cL})=1+O(e^{-cL/2})$ for each fixed $C$ and $L\ge L_0(C)$.

Since $U^2=I$, $Q_-=(I-U)/2$ projects onto the $-1$ eigenspace of $U$. Even with the twist, $U$ commutes with $H$ because a half-turn about $x$ inverts the $z$ half-turn without changing its action by conjugation. Thus $Q_-G$ is positive semidefinite with $\tr(Q_-G)=\tfrac12[\tr G-\tr(UG)]\le e^{-c'L}$. The same power inequality gives
\[
 \tr G^C-\tr(UG^C)
 =2\tr((Q_-G)^C)\le2\big[\tr(Q_-G)\big]^C\le2e^{-c'CL}.
\]
Thus at $B=CL$ the two rotation errors together are negligible compared with the lower bound $e^{-15k_0}\tr G^C$ for the ordinary ring once $c'C>15$.

\paragraph{A common exponential rate.}
For $A=M,M_X$ and even $k$, put $w_A(k)=\tr(P_- A^k)$ at $B$. We just proved $w_{M_X}(k_0)=(1+o(1))w_M(k_0)$. Set $\rho=w_M(k_0)^{1/k_0}$. The two matchings give $\rho\ge e^{-40}=:r_-$. Also, $2w_M(k_0)$ is the difference of the two normalized traces $\tr G^C$, hence is $O(e^{-cL/2})$. Since $k_0=L+O(1)$, this gives $\rho\le r_+<1$ independently of $C$.

To compare lengths, let $j$ be even nearest $\sqrt L$. At this shorter length, the ring gap $g>0$ and \eqref{eq:offset} give
\[
 \tr A^j\le e^{B|E_{\rm ring}(j)-je|}(1+12^j e^{-gB})=1+o(1)
\]
because $B e^{-\Omega(j)}=o(1)$. Now take the finite matrices before the product formula limit, with enough steps that $\tr A^j\le2$. Let $r$ be the largest absolute eigenvalue on the $S=-1$ subspace. For even $k=\Theta(L)$,
\[
 r^k\le w_A(k)=\sum_{i:\, S_i=-1}|\lambda_i|^k
 \le r^{k-j}\tr A^j\le 2 r^{k-j}.
\]
At $k=k_0$ this gives $r\ge e^{-40}$ for large $L$. Thus $0\le\log w_A(k)-k\log r\le\log 2+40j$. Subtracting $k/k_0$ times the estimate at $k_0$ cancels $\log r$.

In the product formula limit, $w_A(k_0)=(1+o(1))\rho^{k_0}$ for both matrices. We obtain
\begin{equation}\label{eq:odd}
 \tr(P_- A^k)=\rho^k e^{O(\sqrt L)}\quad(k\text{ even}),\qquad
 \norm{P_- A^m}_{\HS}=\rho^m e^{O(\sqrt L)} .
\end{equation}
The second estimate holds for either parity since the squared Frobenius norm is $w_A(2m)$. For lengths between fixed positive multiples of $L$, the same $r_\pm$ and constants in $O(\sqrt L)$ work for every sufficiently large fixed $C$ once $L\ge L_0(C)$. In particular, they work at both $B$ and $2B$.

\subsection{Comparing the ring and the pair}\label{sec:mark}

To transfer the lower bound to the pair, we bound the ring contribution \emph{from above} by the pair contribution times a controlled factor. Both bounds will use the probability that two marks on the common wire in \Cref{fig:tests} lie on the same loop.

The cost depends on how long the end bonds, called contacts, are present. Split the evolution into $n=\lfloor\sqrt L\rfloor$ factors of duration $\tau=B/n$ and switch on the contacts only at positions $T\subseteq[n]$, giving
\[
 u_j=\mathbf1_{j\in T},\qquad \prod_{j=1}^n e^{-\tau H(u_j)},\qquad t_T=\tau |T|.
\]
Only $T=[n]$ gives the physical evolution $e^{-BH(1)}$. We compare two experiments.
\begin{itemize}
\item In experiment $R$, close the wire through $d=1$ or $2$ extra cells so $m+d$ is even. Switch both closing contacts together. Let $W_R(T)$ be the ordinary trace minus the trace with one closing contact twisted throughout.
\item In experiment $P$, attach the two endpoint qubits and their auxiliary arms. Switch all $d_1+d_2\le6$ qubit contacts together. Let $W_P(T)$ be the trace with $U$ inserted.
\end{itemize}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,font=\small]
\draw[rust,thick] (6.86,.4)--(7.6,.4) (12.7,.4)--(13.44,.4);
\draw[rust,thick] (0,.4)--(-.45,.4)--(-.45,1.52)--(1.35,1.52)
 (5.1,.4)--(5.55,.4)--(5.55,1.52)--(3.75,1.52);
\foreach \x in {0,7.6}{
 \draw[fill=sea!6,draw=sea,rounded corners=3pt] (\x,0) rectangle ++(5.1,.8);
 \node at (\x+2.55,.4) {$m$ cells};
}
\draw[draw=ink,fill=ink!5,rounded corners=3pt] (1.35,1.17) rectangle (3.75,1.87);
\node at (2.55,1.52){$1$ or $2$ cells};
\node[rust] at (.6,1.78){$u$};\node[rust] at (4.5,1.78){$u$};
\foreach \x in {6.86,13.44}{\fill[ink] (\x,.4) circle(3pt);}
\node[rust] at (7.2,.7){$u$};\node[rust] at (13.08,.7){$u$};
\node at (10.15,1.5){One qubit at each end};
\node[ink] at (2.55,-.4){Ring test $R$};
\node[ink] at (10.15,-.4){Pair test $P$ for degree one};
\end{tikzpicture}
\caption{The two experiments share the same $m$-cell segment. In each factor the orange bonds are all absent ($u=0$) or all present ($u=1$). The pair is shown for $d_1=d_2=1$. At larger degrees the additional arms switch together with the displayed bonds.}\label{fig:tests}
\end{figure}

Let $Z_i(0)$ be the ordinary trace when all contacts are off, and let $p_i$ count the switched bonds. Remove the scalar contributed by these bonds and define
\[
 A_i(T)=e^{p_i t_T/4}|W_i(T)|/Z_i(0).
\]
The word expansion is now a sum of nonnegative weights. In $R$ only words with an odd crossing contribute. In $P$ all surviving words have phase $(-1)^m$, since each cell contributes two qubits of each color and the centers have distance $3m+1$. Thus
\[
 T\subseteq T'\ \Longrightarrow\ A_i(T)\le A_i(T').
\]

\paragraph{Two marks on the common segment.}
View $t^j/j!$ in the word expansion as the volume of $0<t_1<\cdots<t_j<t$. Thus each gate has an insertion time. Sorting these times merges the lists of gates on different bonds and counts each ordering once.

For nonempty $T$, sample the detached wire with its ordinary weights. Mark each tip at an independent uniform time in the intervals selected by $T$. Let $p$ be the probability that the marks lie on the same cycle.

Why these marks? Inserting $l$ left and $r$ right contact gates gives a volume $t_T^{l+r}/(l!\,r!)$ before the bit constraints. We can sample their times independently and then sort on each side. Any left and right gate chosen before sorting therefore have exactly the distribution of our marks.

\paragraph{Ring upper bound.}
A cycle crossing one contact oddly crosses the other oddly too. Some segment inside the wire therefore joins the two contacts. After deleting all contact gates its ends lie on the same detached cycle. A union bound over the $lr$ possible pairs costs $lrp$. Inserting a projector increases the cycle count by at most one, canceled by its factor $1/2$. Thus
\[
 A_R(T)\le p\sum_{l,r\ge0}lr\,\frac{t_T^{l+r}}{l!r!}
 =p\,t_T^2e^{2t_T}.
\]

\paragraph{Pair lower bound.}
Keep just one gate to each tip and no other contact gates. Ignoring the common phase, tracing out a center gives
\[
 \tr_{\rm center}[(X\otimes I)q_e]
 =\tfrac12\sum_{a,c=0}^1\langle c|X|a\rangle |a\rangle\langle c|=X/2.
\]
Dividing also by the two detached center dimensions gives a factor $1/16$. The gates place a flip at each mark. If the marks share a cycle, its flip parity is unchanged.

On each detached wire or arm the total excited weight relative to the unique singlet ground state is at most one at time $L$ by step 5 of \Cref{sec:buffer}. The gap $g>0$ therefore bounds this weight at time $B$ by $e^{-g(B-L)}$. Since $U$ fixes the singlet, the probability of some cycle having odd flip parity is
\[
 1-\frac{\tr(Ue^{-BH_{\rm piece}})}{\tr e^{-BH_{\rm piece}}}
 \le 2e^{-g(B-L)}.
\]
Choose $A>2|\log r_-|+2$ and $C>1+A/g$. Summing over the at most five pieces gives a total failure probability at most $e^{-AL}$ for large $L$. Thus $A_P(T)\ge t_T^2(p-e^{-AL})/16$. Eliminating $p$ gives
\begin{equation}\label{eq:glue}
 A_R(T)\le e^{2t_T}\big(16 A_P(T)+t_T^2 e^{-AL}\big).
\end{equation}
This also holds for $T=\emptyset$ since both signals vanish.

\subsection{Keeping the contacts on for only a few factors}\label{sec:complex}

With all contacts on, the factor $e^{2B}$ in \eqref{eq:glue} could overwhelm the interaction. We can afford $e^{O(\sqrt L)}$, so we want the contacts on for only a bounded number of factors, each of duration $\Theta(\sqrt L)$. To find such a setting we approximate each factor at the wire ends by a projection. After accounting for the overlaps of adjacent projections, inclusion--exclusion will show that terms depending on many settings are small.

First remove the energy associated with each choice of contacts and divide by the expected size $\rho^m$ of the interaction. For either experiment define
\[
 F_i(T)=\rho^{-m}\exp\left(\tau\sum_j E_{*,i}(u_j)\right)W_i(T).
\]
For $T=[n]$ write $Z_i(1)$ for the ordinary trace. By \eqref{eq:offset}, $e^{B E_{*,i}(1)} Z_i(1)$ approaches one for the ring and four for the pair. Hence $|F_i([n])|$ agrees with the ratio $|W_i([n])|/(\rho^m Z_i(1))$ up to constant factors. At any setting, substitution gives
\begin{equation}\label{eq:signal-scale}
 |F_i(T)|=c_i\,\rho^{-m} A_i(T)e^{a_i t_T},\qquad
 \begin{aligned}
 c_i&=e^{B E_{*,i}(0)} Z_i(0)=\Theta(1),\\
 a_i&=E_{*,i}(1)-E_{*,i}(0)-p_i/4=O(1).
 \end{aligned}
\end{equation}
Indeed the detached graph has a constant number of low states and changing a bounded number of bonds costs bounded energy.

\begin{lemma}[Changing a bounded number of factors]\label{lem:move}
For $i=R,P$ we have $|F_i(T)|\le e^{O(n)}$ for every $T$. Suppose some setting has $|F_i(T)|\ge e^{-Kn}$ for fixed $K$. Starting from either all-on or all-off, one can flip at most $k$ positions and obtain $|F_i|\ge e^{-K'n}$, where $k,K'$ depend on $K$ but are independent of $L$.

\end{lemma}
\begin{proof}
The key observation is that each projection error can involve only its own setting and its two neighbors (\Cref{fig:errors}).

\paragraph{Step 1. Separating the endpoint factors.}
Keep the nearest $n$ cells on every arm with its center. In $R$ the closing block is the center. Leave the history indices at these cuts open, giving an array $\Gamma_T$ for the short pieces together. Include the rotation on these pieces for $P$. Assign each center $v$ with $k_v$ arms the normalization $\exp(\tau\sum_j[f_v(u_j)+k_v n e])$. Then
\[
 F_i(T)=\mathcal L(\Gamma_T),\qquad
 \|\mathcal L\|\le O(1)\rho^{-m}\|P_- A^{m-2n}\|_{\HS}\le e^{O(n)}.
\]
Here $A=M$ for the ring and $A=M_X$ for the pair at time $B$. The remaining pieces are independent of $T$. To see why $P_-$ appears, move the ring twist to a cut by rotating all intervening cells by a half-turn about $z$. Subtraction inserts $I-S=2P_-$. For the pair the same rotation on one endpoint sends its $U$ to $-U$ because this piece has one qubit and otherwise whole cells. Each auxiliary arm of the isolated pair has length $L$, so its remaining $L-n$ cells supply an even vector $e^{Bb}M_X^{L-n}f$ of norm $1+O(\eps)$.

Thus the remaining index on the main wire is odd. Apply Cauchy--Schwarz to the arrays and use \eqref{eq:odd} with $\rho^{-2n}=e^{O(n)}$.

\paragraph{Step 2. Projection estimates for the doubled system.}
For lists $u_j=\mathbf1_{j\in T}$ and $v_j=\mathbf1_{j\in T'}$, summing over the same exposed histories joins two copies of each short piece at the cuts. Hence
\[
 \langle\Gamma_T,\Gamma_{T'}\rangle
 =\tr\left(\mathcal U\prod_j K(u_j,v_j)\right),\qquad
 K(u,v)=e^{-\tau(H_{\rm double}(u,v)-E_{*,{\rm double}}(u,v))}.
\]
The doubled system has dimension $e^{O(n)}$. The insertion $\mathcal U$ is identity for the ring and the global rotation for the pair. The conjugation rule of \Cref{sec:buffer} fixes $i\s$, dot products and $U$ and preserves the order of factors. Use the same step count in each copy and take the product-formula limit after forming inner products.

Let $J_u$ be an isometry identifying the spin coordinates with the ground space of the isolated short stars at setting $u$. Its domain is the same at either setting. The remote joining unitary $V$ in \eqref{eq:localjoin} is independent of both choices. With $D_{uv}=V(J_u\otimes J_v)$,
\begin{equation}\label{eq:blockprojection}
 K(u,v)=D_{uv}D_{uv}^*+R_{uv},\qquad \|R_{uv}\|\le e^{-cn}.
\end{equation}
Indeed \eqref{eq:cutloss} and \Cref{lem:stars} identify the joined low projector up to this error. The low energies differ from the reference by $O(e^{-cn})$ by \eqref{eq:offset}, and the rest have a constant gap. Use $\tau=\Theta(n)$ and decrease $c$ if necessary. Extending the reference arms by doubling from $n$ to $L$ costs only $\sum_{j\ge0}O(e^{-c2^jn})$. In particular $\|\Gamma_T\|^2\le e^{O(n)}(1+e^{-cn})^n$, proving the first bound of the lemma.

\paragraph{Step 3. Overlaps of adjacent factors.}
Choose $J_u$ as a tensor product over the stars. On each star the two isometries respect rotations, so their inner product is a scalar times the identity by Schur's lemma. Choose phases using the nonnegative ground vectors of \Cref{sec:star}. Step 7 there gives an overlap of at least $\beta$ on each star. Multiplying over the fixed number of stars gives
\[
 J_u^*J_v=b(u,v)I,\qquad b(u,u)=1,\qquad b(0,1)=b(1,0)\ge b_0>0.
\]
\paragraph{Step 4. Dependence on the contact settings.}
Read indices cyclically and divide the arrays by their adjacent overlaps,
\[
 G_T=\frac{\Gamma_T}{\prod_j b(u_j,u_{j+1})},\qquad
 f(T)=\mathcal L(G_T).
\]
This costs at most $b_0^{-n}=e^{O(n)}$. Expand each $K$ in $\langle G_T,G_{T'}\rangle$ using \eqref{eq:blockprojection}. Write $D_j=D_{u_jv_j}$. Since the same joining unitary occurs at every position, $D_j^*D_{j+1}=b(u_j,u_{j+1})b(v_j,v_{j+1})I$. Thus a run of projections collapses to its two ends,
\[
 \frac{D_aD_a^*\cdots D_bD_b^*}
 {\prod_{j=a}^{b-1}b(u_j,u_{j+1})b(v_j,v_{j+1})}=D_aD_b^*.
\]
Both summands in \eqref{eq:blockprojection} commute with $\mathcal U$, so we may start the trace at any error. With no errors only the trace of the fixed spin rotation remains. With $k$ errors only their positions and immediate neighbors matter, at most $3k$ settings in all (\Cref{fig:errors}). The term is bounded by $e^{O(n)-cnk}$ by the dimension, the overlap bound and the $k$ error norms.

\begin{figure}[tbp]
\centering
\resizebox{.79\linewidth}{!}{%
\begin{tikzpicture}[x=1.12cm,y=1cm,font=\small]
\foreach \i in {1,...,12}{
 \def\shadeA{greybox}\def\labelA{P}

 \ifnum\i=3 \def\shadeA{rust}\def\labelA{R}\fi
 \ifnum\i=9 \def\shadeA{rust}\def\labelA{R}\fi
 \ifnum\i=2 \def\shadeA{sea}\fi
 \ifnum\i=4 \def\shadeA{sea}\fi
 \ifnum\i=8 \def\shadeA{sea}\fi
 \ifnum\i=10 \def\shadeA{sea}\fi
 \filldraw[draw=\shadeA,fill=\shadeA!10,rounded corners=1.5pt](\i-.405,-.36)rectangle(\i+.405,.36);
 \node[\shadeA]at(\i,0){$\labelA$};
 \node[slate,font=\scriptsize]at(\i,.65){\i};
}
\foreach \i in {3,9}{
 \draw[sea,thick](\i-1.4,-.48)--++(0,-.17)--++(2.8,0)--++(0,.17);
 \node[sea] at(\i,-.95){Three positions};
}
\end{tikzpicture}%
}
\caption{A term with two remainders $R$. After adjacent overlaps cancel, only the settings at positions 2--4 and 8--10 can affect this term.}\label{fig:errors}
\end{figure}

\paragraph{Step 5. A bounded number of changes.}
Start at either uniform setting. Write $G[S]$ for the array after flipping positions $S$, and similarly $f[S]$. Inclusion--exclusion gives
\[
 \Delta_S G=\sum_{T\subseteq S}(-1)^{|S|-|T|}G[T],\qquad
 f[R]=\sum_{S\subseteq R}\mathcal L(\Delta_S G).
\]
Indeed each $T\subsetneq R$ misses a bit, and including or excluding that bit in $S$ gives opposite signs. For instance, $G[\{1,2\}]-G[\{1\}]-G[\{2\}]+G[\emptyset]$ cancels anything independent of either bit.

Expand $\|\Delta_S G\|^2$ into inner products and then into choices of errors. A term missing any position in $S$ cancels by the same sign pairing. Step 4 forces at least $|S|/3$ errors. There are at most $8^n$ terms, counting the two subsets and the error positions. Thus
\[
 \|\Delta_S G\|^2\le e^{O(n)-cn|S|/3},
 \qquad |\mathcal L(\Delta_S G)|\le e^{O(n)-cn|S|/6}.
\]
Choose $R$ reaching the given setting. Since $|f[R]|\ge e^{-Kn}$, some summand has magnitude at least $2^{-n}e^{-Kn}$. The bound above forces $|S|=O(1)$. Expanding $\Delta_S G$ gives some $T\subseteq S$ with $|f[T]|\ge 2^{-n-|S|}e^{-Kn}$. Restoring the overlaps loses at most a factor $b_0^{-n}$, as required.
\end{proof}

\subsection{The singlet--triplet splitting}\label{sec:finish}

We now follow \Cref{fig:comparison}. Use \Cref{lem:move} to switch off most contacts on the ring, change to the pair using \eqref{eq:glue}, then restore the contacts. Call a setting $T$ \emph{large for $i$} if $|F_i(T)|\ge e^{-Kn}$ for a constant $K$ independent of $L$. We may enlarge $K$ a fixed number of times.

\begin{figure}[tbp]
\centering
\resizebox{.9\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round]
\foreach \x/\lab in {0/{All on},5.7/{Few on},11.4/{Few off}}{
 \node[ink] at (\x,2.38){\lab};
}
\foreach \y/\name/\co in {1.55/{Ring}/rust,-.30/{Pair}/sea}{
 \node[anchor=east,\co,font=\bfseries] at (-1.6,\y){\name};
 \foreach \x in {0,5.7,11.4}{
  \ifdim\y pt>0pt\ifdim\x pt>10pt\def\skipcell{1}\else\def\skipcell{0}\fi\else\def\skipcell{0}\fi
  \ifnum\skipcell=0
  \foreach \i in {0,...,7}{
   \def\bg{\co}
   \ifdim\x pt>1pt\ifdim\x pt<10pt
    \def\bg{white}
    \ifnum\i=2\def\bg{\co}\fi
    \ifnum\i=5\def\bg{\co}\fi
   \else
    \ifnum\i=1\def\bg{white}\fi
    \ifnum\i=7\def\bg{white}\fi
   \fi\fi
   \draw[\co,fill=\bg,rounded corners=.6pt](\x+.38*\i-1.465,\y-.206)rectangle++(.27,.412);
  }
  \fi
 }
}
\draw[rust,->,very thick](1.65,1.55)--(4.05,1.55)node[midway,above]{\hypersetup{linkcolor=rust}\Cref{lem:move}};
\draw[ink,->,thick](5.7,1.15)--(5.7,.1)node[midway,right]{\hypersetup{linkcolor=ink}\eqref{eq:glue}};
\draw[sea,->,very thick](7.35,-.3)--(9.75,-.3)node[midway,above]{\Cref{lem:move}};
\draw[sea,->,very thick,rounded corners=3pt](11.4,-.68)--(11.4,-1.23)--(0,-1.23)--(0,-.68);
\node[sea]at (5.7,-1.59){Monotonicity of the word count $A_P$};
\end{tikzpicture}%
}
\caption{The comparison starts with the fully coupled ring (upper left) and ends with the fully coupled pair (lower left). Each box represents a factor, filled when its contacts are present. Only the vertical step changes the graph.}\label{fig:comparison}
\end{figure}

\paragraph{A sparsely coupled ring.}
At full strength the ring has $m+d$ cells, with $d\in\{1,2\}$. By \eqref{eq:odd} its signal divided by the ordinary trace is $2w_M(m+d)/\tr M^{m+d}=\rho^m e^{O(n)}$. Thus $[n]$ is large for the ring. \Cref{lem:move} starting at all-off gives a large $T$ with $|T|=O(1)$.

\paragraph{Changing the graph.}
Now $t_T=O(n)$. Substitute \eqref{eq:signal-scale} into \eqref{eq:glue} and use $\rho^{-m}\le e^{2L|\log r_-|}$,
\[
 |F_R(T)|\le e^{O(n)}
 \left(|F_P(T)|+t_T^2e^{-(A-2|\log r_-|)L}\right).
\]
Since $A>2|\log r_-|+2$ and $n=\lfloor\sqrt L\rfloor$, the second term is negligible even after multiplication by $e^{O(n)}$. Thus $T$ is large for the pair.

\paragraph{Restoring the contacts.}
Apply \Cref{lem:move} to the pair, now starting at all-on. It gives a large $T'$ missing only $O(1)$ positions. Since $A_P([n])\ge A_P(T')$,
\[
 |F_P([n])|\ge e^{-|a_P|(B-t_{T'})}|F_P(T')|\ge e^{-O(n)}.
\]
Together with the upper bound this gives $|W_P([n])|/Z_P(1)=\rho^m e^{O(n)}$.

\paragraph{Extracting the coefficient.}
Put $x=BJ_m=B(E_t-E_s)$. The singlet and triplet contributions give
\[
 \frac{W_P([n])}{Z_P(1)}
 =\frac{e^{-BE_s}-e^{-BE_t}}{e^{-BE_s}+3e^{-BE_t}}+O(e^{-AL})
 =\frac{1-e^{-x}}{1+3e^{-x}}+O(e^{-AL}).
\]
The gap gives the error for sufficiently large $C$. By \eqref{eq:offset}, $x\to0$, so the fraction has sign $\operatorname{sign}(x)$ and magnitude $\Theta(|x|)$ by the mean value theorem. The error is negligible compared with $\rho^m e^{-O(n)}$. The word count gives the sign $(-1)^m$. Since $\log B=O(n)$,
\[
 {J_m=(-1)^m\rho^m e^{O(\sqrt L)}.}
\]

This proves \eqref{eq:wire-strength} uniformly in both endpoint degrees. It remains to show that these same coefficients describe the network when the free arms are joined to other centers.

\section{Combining the wire interactions}\label{sec:add}

We measured each coupling with the other arms left free. When wires $ij$ and $jk$ meet at $j$, could they change one another's coupling or generate an interaction among all three qubits? To bound the total correction we expand each wire into a term that separates its ends and a small remainder. We use this expansion to count the low states, recover their energy differences and compute the common shift.

Work in the triplet sector, setting aside $1/4$ per diamond. Write $D=2^N$ for $N$ centers. To compute the shift later, allow any wire to be cut at its middle bond. Keep both arms, count degrees as before and include the two new free tips in $E_*$ from \eqref{eq:offset}.

An error $\eps=O(e^{-cL})$ suffices to count states but could exceed $R=\rho^L$. To add the interactions we need $R\eps$. As before, $c$ may decrease from line to line. We absorb fixed polynomial factors in $N$ by taking $L/\log(N+2)$ sufficiently large.

\subsection{Expansion over subsets of wires}

We first locate each logical qubit near its center. We then label each term in the expansion by the wires whose ends remain correlated. Only the centers touched by these wires can interact in that term.

\paragraph{Local registers.}
Take $a=\lfloor\xi L\rfloor$ with small fixed $\xi>0$. The center and the first $a$ cells of each incident arm form its local region. We change coordinates within this region so that the two ground states of an isolated star have the form
\[
 |0\rangle|\omega_v\rangle+O(\eps),\qquad
 |1\rangle|\omega_v\rangle+O(\eps)
\]
in vector norm. The first register is the center qubit. Call all other registers ancillas.

Here is the change of coordinates. Cut each arm after $\lfloor a/2\rfloor$ cells. Before reconnecting, the ground space is the inner star's spin-$1/2$ space tensored with the outer singlets. Choose $g$ below both isolated gaps. The two filters are ground projectors, so \eqref{eq:cutloss} says that the joining unitaries take that space to within $\eps$ of the actual ground space. Undo those unitaries, then map the inner spin-$1/2$ space to the bare qubit times inner-arm singlets. This last map extends to a rotation-preserving unitary by completing bases of the copies of spin $1/2$. All these operations fit inside the local region. Use the same choices for a given degree and ordering of arms in every calculation. These coordinates serve only to prove the estimate.

\paragraph{Separating the ends.}
For a filter $e^{-t(H-E_*)}$, use the cell matrix $M$ and leading unit vector $q$ of \Cref{sec:high} at time $t$. We use $t=B/2,B,2B$, and also two filters of duration $t/2$ with operators inserted between them. The estimates below work for every fixed positive ratio $t/L$. The two possibilities for a wire of length $m$ have the form
\[
 \begin{array}{ll}
 \text{intact}&M^{m-2a}=qq^\top+D_e(1),\\[2pt]
 \text{cut}&(e^{tb}M^{l-a}f)(e^{tb}M^{m-l-a}f)^\top=qq^\top+D_e(0),
 \qquad l=\lfloor m/2\rfloor .
 \end{array}
\]
Here $f$ is the free-end vector. Each $D_e(x)$ has trace norm at most $\delta_0=e^{-c_0L}$. For the cut case expand $(q+r)(q+r')^\top$ and use $\|uv^\top\|_1=\|u\|\|v\|$. The remaining arm lengths are at least $L/3$ for small $\xi$. Thus $c_0>0$ can be chosen independently of sufficiently small $\xi$. A single auxiliary free arm in a pair test gives just $q+r$, with $\|r\|\le\delta_0$.

\paragraph{Local contraction bounds.}
Each local region supplies an array indexed by the histories on its exposed bonds, normalized by $e^{t(f_v(1)+d_v ae)}$. These factors and the wire factors together account for $e^{tE_*}$. We need two properties of this array.
\begin{enumerate}
\item Its Euclidean norm is bounded by a constant, even with one or two local insertions of norm at most one. As in \Cref{sec:complex}, squaring its norm connects the region to a copy. The normalized ordinary trace of the doubled graph is bounded by \eqref{eq:offset} and the gap. A single insertion cannot increase this bound. For two, put $P=e^{-tH_{\rm double}/2}$ and use Cauchy--Schwarz,
\[
 |\tr(PX P Y)|\le \|PX\|_{\HS}\|PY\|_{\HS}\le\tr P^2
 \qquad(\|X\|,\|Y\|\le1).
\]

\item Plugging $q$ into every exposed index gives the isolated-star answer up to $\eps$. Indeed, append arms to total length $L$ so each supplied vector is $q+O(\delta_0)$ and use the first property. The isolated star's two low states give, for logical operators $X,Y$ of norm at most one,
\[
 \text{no insertion}\ \to\ 2+O(\eps),\qquad
 X\ \to\ \tr X+O(\eps),\qquad
 X,Y\ \to\ \tr(XY)+O(\eps).
\]
The two insertions are separated by equal filters. These formulas follow by replacing each normalized isolated filter by its ground projection and using the coordinates above. The replacement has trace norm error $\eps$ by the fixed-star gap and the trace estimate of \Cref{sec:buffer}. For a single nonidentity Pauli the all-$q$ answer is exactly zero, since a rotation flips its sign and fixes $q$.
\end{enumerate}

Expand every wire into $qq^\top$ and its remainder. The first choice inserts one independent $q$ at each end. A set of $j$ remainders touches at most $2j$ centers. For each chosen matrix write $D_e=\sum_i s_i u_i v_i^*$ with unit vectors and $\sum_i s_i\le\delta_0$. Substituting these sums gives a bound $(C_1\delta_0)^j$ for the touched part by property 1. Untouched centers contribute independently by property 2. There are at most $3N$ positions at which a remainder can be chosen.

\subsection{Counting low states with Pauli strings}

If the logical qubits were free and the remaining qubits occupied a single state, the low-energy projector would be the identity on the logical qubits times a rank-one projector on the ancillas. To show that the filter is close to this form, we test it against Pauli strings. The key is that each wire remainder touches at most two sites, so we never have to pay for all $4^N$ strings at once.

Fix $t/L>0$ and write $A_t=e^{-t(H-E_*)}=\sum_P P\otimes T_P$, where $P$ ranges over products of $I,X,Y,Z$ on the logical qubits. First,
\begin{equation}\label{eq:first-log}
 \tr_{\rm anc} A_t=I+O(\eps),\qquad \tr A_t/D=1+O(\eps).
\end{equation}
Indeed, the coefficient of $P$ in the partial trace is $\tr(PA_t)/D$. With no remainder only the identity survives, with coefficient $(1+O(\eps))^N$. With $j$ remainders only the touched sites can carry nonidentity Paulis. Summing over the at most $4^{2j}$ choices costs at most
$(1+O(\eps))^N[(1+16C_1\delta_0)^{3N}-1]=O(\eps)$.

\paragraph{Two insertions detect the size of each block.}
A small trace of $T_P$ need not mean a small norm. To measure its squared norm, choose a uniform Pauli string $Q$ and let $\chi_P(Q)$ be the sign in $QPQ=\chi_P(Q)P$. Pauli orthogonality gives
\[
 \|T_P\|_{\HS}^2
 =\operatorname{E}_Q\,\chi_P(Q)\,\frac{\tr(A_t Q A_t Q)}D .
\]
Indeed, each $T_{P'}$ is Hermitian, so expanding the normalized trace gives $\sum_{P'}\chi_{P'}(Q)\|T_{P'}\|_{\HS}^2$. If $P'\ne P$, the product $\chi_P(Q)\chi_{P'}(Q)$ averages to zero at any site where the strings differ.

Expand the right side over wire remainders at time $2t$. At an untouched site the two insertions give $\tr(Q_i^2)/2+O(\eps)=1+O(\eps)$. If $P_i\ne I$, the local sign averages to zero, leaving only $O(\eps)$. At touched sites use the uniform norm bound.

Take square roots term by term, using $\sqrt{\sum_j |a_j|}\le\sum_j\sqrt{|a_j|}$, and sum over $P$. At an untouched site the identity costs at most $1+O(\eps)$ and the other three choices together cost $O(\sqrt\eps)$. Each remainder costs $O(\sqrt{\delta_0})$, including the choices on its endpoints. Dropping the constant term, which corresponds to $P=I$ with no remainder, gives
\[
 \sum_{P\ne I}\|T_P\|_{\HS}
 \le (1+C_2\sqrt\eps)^N(1+C_2\sqrt{\delta_0})^{3N}-1=O(\eps),
\]
where the final exponential rate may decrease.

Thus $A_t$ is within $O(\eps)$ of $I\otimes T_I$ in operator norm. By \eqref{eq:first-log} at $t,2t$, the positive matrix $T_I$ has trace $1+O(\eps)$ and
$\tr T_I^2=\tr(A_t^2)/D-\sum_{P\ne I}\|T_P\|_{\HS}^2=1+O(\eps)$.
Its top eigenvalue is at least $\tr(T_I^2)/\tr T_I$, leaving only $O(\eps)$ for the others. For its leading unit vector $\omega$ we obtain
\begin{equation}\label{eq:product-log}
 \|A_t-I\otimes|\omega\rangle\langle\omega|\|\le O(\eps).
\end{equation}
The leading line is unique and rotation invariant, so $\omega$ is a singlet. Taking $t=L$ and applying $-L^{-1}\log$ to the eigenvalues gives exactly $D$ energies within $\eps$ of $E_*$ and a constant gap to the rest. This gap belongs to $H$ and remains fixed when we later increase $B/L$ or decrease $\xi$.

\subsection{Recovering the energy differences on the logical qubits}

We have located the $2^N$ low states, but the error in \eqref{eq:product-log} may exceed their energy differences. Subtracting two filters cancels the constant term. For a small energy $h$ relative to a reference level,
\[
 \frac{e^{-Bh}-e^{-2Bh}}B=h+O(Bh^2).
\]
The error now shrinks with the energy spread. We choose the reference level so the filters have equal trace, then trace out the ancillas. Set $Z_t=\tr e^{-tH}$ and write
\[
 M_t^{\rm log}=\frac{\tr_{\rm anc}e^{-tH}}{Z_t/D},
 \qquad K=\frac{M_B^{\rm log}-M_{2B}^{\rm log}}B,\qquad
 z_0=\frac1B\log\frac{Z_B}{Z_{2B}} .
\]
With $A=e^{-B(H-z_0)}$, we have $\tr A/D=\tr A^2/D=:r$ and $K=\tr_{\rm anc}(A-A^2)/(Br)$. By \eqref{eq:first-log}, both $e^{B(z_0-E_*)}$ and $r$ equal $1+O(\eps)$. Let $\Pi$ project onto the $D$ low states, $Y=\Pi(H-z_0)\Pi$, and $w=\|Y\|$. Then $Bw=O(\eps)$. We claim
\begin{equation}\label{eq:read}
 \|Y-K\otimes|\omega\rangle\langle\omega|\|\le O(\eps w+e^{-100L})
\end{equation}
using $\omega$ at time $B$.

\paragraph{Linearization.}
For each low energy $h$ of $H-z_0$, the expansion above gives $(e^{-Bh}-e^{-2Bh})/(Br)=h+O(\eps w)$. The partial trace preserves this bound up to a constant since $\Pi\le2A$ and $\tr_{\rm anc} A=I+O(\eps)$. For higher energies $h\ge g>0$ we have $0\le e^{-Bh}-e^{-2Bh}\le e^{-Bg/2}e^{-Bh/2}$. By \eqref{eq:first-log} at $B/2$ their partial trace costs $O(e^{-100L})$ for sufficiently large $B/L$. Hence $\|K-\tr_{\rm anc}Y\|\le O(\eps w+e^{-100L})$.

\paragraph{Restriction to the leading ancilla state.}
Write $P=I\otimes|\omega\rangle\langle\omega|$, $Q=I-P$. Since $\|A-P\|=O(\eps)$ and $\|A-\Pi\|=O(\eps)$ by the gap, $\|Q\Pi\|=O(\eps)$. Thus $\|Y-PYP\|\le2w\|Q\Pi\|$. To bound the sum of all discarded diagonal blocks, use positivity,
\[
 0\le\tr_{\rm anc}(Q\Pi Q)
 \le2\tr_{\rm anc}(QAQ)
 =2\left(\tr_{\rm anc}A-\langle\omega|A|\omega\rangle\right)=O(\eps).
\]
Since $-w\Pi\le Y\le w\Pi$, the discarded blocks of $Y$ sum to $O(\eps w)$. The off-diagonal blocks vanish under partial trace. This proves \eqref{eq:read}.

Consequently $w\le2\|K\|+O(e^{-100L})$ and
\[
 |E(H)-z_0-E(K)|\le O(\eps w+e^{-100L}).
\]
Indeed the extra zero eigenvalues on either side cannot lower the minima. We have $\tr K=0$ and $z_0\ge E(H)$ since $Z_{2B}\le e^{-BE(H)}Z_B$.

\paragraph{The isolated pair.}
For an isolated pair $K$ is traceless and rotation invariant, so $K=\kappa\,\s_1\cdot\s_2$. Choose a unit singlet or triplet $x$ on the logical pair. Then $x\otimes\omega$ has the same spin and its squared projection onto $\Pi$ is $1-O(\eps)$ by $\|\Pi-P\|=O(\eps)$. The projection preserves spin. Thus its expectation of $Y$ is the corresponding shifted energy up to $O(\eps w)$. Subtract the singlet expectation from the triplet expectation in \eqref{eq:read}. We get $\kappa=J_m+O(\eps w+e^{-100L})$. Using the bound on $w$ and $\|K\|=3|\kappa|/4$ gives
\begin{equation}\label{eq:pair-k}
 K=J_m\,\s_1\cdot\s_2+O(\eps|J_m|+e^{-100L}).
\end{equation}

\subsection{Bounding interactions that involve several wires}

We now compare $K$ with the sum of the isolated pair operators in \eqref{eq:pair-k}. Terms with one remainder will agree. For two or more remainders even $\delta_0^2$ might exceed $R$. We use a half-turn to force one wire to contribute its much smaller odd part, whose decay rate we measured on the ring.

At $t=B,2B$ divide each local array by its all-$q$ identity value $2+O(\eps)$. Let $S$ be the resulting contraction for the identity insertion, and $U$ the sum of all nonidentity Pauli products with their contraction coefficients. Then
\[
 M_t^{\rm log}=I+U/S,\qquad |S-1|\le(1+C_4\delta_0)^{3N}-1=O(N\delta_0).
\]
The local factors cancel in $U/S$.

Choose a nonidentity Pauli and a half-turn that negates it. The local array changes sign if we apply this half-turn to every incident history. Replace each incident wire matrix $D$ by its even part $(I+S_\pi)D/2$, using the corresponding history rotation $S_\pi$ as in \Cref{sec:high}. This gives zero, since applying the half-turn now both preserves and negates the contraction. Restore the original matrices one at a time. Each difference uses $(I-S_\pi)D/2$ on one wire. This is zero on a cut wire or a leading $q$ term, so at least one intact wire contributes its odd part.

For this wire, with $k=m-2a$, the trace norm of the odd part is $\sum_{\rm odd}|\lambda_i|^k$ for the transfer eigenvalues $\lambda_i$. For even $k$ use \eqref{eq:odd} directly. For odd $k$ bound it by $\|M\|\sum_{\rm odd}|\lambda_i|^{k-1}$. Rotation symmetry allows the chosen axis. Hence this cost is at most
\[
 \rho^{m-2a}e^{O(\sqrt L)}\le R e^{c_0L/4},
 \qquad 2\xi|\log r_-|<c_0/8 .
\]
The rates at $B,2B$ agree to the required accuracy. At either time $t$, \Cref{sec:signal} gives $L\log\rho_t=\log|J_L|+O(\sqrt L)$ for the same pair. There are at most three differences at the chosen site. Even projections on other wires cannot increase their trace norms. Including the Pauli choices as before, all terms with at least two remainders cost at most
\[
 R e^{c_0L/4}
 \sum_{j\ge2}\binom{3N}{j}C_5^j\delta_0^{j-1}
 \le O(R e^{c_0L/4} N^2\delta_0)=R\,O(\eps).
\]
The single-remainder terms cost at most $O(NR e^{c_0L/4})$, so replacing $S$ by one in $U/S$ also costs $R\,O(\eps)$.

With just one remainder, all other incident vectors equal $q$, so the lengths of the other arms drop out. In particular, the shorter arms left by cuts give the same coefficient as the length-$L$ arms of the isolated pair with the same degrees. Applying the same error bound to each pair, extending its operator by identities, gives
\[
 M_t^{\rm log}-I
 =\sum_{e\ {\rm intact}}(M_t^{{\rm log},e}-I)+O(R\eps).
\]
Subtract at $B,2B$ and divide by $B$. The same identity holds for $K$ and the isolated $K_e$ with error $O(R\eps)$. By \eqref{eq:pair-k}, $\sum_e|J_e|\le O(N)Re^{O(\sqrt L)}$ and $R\ge e^{-40L}$,
\[
 \left\|K-\sum_{e=ij\ {\rm intact}}J_e\,\s_i\cdot\s_j\right\|
 \le O(R\eps).
\]
In particular $\|K\|\le O(N)R e^{O(\sqrt L)}$. The two consequences of \eqref{eq:read} now bound $w$ and the resulting error, giving
\[
 E(H)=z_0+E\left(\sum_{e=ij\ {\rm intact}}J_e\,\s_i\cdot\s_j\right)+O(R\eps).
\]

\subsection{Computing the common energy shift}

The shift $z_0$ is the last unknown needed for the decision thresholds. We compute it by cutting all but a few wires at a time. Large sets of wires contribute very little, and disconnected sets cancel exactly.

\paragraph{Why small sets suffice.}
Let $x_e$ be one for an intact wire and zero for a cut. We want $z_0(\mathbf1)$. Write $S_t(x)$ for the scalar contraction above at time $t$. Each cut adds two free tips to $E_*$ and the local normalizations are independent of $x$. Thus
\[
 z_0(x)=\frac{\log Z_B(x)-\log Z_{2B}(x)}B
 =a_0+\sum_e a_ex_e+\frac{\log S_B(x)-\log S_{2B}(x)}B .
\]
In the wire expansion substitute $D_e(x_e)=D_e(0)+x_e(D_e(1)-D_e(0))$. The two coefficients have trace norms at most $\delta_0$ and $2\delta_0$. By the same contraction bound, terms in $S_t-1$ with $j$ remainders have degree at most $j$ and total absolute coefficient at most $(CN\delta_0)^j$, including the choices of wires.

Expand $\log S_t$ in powers of $S_t-1$. A product with $j$ remainders in total still has degree at most $j$, since $x_e^2=x_e$. There are at most $2^{j-1}$ ways to split $j$ into positive summands, one for each factor. Thus the series converges absolutely for large $L$. Writing $z_0(x)=\sum_S c_S\prod_{e\in S}x_e$, we get for $k\ge1$
\[
 \sum_{|S|>k}|c_S|\le \frac2B\sum_{j>k}(2CN\delta_0)^j=O(R\eps)
\]
by taking $2CN\delta_0\le e^{-c_0L/2}$ and a constant $k$ with $(k+1)c_0/2>50$, since $R\ge e^{-40L}$.

\paragraph{Why connected sets suffice.}
Write $z(T)=z_0(\mathbf1_T)$ for the shift with precisely the wires in $T$ intact. As in \Cref{sec:complex}, inclusion--exclusion gives
\[
 c_S=\sum_{T\subseteq S}(-1)^{|S|-|T|}z(T).
\]
For example, the coefficient for two wires is
$z(\{e,f\})-z(\{e\})-z(\{f\})+z(\emptyset)$.
If $e,f$ have disjoint endpoints it vanishes. Indeed shifts add over disconnected components because their traces multiply. More generally, if $S$ splits into two parts on disjoint vertex sets, each component depends on only one part and cancels when we sum over a bit in the other. The two halves of every cut wire remain with their respective endpoints.

It remains to sum $c_S$ for connected $S$ of size at most $k$, plus the isolated-star sum $c_\emptyset$. Each such $S$ lies within distance $k$ of a vertex, so degree at most three gives only $O_k(N)$ choices. Stars outside a nonempty $S$ cancel, leaving at most $2^k$ evaluations on its vertices.

\paragraph{Averaging low energies.}
For a component with $p\le k+1$ centers we can avoid computing logarithms. Its shift equals the mean of the lowest $d_p=2^p$ energies up to the required error,
\[
 \bar z=\frac1{d_p}\sum_{j=1}^{d_p}E_j=z_0+O(R\eps).
\]
Indeed, take the trace in \eqref{eq:read}. Both matrices have rank at most $d_p$, so the trace difference is at most $2d_p$ times the operator norm error. Now use $\tr K=0$ and $\tr Y=\sum_{j=1}^{d_p}(E_j-z_0)$. The $O_k(N)$ errors still sum to $O(R\eps)$ after decreasing the rate.

Define $z$ by the signed sum of these means, adding back $1/4$ per diamond exactly once. Cutting a wire keeps both halves, so every term in the sum for $c_S$ contains the same number of diamonds. For nonempty $S$ the signs cancel this constant. For $c_\emptyset$ the isolated stars together contain each diamond once.

\paragraph{Precision and running time.}
With $O_k(L)$ cells the matrix dimension is polynomial for $L=O(\log N)$. In the rational basis of Appendix~\ref{sec:boot}, multiply $H-\lambda I$ by its positive diagonal Gram matrix. The result is symmetric and its negative eigenvalues count energies below $\lambda$ by congruence. Rational elimination and bisection compute the requested eigenvalues to inverse-polynomial error in polynomial time. Determinant bounds on minors give polynomial bit lengths.

For a sum of $M=O_k(N)$ signed means, an error of $\eta/M$ per eigenvalue contributes at most $\eta$ overall. For a pair the spread of the four energies gives $|J_e|$, with sign from \Cref{sec:signal}. Together with \eqref{eq:wire-strength} and the network error bound, this proves \Cref{lem:wire} and completes the proof of \Cref{thm:main}. \hfill$\square$

\printbibliography

\appendix
\clearpage

\section{A uniform spectral gap for the open chain}\label{sec:boot}

We prove the open-chain gap used in \Cref{sec:buffer}. The ratio of the two largest Gibbs probabilities is $e^{-t\Delta_m}$, so an exponentially small ratio at $t$ proportional to $m$ implies a constant gap. Following Lu~\cite{Lu}, we double the length and inverse temperature together. Each doubling squares the error.

We need only the transfer matrix construction in step 2 of \Cref{sec:buffer}. Recall that $Z_m(t)=\tr T_t^m$ and $Y_m(t)=f^\top T_t^m f$ for the ring and open wire, respectively, with $T_t$ real symmetric and $\|f\|=1$. Its norm converges to a unique limit $\lambda_t$ in the product formula. Indeed the second and fourth moments bound the norms above and away from zero, and any subsequential limit $b$ satisfies
\[
 b^{2k}\le Z_{2k}(t)\le b^{2k-2}Z_2(t).
\]
Taking roots of order $2k$ and sending $k$ to infinity identifies $b$. In particular $\lambda_{2t}\le\lambda_t^2$ since $Z_m(2t)\le Z_m(t)^2$ by summing squares of positive weights.

\subsection{The initial trace inequality}

The induction starts with just three traces on two and four cells. Rounding the numerator down and the denominator up, we verify by integer arithmetic that
\[
 {a=\frac{Y_4(24)}{Y_2(12)^2 Z_4(12)}>.969.}
\]
Adding a constant per cell cancels because $4\cdot24=2(2\cdot12)+4\cdot12$. For all three traces use
\[
 \tr e^X=\sum_{j\ge0}\frac{D^j}{j!}\tr[(X/D)^j],\qquad X=t(5mI/4-H),\qquad D=41mt/12 .
\]

Use the basis sign change of \Cref{sec:star} and multiply the normalized basis vector at level $k$ of spin $d/2$ by $\sqrt{\binom dk}$. The raising and lowering coefficients now have absolute values $k+1$ and $d-k+1$, respectively. In this basis $X$ has nonnegative integer entries at the indicated times.

For completeness, the following recurrence specifies the calculation entirely in integer arithmetic. Set $Q=10^{14}$. For each basis state $s$ start with $v_0=Q\,|s\rangle$ and iterate
\[
 v_{j+1}=\left\lfloor Xv_j/D\right\rfloor
 \quad\text{for a lower bound},\qquad
 v_{j+1}=\left\lceil Xv_j/D\right\rceil
 \quad\text{for an upper bound},
\]
rounding componentwise. Since $X$ is entrywise nonnegative, $v_j(s)/Q$ bounds the corresponding diagonal entry of $(X/D)^j$ in the indicated direction. Sum over $s$ with the factor $D^j/j!$ for $0\le j\le450$. For the lower bound on $Y_4(24)$ it suffices to retain only the magnetization-zero sector. Symmetries under reflection, spin reversal and, for the ring, translation reduce the number of columns to compute.

For $Y_4$ discard the nonnegative tail. For the upper bounds on $Y_2$ and $Z_4$ add $12^m z^{451}/(451!(1-z/452))$ with $z=4mt$. Indeed, in the physical basis $\|H\|\le m(2+3/4)$ gives $\|X\|\le z$, and successive terms in the scalar tail have ratio at most $z/452<1$. The resulting bounds on the \emph{shifted} traces, rounded outwards, are
\[
 \begin{aligned}
 e^{30}Y_2(12)&\le 2.171580538\cdot 10^{34},\\
 e^{60}Z_4(12)&\le 4.137184793\cdot 10^{69},\\
 e^{120}Y_4(24)&\ge 1.890540034\cdot 10^{138}.
 \end{aligned}
\]
Substitution yields $a>.96901182$, as required.

\subsection{Doubling the length and squaring the error}

To pass to longer wires we track the leading transfer eigenvalue and the contribution from the free ends. We need both because the free-end vector need not point along the leading eigenvector. For $n=4\cdot 2^j$ and $t=3n$ we prove
\begin{equation}\label{eq:square-boot}
 {\quad
 \frac{\lambda_{2t}^{n}}{Z_n(t)^2}\ge 1-\frac{x^2}{16},\qquad
 \frac{Y_n(2t)}{Y_{n/2}(t)^2 Z_n(t)}\ge 1-\frac{x}{16},
 \qquad x=.99^{\,2^j}.\quad}
\end{equation}
Both ratios ignore the energy shift. At $n=4$ the second is $a$ and the first is at least $a^2$, since
\[
 Y_n(2t)\le\lambda_{2t}^{n/2}Y_{n/2}(2t)\le\lambda_{2t}^{n/2}Y_{n/2}(t)^2.
\]
Here we bounded half the transfer power by its norm, then used that a sum of squares is at most the square of the sum for nonnegative weights. This starts the induction since $.969^2>1-.99^2/16$ and $.969>1-.99/16$.

\paragraph{The same squaring rule for either system.}
Let $W$ denote $Z$ or $Y$ and $p_i$ the Gibbs probabilities at time $t$. Then $F_W(m,t)=W_m(2t)/W_m(t)^2=\sum_i p_i^2$. Doubling $t$ replaces $p_i$ by $p_i^2/\sum_jp_j^2$, so the error shrinks quadratically whenever one state dominates,
\[
 1-F_W(m,2t)=\frac{2\sum_{i<j}p_i^2p_j^2}{(\sum_i p_i^2)^2}
 \le\frac12\left(\frac1{F_W(m,t)}-1\right)^2 .
\]
We used $\sum_{i<j}p_i^2p_j^2\le(\sum_{i<j}p_ip_j)^2$.

For one update choose the shift per cell so that $Z_n(t)=1$. Set $\ell=\lambda_{2t}^n$. Since $\lambda_{2t}\le\lambda_t^2$ and $\lambda_t^n\le Z_n(t)$, the induction hypothesis gives
\[
 1-x^2/16\le\ell\le1,\qquad Y_n(2t)\ge(1-x/16)Y_{n/2}(t)^2.
\]
The nonnegative eigenvalues of $T_{2t}^n$ sum to $Z_n(2t)\le1$. Their largest is $\ell$. All others together weigh at most $1-\ell$. Thus
\begin{equation}\label{eq:ring-sq}
 \ell^2\le Z_{2n}(2t)\le\ell^2+(1-\ell)^2
 \le\ell^2(1+x^4/225).
\end{equation}

\paragraph{The ring at double size.}
We have $Z_{4n}(t)\le Z_n(t)^4=1$ and $Z_{4n}(2t)\ge\ell^4$. Thus $F_Z(4n,t)\ge\ell^4$. Squaring gives
\[
 1-F_Z(4n,2t)\le\tfrac12((1-x^2/16)^{-4}-1)^2\le .044x^4 .
\]
For the last inequality use convexity of $h(z)=(1-z/16)^{-4}$ with $z=x^2$. The chord bound $h(z)-1\le z(h(1)-1)$ gives the constant by substitution. Finally $Z_{4n}(4t)\le\lambda_{4t}^{2n} Z_{2n}(4t)$ and $Z_{2n}(4t)\le Z_{2n}(2t)^2$. Hence
\[
 \frac{\lambda_{4t}^{2n}}{Z_{2n}(2t)^2}
 \ge \frac{Z_{4n}(4t)}{Z_{2n}(2t)^4}
 \ge\frac{1-.044x^4}{(1+x^4/225)^4}
 \ge1-\frac{x^4}{16}.
\]
Here $.044+4/225<1/16$. This proves the first bound of \eqref{eq:square-boot} with $x$ replaced by $x^2$.

\paragraph{The open wire at double size.}
Expand $f$ in the eigenbasis of $(T_{2t}/\lambda_{2t})^{n/2}$. Choose an eigenvalue $s$ with probability equal to its squared coordinate in $f$. Then
\[
 s\in\{1\}\cup[0,r],\qquad r=x/\sqrt{15},\qquad
 \operatorname{E}s^j=Y_{jn/2}(2t)/\ell^{j/2}.
\]
Indeed $n/2$ is even and every other eigenvalue has square at most $(1-\ell)/\ell\le r^2$. The open bound at the old scale gives
\[
 \frac{\operatorname{E}s}{\operatorname{E}s^2}
 =\frac{\sqrt\ell\,Y_{n/2}(2t)}{Y_n(2t)}
 \le\frac1{1-x/16}\le1+x/15.
\]
Since $s^2-s^4=(s+s^2)(s-s^2)$ and both sides vanish at $s=1$,
\[
 \operatorname{E}(s^2-s^4)\le(r+r^2)\operatorname{E}(s-s^2)
 \le .022x^2\operatorname{E}s^2 .
\]
Equivalently $Y_{2n}(2t)\ge\ell(1-.022x^2)Y_n(2t)$. Also $Y_{2n}(t)\le Y_{n/2}(t)$ since $\lambda_t\le1$. Putting these together,
\[
 F_Y(2n,t)\ge(1-x^2/16)(1-.022x^2)(1-x/16)=:b(x).
\]
Squaring gives $1-F_Y(2n,2t)\le\tfrac12(b(x)^{-1}-1)^2\le .014x^2$, using the same chord bound for $1/b(x)$, a product of positive increasing convex factors. Thus by \eqref{eq:ring-sq},
\[
 \frac{Y_{2n}(4t)}{Y_n(2t)^2 Z_{2n}(2t)}
 \ge\frac{(1-.014x^2)(1-.022x^2)^2}{1+x^4/225}
 \ge1-\frac{x^2}{16}.
\]
Indeed $.014+2(.022)+1/225<1/16$. This completes the induction.

\subsection{Extending the gap bound to every wire length}

For any $m\ge4$ choose a doubling length $n$ with $n\le m\le2n$. We show that the extra $m-n$ cells barely change the normalized transfer power, giving the same concentration on one state. Keep $Z_n(t)=1$. Then $Y_m(t)\le Y_{n/2}(t)$ by termwise absolute values. At $2t$ the contribution to $\operatorname{E}s^2$ outside the leading line is at most
\[
 \frac{r}{1-r}\operatorname{E}(s-s^2)=O(x^2)\operatorname{E}s^2.
\]
The leading eigenvalue of $T_{2t}$ is positive, since a negative one would dominate the trace at large odd powers and contradict positivity of ring traces. Thus going from length $n$ to $m$ in the normalized power can change the smaller contribution by at most twice its old magnitude. Consequently
\[
 Y_m(2t)=(1+O(x^2))\lambda_{2t}^{m-n}Y_n(2t)
 \ge (1-O(x))Y_{n/2}(t)^2 .
\]
Since $\lambda_{2t}^{m-n}\ge\ell$, this gives $F_Y(m,t)\ge1-O(x)$. The largest Gibbs probability is at least this sum of squares, leaving $O(x)$ for the second. Thus
\[
 e^{-3n\Delta_m}\le O(x)=O(.99^{n/4}),
 \qquad \liminf_{m\to\infty}\Delta_m\ge-\log(.99)/12>0 .
\]
The remaining finitely many lengths have positive gaps because each open chain has a unique singlet ground state by the fixed-magnetization argument in step 4 of \Cref{sec:star}.

\section{The induced triangular-lattice embedding}\label{sec:routing}

\Cref{sec:construction} gives the endpoints and length of each wire. We must choose occupied sites so that every neighboring pair is an intended edge. We first place the centers on a coarse triangular lattice, then enlarge the drawing to fit the three wire lengths and check the resulting adjacencies.

\subsection{Laying out the two paths and their contacts}

Each source vertex needs two paths differing by one site and room for contacts in six directions. We arrange the paths around nested hexagons, one side facing each neighbor (\Cref{fig:tiles}). Call this pair of paths a \emph{tile}. For now we draw only centers and the edges that will become wires.

Let $e_i$ point at angle $60i$ degrees, with indices modulo six. Use the basis $e_0,e_1$, so $e_2=e_1-e_0$. Map each source edge in direction $e_i$ to the displacement
\[
 c_i=(q+1)e_i+qe_{i+1},\qquad q=12+\max(\{0\}\cup\{k_e\}).
\]
This linear map rotates and scales the whole lattice. At each tile origin draw hexagons of radii $q$ and $q-1$ using the distance $\max(|x|,|y|,|x+y|)$. Neighboring tile origins are $2q+1$ apart in this distance. Other tile origins have Euclidean separation at least $\sqrt3\,\|c_0\|>2q$. Thus different tiles have disjoint sites.

On side $i$ write $p_r=(q-r)e_i+re_{i+1}$, $0\le r\le q$. On side zero omit the first five outer sites. On the inner hexagon remove the edge immediately preceding $p_5-e_0$ in the same direction. Connect the two new starts as in \Cref{fig:side}. The vertex counts are
\[
 6q-5=s,\qquad 6(q-1)=s-1 .
\]
\begin{figure}[!htbp]
\centering
\resizebox{.86\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round,scale=1.08]
\draw[ink,very thick] (0.5000,0.8660)--(1.5000,0.8660);
\draw[ink,very thick] (1.5000,0.8660)--(2.5000,0.8660);
\draw[ink,very thick] (2.5000,0.8660)--(3.5000,0.8660);
\draw[ink,very thick] (3.5000,0.8660)--(4.5000,0.8660);
\draw[ink,very thick] (5.5000,0.8660)--(6.5000,0.8660);
\draw[ink,very thick] (6.5000,0.8660)--(7.5000,0.8660);
\draw[ink,very thick] (7.5000,0.8660)--(8.5000,0.8660);
\draw[ink,very thick] (8.5000,0.8660)--(9.5000,0.8660);
\draw[ink,very thick] (9.5000,0.8660)--(10.5000,0.8660);
\fill[ink] (0.5000,0.8660) circle(2.1pt);
\fill[ink] (1.5000,0.8660) circle(2.1pt);
\fill[ink] (2.5000,0.8660) circle(2.1pt);
\fill[ink] (3.5000,0.8660) circle(2.1pt);
\fill[ink] (4.5000,0.8660) circle(2.1pt);
\fill[ink] (5.5000,0.8660) circle(2.1pt);
\fill[ink] (6.5000,0.8660) circle(2.1pt);
\fill[ink] (7.5000,0.8660) circle(2.1pt);
\fill[ink] (8.5000,0.8660) circle(2.1pt);
\fill[ink] (9.5000,0.8660) circle(2.1pt);
\fill[ink] (10.5000,0.8660) circle(2.1pt);
\draw[sea,very thick] (5.0000,0.0000)--(6.0000,0.0000);
\draw[sea,very thick] (6.0000,0.0000)--(7.0000,0.0000);
\draw[sea,very thick] (7.0000,0.0000)--(8.0000,0.0000);
\draw[sea,very thick] (8.0000,0.0000)--(9.0000,0.0000);
\draw[sea,very thick] (9.0000,0.0000)--(10.0000,0.0000);
\fill[sea] (5.0000,0.0000) circle(2.1pt);
\fill[sea] (6.0000,0.0000) circle(2.1pt);
\fill[sea] (7.0000,0.0000) circle(2.1pt);
\fill[sea] (8.0000,0.0000) circle(2.1pt);
\fill[sea] (9.0000,0.0000) circle(2.1pt);
\fill[sea] (10.0000,0.0000) circle(2.1pt);
\draw[sea,very thick] (-0.5000,-0.8660)--(0.5000,-0.8660);
\draw[sea,very thick] (0.5000,-0.8660)--(1.5000,-0.8660);
\draw[sea,very thick] (1.5000,-0.8660)--(2.5000,-0.8660);
\draw[sea,very thick] (2.5000,-0.8660)--(3.5000,-0.8660);
\draw[sea,very thick] (3.5000,-0.8660)--(4.5000,-0.8660);
\draw[sea,very thick] (4.5000,-0.8660)--(5.5000,-0.8660);
\draw[sea,very thick] (5.5000,-0.8660)--(6.5000,-0.8660);
\draw[sea,very thick] (6.5000,-0.8660)--(7.5000,-0.8660);
\draw[sea,very thick] (7.5000,-0.8660)--(8.5000,-0.8660);
\draw[sea,very thick] (8.5000,-0.8660)--(9.5000,-0.8660);
\fill[sea] (-0.5000,-0.8660) circle(2.1pt);
\fill[sea] (0.5000,-0.8660) circle(2.1pt);
\fill[sea] (1.5000,-0.8660) circle(2.1pt);
\fill[sea] (2.5000,-0.8660) circle(2.1pt);
\fill[sea] (3.5000,-0.8660) circle(2.1pt);
\fill[sea] (4.5000,-0.8660) circle(2.1pt);
\fill[sea] (5.5000,-0.8660) circle(2.1pt);
\fill[sea] (6.5000,-0.8660) circle(2.1pt);
\fill[sea] (7.5000,-0.8660) circle(2.1pt);
\fill[sea] (8.5000,-0.8660) circle(2.1pt);
\fill[sea] (9.5000,-0.8660) circle(2.1pt);
\node[ink!40] at (0.0000,0.0000){$\times$};
\node[ink!40] at (1.0000,0.0000){$\times$};
\node[ink!40] at (2.0000,0.0000){$\times$};
\node[ink!40] at (3.0000,0.0000){$\times$};
\node[ink!40] at (4.0000,0.0000){$\times$};
\draw[rust,ultra thick] (5.5000,0.8660)--(5.0000,0.0000);
\fill[rust] (5.5000,0.8660) circle(2.6pt);
\fill[rust] (5.0000,0.0000) circle(2.6pt);
\draw[purple,ultra thick] (6.0000,0.0000)--(5.5000,-0.8660);
\fill[purple] (6.0000,0.0000) circle(2.6pt);
\fill[purple] (5.5000,-0.8660) circle(2.6pt);
\draw[purple,ultra thick] (7.0000,0.0000)--(6.5000,-0.8660);
\fill[purple] (7.0000,0.0000) circle(2.6pt);
\fill[purple] (6.5000,-0.8660) circle(2.6pt);
\draw[purple,ultra thick] (8.0000,0.0000)--(7.5000,-0.8660);
\fill[purple] (8.0000,0.0000) circle(2.6pt);
\fill[purple] (7.5000,-0.8660) circle(2.6pt);
\node[ink,font=\footnotesize] at (-0.5000,-1.2360){15};
\node[ink,font=\footnotesize] at (0.5000,-1.2360){14};
\node[ink,font=\footnotesize] at (1.5000,-1.2360){13};
\node[ink,font=\footnotesize] at (2.5000,-1.2360){12};
\node[ink,font=\footnotesize] at (3.5000,-1.2360){11};
\node[ink,font=\footnotesize] at (4.5000,-1.2360){10};
\node[ink,font=\footnotesize] at (4.8800,0.3200){5};
\node[ink,font=\footnotesize] at (5.5000,-1.2360){9};
\node[ink,font=\footnotesize] at (6.0000,0.3200){6};
\node[ink,font=\footnotesize] at (6.5000,-1.2360){8};
\node[ink,font=\footnotesize] at (7.0000,0.3200){7};
\node[ink,font=\footnotesize] at (7.5000,-1.2360){7};
\node[ink,font=\footnotesize] at (8.0000,0.3200){8};
\node[ink,font=\footnotesize] at (8.5000,-1.2360){6};
\node[ink,font=\footnotesize] at (9.0000,0.3200){9};
\node[ink,font=\footnotesize] at (9.5000,-1.2360){5};
\node[ink,font=\footnotesize] at (10.0000,0.3200){10};
\node[anchor=east,ink] at (-0.0400,0.8660){Inner};
\node[anchor=east,sea] at (-0.5400,0.0000){Outer};
\node[anchor=east,sea] at (-1.0400,-0.8660){Neighbor};
\node[rust] at (5.5000,1.3260){$p_5-e_0$};
\node[ink!70] at (2.0000,0.4300){Five omitted sites};
\node[purple] at (6.5000,-1.7360){Three contacts};
\end{tikzpicture}%
}
\caption{Side zero of \Cref{fig:tiles}, rotated to display the indices. For $q=15$, the contacts pair $6,7,8$ with $9,8,7$, respectively. Each drawn segment represents one wire.}\label{fig:side}
\end{figure}

For each source edge choose one endpoint as the start. In direction $i$ connect sites $r=6,\ldots,5+k_e$ to the opposite side of the neighbor. The other index is $q-r$ because
\[
 c_i+r e_{i+3}+(q-r)e_{i+4}=p_r+e_i .
\]
Both indices lie in $[6,q-6]$. Each site gets at most one contact, well away from every corner and from the orange link. At a contact the three directions are $i-1,i,i+2$, a rotation of $(0,1,3)$. Every pair of directions also fits a rotation of this triple since its three pairwise angles are $60,120,180$ degrees.

\subsection{Two routes with the same endpoints}

All coarse edges span one step, yet we need lengths $L+1$, $L+2h$ and $L+3h$. We exchange blocks of eight and nine diamonds with the same displacement, changing the length one diamond at a time without moving either endpoint.

Enlarge each coarse step to $20t+1$ lattice steps, with $L=8t+2$ as in \Cref{sec:construction}. For an eastward wire use the blocks in \Cref{fig:blocks}. A descending diamond takes the steps $e_0,e_5$ in both orders. Occupy all four sites, including the two possible intermediate sites. Their distance is one, giving the fifth edge. An ascending diamond uses $e_0,e_1$ instead.

\begin{figure}[tbp]
\centering
\resizebox{.73\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round,scale=0.57]
\draw[rust,very thick] (0.0000,0.0000)--(1.0000,0.0000);
\fill[rust] (0.0000,0.0000) circle(3.1pt);
\draw[ink,fill=sea!10,thick] (1.0000,0.0000)--(1.5000,-0.8660)--(2.5000,-0.8660)--(2.0000,0.0000)--(1.0000,0.0000);
\draw[sea,thick] (1.5000,-0.8660)--(2.0000,0.0000);
\fill[ink] (1.5000,-0.8660) circle(2pt);
\fill[ink] (2.0000,0.0000) circle(2pt);
\node[ink,font=\footnotesize] at (1.7500,0.7870){1};
\fill[ink] (1.0000,0.0000) circle(2pt);
\draw[rust,very thick] (2.5000,-0.8660)--(3.5000,-0.8660);
\fill[ink] (2.5000,-0.8660) circle(2pt);
\draw[ink,fill=sea!10,thick] (3.5000,-0.8660)--(4.0000,-1.7321)--(5.0000,-1.7321)--(4.5000,-0.8660)--(3.5000,-0.8660);
\draw[sea,thick] (4.0000,-1.7321)--(4.5000,-0.8660);
\fill[ink] (4.0000,-1.7321) circle(2pt);
\fill[ink] (4.5000,-0.8660) circle(2pt);
\node[ink,font=\footnotesize] at (4.2500,-0.0790){2};
\fill[ink] (3.5000,-0.8660) circle(2pt);
\draw[rust,very thick] (5.0000,-1.7321)--(6.0000,-1.7321);
\fill[ink] (5.0000,-1.7321) circle(2pt);
\draw[ink,fill=sea!10,thick] (6.0000,-1.7321)--(6.5000,-2.5981)--(7.5000,-2.5981)--(7.0000,-1.7321)--(6.0000,-1.7321);
\draw[sea,thick] (6.5000,-2.5981)--(7.0000,-1.7321);
\fill[ink] (6.5000,-2.5981) circle(2pt);
\fill[ink] (7.0000,-1.7321) circle(2pt);
\node[ink,font=\footnotesize] at (6.7500,-0.9451){3};
\fill[ink] (6.0000,-1.7321) circle(2pt);
\draw[rust,very thick] (7.5000,-2.5981)--(8.5000,-2.5981);
\fill[ink] (7.5000,-2.5981) circle(2pt);
\draw[ink,fill=sea!10,thick] (8.5000,-2.5981)--(9.0000,-3.4641)--(10.0000,-3.4641)--(9.5000,-2.5981)--(8.5000,-2.5981);
\draw[sea,thick] (9.0000,-3.4641)--(9.5000,-2.5981);
\fill[ink] (9.0000,-3.4641) circle(2pt);
\fill[ink] (9.5000,-2.5981) circle(2pt);
\node[ink,font=\footnotesize] at (9.2500,-1.8111){4};
\fill[ink] (8.5000,-2.5981) circle(2pt);
\draw[rust,very thick] (10.0000,-3.4641)--(11.0000,-3.4641);
\fill[ink] (10.0000,-3.4641) circle(2pt);
\draw[ink,fill=sea!10,thick] (11.0000,-3.4641)--(12.0000,-3.4641)--(12.5000,-2.5981)--(11.5000,-2.5981)--(11.0000,-3.4641);
\draw[sea,thick] (12.0000,-3.4641)--(11.5000,-2.5981);
\fill[ink] (12.0000,-3.4641) circle(2pt);
\fill[ink] (11.5000,-2.5981) circle(2pt);
\node[ink,font=\footnotesize] at (11.7500,-1.8111){5};
\fill[ink] (11.0000,-3.4641) circle(2pt);
\draw[rust,very thick] (12.5000,-2.5981)--(13.5000,-2.5981);
\fill[ink] (12.5000,-2.5981) circle(2pt);
\draw[ink,fill=sea!10,thick] (13.5000,-2.5981)--(14.5000,-2.5981)--(15.0000,-1.7321)--(14.0000,-1.7321)--(13.5000,-2.5981);
\draw[sea,thick] (14.5000,-2.5981)--(14.0000,-1.7321);
\fill[ink] (14.5000,-2.5981) circle(2pt);
\fill[ink] (14.0000,-1.7321) circle(2pt);
\node[ink,font=\footnotesize] at (14.2500,-0.9451){6};
\fill[ink] (13.5000,-2.5981) circle(2pt);
\draw[rust,very thick] (15.0000,-1.7321)--(16.0000,-1.7321);
\fill[ink] (15.0000,-1.7321) circle(2pt);
\draw[ink,fill=sea!10,thick] (16.0000,-1.7321)--(17.0000,-1.7321)--(17.5000,-0.8660)--(16.5000,-0.8660)--(16.0000,-1.7321);
\draw[sea,thick] (17.0000,-1.7321)--(16.5000,-0.8660);
\fill[ink] (17.0000,-1.7321) circle(2pt);
\fill[ink] (16.5000,-0.8660) circle(2pt);
\node[ink,font=\footnotesize] at (16.7500,-0.0790){7};
\fill[ink] (16.0000,-1.7321) circle(2pt);
\draw[rust,very thick] (17.5000,-0.8660)--(18.5000,-0.8660);
\fill[ink] (17.5000,-0.8660) circle(2pt);
\draw[ink,fill=sea!10,thick] (18.5000,-0.8660)--(19.5000,-0.8660)--(20.0000,-0.0000)--(19.0000,-0.0000)--(18.5000,-0.8660);
\draw[sea,thick] (19.5000,-0.8660)--(19.0000,-0.0000);
\fill[ink] (19.5000,-0.8660) circle(2pt);
\fill[ink] (19.0000,-0.0000) circle(2pt);
\node[ink,font=\footnotesize] at (19.2500,0.7870){8};
\fill[ink] (18.5000,-0.8660) circle(2pt);
\draw[rust,very thick] (20.0000,-0.0000)--(21.0000,-0.0000);
\fill[ink] (20.0000,-0.0000) circle(2pt);
\fill[rust] (21.0000,-0.0000) circle(3.1pt);
\draw[rust,very thick] (-0.0000,-5.8000)--(1.0000,-5.8000);
\fill[rust] (-0.0000,-5.8000) circle(3.1pt);
\draw[ink,fill=sea!10,thick] (1.0000,-5.8000)--(1.5000,-6.6660)--(2.5000,-6.6660)--(2.0000,-5.8000)--(1.0000,-5.8000);
\draw[sea,thick] (1.5000,-6.6660)--(2.0000,-5.8000);
\fill[ink] (1.5000,-6.6660) circle(2pt);
\fill[ink] (2.0000,-5.8000) circle(2pt);
\node[ink,font=\footnotesize] at (1.7500,-5.0130){1};
\fill[ink] (1.0000,-5.8000) circle(2pt);
\draw[rust,very thick] (2.5000,-6.6660)--(3.0000,-7.5321);
\fill[ink] (2.5000,-6.6660) circle(2pt);
\draw[ink,fill=sea!10,thick] (3.0000,-7.5321)--(3.5000,-8.3981)--(4.5000,-8.3981)--(4.0000,-7.5321)--(3.0000,-7.5321);
\draw[sea,thick] (3.5000,-8.3981)--(4.0000,-7.5321);
\fill[ink] (3.5000,-8.3981) circle(2pt);
\fill[ink] (4.0000,-7.5321) circle(2pt);
\node[ink,font=\footnotesize] at (3.7500,-6.7451){2};
\fill[ink] (3.0000,-7.5321) circle(2pt);
\draw[rust,very thick] (4.5000,-8.3981)--(5.0000,-9.2641);
\fill[ink] (4.5000,-8.3981) circle(2pt);
\draw[ink,fill=sea!10,thick] (5.0000,-9.2641)--(5.5000,-10.1301)--(6.5000,-10.1301)--(6.0000,-9.2641)--(5.0000,-9.2641);
\draw[sea,thick] (5.5000,-10.1301)--(6.0000,-9.2641);
\fill[ink] (5.5000,-10.1301) circle(2pt);
\fill[ink] (6.0000,-9.2641) circle(2pt);
\node[ink,font=\footnotesize] at (5.7500,-8.4771){3};
\fill[ink] (5.0000,-9.2641) circle(2pt);
\draw[rust,very thick] (6.5000,-10.1301)--(7.0000,-10.9962);
\fill[ink] (6.5000,-10.1301) circle(2pt);
\draw[ink,fill=sea!10,thick] (7.0000,-10.9962)--(7.5000,-11.8622)--(8.5000,-11.8622)--(8.0000,-10.9962)--(7.0000,-10.9962);
\draw[sea,thick] (7.5000,-11.8622)--(8.0000,-10.9962);
\fill[ink] (7.5000,-11.8622) circle(2pt);
\fill[ink] (8.0000,-10.9962) circle(2pt);
\node[ink,font=\footnotesize] at (7.7500,-10.2092){4};
\fill[ink] (7.0000,-10.9962) circle(2pt);
\draw[rust,very thick] (8.5000,-11.8622)--(9.5000,-11.8622);
\fill[ink] (8.5000,-11.8622) circle(2pt);
\draw[ink,fill=sea!10,thick] (9.5000,-11.8622)--(10.5000,-11.8622)--(11.0000,-10.9962)--(10.0000,-10.9962)--(9.5000,-11.8622);
\draw[sea,thick] (10.5000,-11.8622)--(10.0000,-10.9962);
\fill[ink] (10.5000,-11.8622) circle(2pt);
\fill[ink] (10.0000,-10.9962) circle(2pt);
\node[ink,font=\footnotesize] at (10.2500,-10.2092){5};
\fill[ink] (9.5000,-11.8622) circle(2pt);
\draw[rust,very thick] (11.0000,-10.9962)--(11.5000,-10.1301);
\fill[ink] (11.0000,-10.9962) circle(2pt);
\draw[ink,fill=sea!10,thick] (11.5000,-10.1301)--(12.5000,-10.1301)--(13.0000,-9.2641)--(12.0000,-9.2641)--(11.5000,-10.1301);
\draw[sea,thick] (12.5000,-10.1301)--(12.0000,-9.2641);
\fill[ink] (12.5000,-10.1301) circle(2pt);
\fill[ink] (12.0000,-9.2641) circle(2pt);
\node[ink,font=\footnotesize] at (12.2500,-8.4771){6};
\fill[ink] (11.5000,-10.1301) circle(2pt);
\draw[rust,very thick] (13.0000,-9.2641)--(13.5000,-8.3981);
\fill[ink] (13.0000,-9.2641) circle(2pt);
\draw[ink,fill=sea!10,thick] (13.5000,-8.3981)--(14.5000,-8.3981)--(15.0000,-7.5321)--(14.0000,-7.5321)--(13.5000,-8.3981);
\draw[sea,thick] (14.5000,-8.3981)--(14.0000,-7.5321);
\fill[ink] (14.5000,-8.3981) circle(2pt);
\fill[ink] (14.0000,-7.5321) circle(2pt);
\node[ink,font=\footnotesize] at (14.2500,-6.7451){7};
\fill[ink] (13.5000,-8.3981) circle(2pt);
\draw[rust,very thick] (15.0000,-7.5321)--(16.0000,-7.5321);
\fill[ink] (15.0000,-7.5321) circle(2pt);
\draw[ink,fill=sea!10,thick] (16.0000,-7.5321)--(17.0000,-7.5321)--(17.5000,-6.6660)--(16.5000,-6.6660)--(16.0000,-7.5321);
\draw[sea,thick] (17.0000,-7.5321)--(16.5000,-6.6660);
\fill[ink] (17.0000,-7.5321) circle(2pt);
\fill[ink] (16.5000,-6.6660) circle(2pt);
\node[ink,font=\footnotesize] at (16.7500,-5.8790){8};
\fill[ink] (16.0000,-7.5321) circle(2pt);
\draw[rust,very thick] (17.5000,-6.6660)--(18.5000,-6.6660);
\fill[ink] (17.5000,-6.6660) circle(2pt);
\draw[ink,fill=sea!10,thick] (18.5000,-6.6660)--(19.5000,-6.6660)--(20.0000,-5.8000)--(19.0000,-5.8000)--(18.5000,-6.6660);
\draw[sea,thick] (19.5000,-6.6660)--(19.0000,-5.8000);
\fill[ink] (19.5000,-6.6660) circle(2pt);
\fill[ink] (19.0000,-5.8000) circle(2pt);
\node[ink,font=\footnotesize] at (19.2500,-5.0130){9};
\fill[ink] (18.5000,-6.6660) circle(2pt);
\draw[rust,very thick] (20.0000,-5.8000)--(21.0000,-5.8000);
\fill[ink] (20.0000,-5.8000) circle(2pt);
\fill[rust] (21.0000,-5.8000) circle(3.1pt);
\node[sea] at (10.5000,0.0800){Eight diamonds $\cdot$ nine straight connectors};
\node[sea] at (10.5000,-5.8000){Nine diamonds $\cdot$ five tilted connectors};
\end{tikzpicture}%
}
\caption{Two blocks with displacement $21e_0$. The first four diamonds descend and all others ascend. In the nine-diamond block the connectors immediately after diamonds 1, 2, 3, 5 and 6 are tilted.}\label{fig:blocks}
\end{figure}

Each diamond advances $3/2$ horizontally. A tilted connector advances $1/2$ and changes the row by one. In the lower route the first three tilted connectors descend and the last two ascend. Thus there are seven steps down and seven up. In the upper route four go each way. Both displacements equal $21e_0$ since
\[
 8(3/2)+9=21,\qquad 9(3/2)+5+5(1/2)=21 .
\]
\begin{figure}[tbp]
\centering
\resizebox{.64\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round,scale=0.79]
\draw[rust,thin,dashed] (10.0000,-1.7321)--(10.0000,-3.4000);
\draw[rust,thin,dashed] (3.0000,-1.7321)--(3.0000,-3.4000);
\draw[rust,very thick] (0.0000,0.0000)--(1.0000,0.0000);
\fill[rust] (0.0000,0.0000) circle(3.565pt);
\draw[ink,fill=sea!10,thick] (1.0000,0.0000)--(1.5000,-0.8660)--(2.5000,-0.8660)--(2.0000,0.0000)--(1.0000,0.0000);
\draw[sea,thick] (1.5000,-0.8660)--(2.0000,0.0000);
\fill[ink] (1.5000,-0.8660) circle(2.3pt);
\fill[ink] (2.0000,0.0000) circle(2.3pt);
\fill[ink] (1.0000,0.0000) circle(2.3pt);
\draw[rust,very thick] (2.5000,-0.8660)--(3.0000,-1.7321);
\fill[ink] (2.5000,-0.8660) circle(2.3pt);
\draw[ink,fill=sea!10,thick] (3.0000,-1.7321)--(3.5000,-2.5981)--(4.5000,-2.5981)--(4.0000,-1.7321)--(3.0000,-1.7321);
\draw[sea,thick] (3.5000,-2.5981)--(4.0000,-1.7321);
\fill[ink] (3.5000,-2.5981) circle(2.3pt);
\fill[ink] (4.0000,-1.7321) circle(2.3pt);
\fill[ink] (3.0000,-1.7321) circle(2.3pt);
\draw[rust,very thick] (4.5000,-2.5981)--(5.0000,-3.4641);
\fill[ink] (4.5000,-2.5981) circle(2.3pt);
\fill[rust] (5.0000,-3.4641) circle(3.565pt);
\node[sea,anchor=base] at (2.5000,0.6000){Straight start};
\node[rust] at (3.0000,-3.7000){Same site};
\draw[rust,very thick] (7.0000,0.0000)--(7.5000,-0.8660);
\fill[rust] (7.0000,0.0000) circle(3.565pt);
\draw[ink,fill=sea!10,thick] (7.5000,-0.8660)--(8.0000,-1.7321)--(9.0000,-1.7321)--(8.5000,-0.8660)--(7.5000,-0.8660);
\draw[sea,thick] (8.0000,-1.7321)--(8.5000,-0.8660);
\fill[ink] (8.0000,-1.7321) circle(2.3pt);
\fill[ink] (8.5000,-0.8660) circle(2.3pt);
\fill[ink] (7.5000,-0.8660) circle(2.3pt);
\draw[rust,very thick] (9.0000,-1.7321)--(10.0000,-1.7321);
\fill[ink] (9.0000,-1.7321) circle(2.3pt);
\draw[ink,fill=sea!10,thick] (10.0000,-1.7321)--(10.5000,-2.5981)--(11.5000,-2.5981)--(11.0000,-1.7321)--(10.0000,-1.7321);
\draw[sea,thick] (10.5000,-2.5981)--(11.0000,-1.7321);
\fill[ink] (10.5000,-2.5981) circle(2.3pt);
\fill[ink] (11.0000,-1.7321) circle(2.3pt);
\fill[ink] (10.0000,-1.7321) circle(2.3pt);
\draw[rust,very thick] (11.5000,-2.5981)--(12.0000,-3.4641);
\fill[ink] (11.5000,-2.5981) circle(2.3pt);
\fill[rust] (12.0000,-3.4641) circle(3.565pt);
\node[sea,anchor=base] at (9.5000,0.6000){Tilted start};
\node[rust] at (10.0000,-3.7000){Same site};
\end{tikzpicture}%
}
\caption{Two possible starts for the nine-diamond block. Exchanging the first two orange steps changes the first bond while leaving the second diamond and the rest of the block fixed.}\label{fig:starts}
\end{figure}

Use $t$ blocks, always nine diamonds at either end. Build each end outward from its center, reading the far block backwards when traversing the wire. Adjacent blocks share one horizontal connector. With $j$ nine-diamond blocks in the middle the displacement and count are
\[
 21t-(t-1)=20t+1,\qquad
 18+8(t-2)+j=L+j,\qquad L=8t+2 .
\]
Hence $0\le j\le t-2$ is available. For $t\ge12$ and $\delta<1/32$, $3h\le3\delta L<t-2$, covering all three required lengths.

\subsection{Absence of unintended edges}

The lengths are correct, but two wires leaving a center at $60^\circ$ would make their first sites neighbors if both started straight. In the rotated triple $(0,1,3)$ we tilt the start on ray zero and leave the other two starts straight (\Cref{fig:starts,fig:junction}). Omit unused arms. We check the distances first along a wire and then between wires.

\paragraph{On a single wire.}
All steps advance horizontally in the wire's frame, even when reading the far block backwards after a half-turn. Nonconsecutive diamonds are separated by at least $1/2+3/2+1/2>1$ horizontally.

For consecutive diamonds, look along the connector between them. Its direction is one of the two steps of \emph{each} diamond (\Cref{fig:blocks,fig:starts}). Both steps have positive projection on the connector, so only the two tips attain the minimum separation of one. The same argument applies to the center and its first diamond.

\begin{figure}[!htbp]
\centering
\resizebox{.77\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round,scale=0.32]
\draw[ink!40,thin,dashed] (0.0000,0.0000)--(-21.0000,0.0000);
\draw[ink!40,thin,dashed] (0.0000,0.0000)--(10.5000,18.1865);
\draw[ink!40,thin,dashed] (0.0000,0.0000)--(21.0000,0.0000);
\draw[rust,very thick] (0.0000,0.0000)--(0.5000,-0.8660);
\fill[rust] (0.0000,0.0000) circle(5pt);
\draw[ink,fill=sea!10,thick] (0.5000,-0.8660)--(1.0000,-1.7321)--(2.0000,-1.7321)--(1.5000,-0.8660)--(0.5000,-0.8660);
\draw[sea,thick] (1.0000,-1.7321)--(1.5000,-0.8660);
\fill[ink] (1.0000,-1.7321) circle(1.12pt);
\fill[ink] (1.5000,-0.8660) circle(1.12pt);
\fill[ink] (0.5000,-0.8660) circle(1.12pt);
\draw[rust,very thick] (2.0000,-1.7321)--(3.0000,-1.7321);
\fill[ink] (2.0000,-1.7321) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (3.0000,-1.7321)--(3.5000,-2.5981)--(4.5000,-2.5981)--(4.0000,-1.7321)--(3.0000,-1.7321);
\draw[sea,thick] (3.5000,-2.5981)--(4.0000,-1.7321);
\fill[ink] (3.5000,-2.5981) circle(1.12pt);
\fill[ink] (4.0000,-1.7321) circle(1.12pt);
\fill[ink] (3.0000,-1.7321) circle(1.12pt);
\draw[rust,very thick] (4.5000,-2.5981)--(5.0000,-3.4641);
\fill[ink] (4.5000,-2.5981) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (5.0000,-3.4641)--(5.5000,-4.3301)--(6.5000,-4.3301)--(6.0000,-3.4641)--(5.0000,-3.4641);
\draw[sea,thick] (5.5000,-4.3301)--(6.0000,-3.4641);
\fill[ink] (5.5000,-4.3301) circle(1.12pt);
\fill[ink] (6.0000,-3.4641) circle(1.12pt);
\fill[ink] (5.0000,-3.4641) circle(1.12pt);
\draw[rust,very thick] (6.5000,-4.3301)--(7.0000,-5.1962);
\fill[ink] (6.5000,-4.3301) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (7.0000,-5.1962)--(7.5000,-6.0622)--(8.5000,-6.0622)--(8.0000,-5.1962)--(7.0000,-5.1962);
\draw[sea,thick] (7.5000,-6.0622)--(8.0000,-5.1962);
\fill[ink] (7.5000,-6.0622) circle(1.12pt);
\fill[ink] (8.0000,-5.1962) circle(1.12pt);
\fill[ink] (7.0000,-5.1962) circle(1.12pt);
\draw[rust,very thick] (8.5000,-6.0622)--(9.5000,-6.0622);
\fill[ink] (8.5000,-6.0622) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (9.5000,-6.0622)--(10.5000,-6.0622)--(11.0000,-5.1962)--(10.0000,-5.1962)--(9.5000,-6.0622);
\draw[sea,thick] (10.5000,-6.0622)--(10.0000,-5.1962);
\fill[ink] (10.5000,-6.0622) circle(1.12pt);
\fill[ink] (10.0000,-5.1962) circle(1.12pt);
\fill[ink] (9.5000,-6.0622) circle(1.12pt);
\draw[rust,very thick] (11.0000,-5.1962)--(11.5000,-4.3301);
\fill[ink] (11.0000,-5.1962) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (11.5000,-4.3301)--(12.5000,-4.3301)--(13.0000,-3.4641)--(12.0000,-3.4641)--(11.5000,-4.3301);
\draw[sea,thick] (12.5000,-4.3301)--(12.0000,-3.4641);
\fill[ink] (12.5000,-4.3301) circle(1.12pt);
\fill[ink] (12.0000,-3.4641) circle(1.12pt);
\fill[ink] (11.5000,-4.3301) circle(1.12pt);
\draw[rust,very thick] (13.0000,-3.4641)--(13.5000,-2.5981);
\fill[ink] (13.0000,-3.4641) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (13.5000,-2.5981)--(14.5000,-2.5981)--(15.0000,-1.7321)--(14.0000,-1.7321)--(13.5000,-2.5981);
\draw[sea,thick] (14.5000,-2.5981)--(14.0000,-1.7321);
\fill[ink] (14.5000,-2.5981) circle(1.12pt);
\fill[ink] (14.0000,-1.7321) circle(1.12pt);
\fill[ink] (13.5000,-2.5981) circle(1.12pt);
\draw[rust,very thick] (15.0000,-1.7321)--(16.0000,-1.7321);
\fill[ink] (15.0000,-1.7321) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (16.0000,-1.7321)--(17.0000,-1.7321)--(17.5000,-0.8660)--(16.5000,-0.8660)--(16.0000,-1.7321);
\draw[sea,thick] (17.0000,-1.7321)--(16.5000,-0.8660);
\fill[ink] (17.0000,-1.7321) circle(1.12pt);
\fill[ink] (16.5000,-0.8660) circle(1.12pt);
\fill[ink] (16.0000,-1.7321) circle(1.12pt);
\draw[rust,very thick] (17.5000,-0.8660)--(18.5000,-0.8660);
\fill[ink] (17.5000,-0.8660) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (18.5000,-0.8660)--(19.5000,-0.8660)--(20.0000,-0.0000)--(19.0000,-0.0000)--(18.5000,-0.8660);
\draw[sea,thick] (19.5000,-0.8660)--(19.0000,-0.0000);
\fill[ink] (19.5000,-0.8660) circle(1.12pt);
\fill[ink] (19.0000,-0.0000) circle(1.12pt);
\fill[ink] (18.5000,-0.8660) circle(1.12pt);
\draw[rust,very thick] (20.0000,-0.0000)--(21.0000,-0.0000);
\fill[ink] (20.0000,-0.0000) circle(1.12pt);
\fill[rust] (21.0000,-0.0000) circle(5pt);
\draw[rust,very thick] (0.0000,0.0000)--(0.5000,0.8660);
\fill[rust] (0.0000,0.0000) circle(5pt);
\draw[ink,fill=sea!10,thick] (0.5000,0.8660)--(1.5000,0.8660)--(2.0000,1.7321)--(1.0000,1.7321)--(0.5000,0.8660);
\draw[sea,thick] (1.5000,0.8660)--(1.0000,1.7321);
\fill[ink] (1.5000,0.8660) circle(1.12pt);
\fill[ink] (1.0000,1.7321) circle(1.12pt);
\fill[ink] (0.5000,0.8660) circle(1.12pt);
\draw[rust,very thick] (2.0000,1.7321)--(3.0000,1.7321);
\fill[ink] (2.0000,1.7321) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (3.0000,1.7321)--(4.0000,1.7321)--(4.5000,2.5981)--(3.5000,2.5981)--(3.0000,1.7321);
\draw[sea,thick] (4.0000,1.7321)--(3.5000,2.5981);
\fill[ink] (4.0000,1.7321) circle(1.12pt);
\fill[ink] (3.5000,2.5981) circle(1.12pt);
\fill[ink] (3.0000,1.7321) circle(1.12pt);
\draw[rust,very thick] (4.5000,2.5981)--(5.5000,2.5981);
\fill[ink] (4.5000,2.5981) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (5.5000,2.5981)--(6.5000,2.5981)--(7.0000,3.4641)--(6.0000,3.4641)--(5.5000,2.5981);
\draw[sea,thick] (6.5000,2.5981)--(6.0000,3.4641);
\fill[ink] (6.5000,2.5981) circle(1.12pt);
\fill[ink] (6.0000,3.4641) circle(1.12pt);
\fill[ink] (5.5000,2.5981) circle(1.12pt);
\draw[rust,very thick] (7.0000,3.4641)--(8.0000,3.4641);
\fill[ink] (7.0000,3.4641) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (8.0000,3.4641)--(9.0000,3.4641)--(9.5000,4.3301)--(8.5000,4.3301)--(8.0000,3.4641);
\draw[sea,thick] (9.0000,3.4641)--(8.5000,4.3301);
\fill[ink] (9.0000,3.4641) circle(1.12pt);
\fill[ink] (8.5000,4.3301) circle(1.12pt);
\fill[ink] (8.0000,3.4641) circle(1.12pt);
\draw[rust,very thick] (9.5000,4.3301)--(10.0000,5.1962);
\fill[ink] (9.5000,4.3301) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (10.0000,5.1962)--(10.5000,6.0622)--(10.0000,6.9282)--(9.5000,6.0622)--(10.0000,5.1962);
\draw[sea,thick] (10.5000,6.0622)--(9.5000,6.0622);
\fill[ink] (10.5000,6.0622) circle(1.12pt);
\fill[ink] (9.5000,6.0622) circle(1.12pt);
\fill[ink] (10.0000,5.1962) circle(1.12pt);
\draw[rust,very thick] (10.0000,6.9282)--(9.5000,7.7942);
\fill[ink] (10.0000,6.9282) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (9.5000,7.7942)--(10.0000,8.6603)--(9.5000,9.5263)--(9.0000,8.6603)--(9.5000,7.7942);
\draw[sea,thick] (10.0000,8.6603)--(9.0000,8.6603);
\fill[ink] (10.0000,8.6603) circle(1.12pt);
\fill[ink] (9.0000,8.6603) circle(1.12pt);
\fill[ink] (9.5000,7.7942) circle(1.12pt);
\draw[rust,very thick] (9.5000,9.5263)--(9.0000,10.3923);
\fill[ink] (9.5000,9.5263) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (9.0000,10.3923)--(9.5000,11.2583)--(9.0000,12.1244)--(8.5000,11.2583)--(9.0000,10.3923);
\draw[sea,thick] (9.5000,11.2583)--(8.5000,11.2583);
\fill[ink] (9.5000,11.2583) circle(1.12pt);
\fill[ink] (8.5000,11.2583) circle(1.12pt);
\fill[ink] (9.0000,10.3923) circle(1.12pt);
\draw[rust,very thick] (9.0000,12.1244)--(9.5000,12.9904);
\fill[ink] (9.0000,12.1244) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (9.5000,12.9904)--(10.0000,13.8564)--(9.5000,14.7224)--(9.0000,13.8564)--(9.5000,12.9904);
\draw[sea,thick] (10.0000,13.8564)--(9.0000,13.8564);
\fill[ink] (10.0000,13.8564) circle(1.12pt);
\fill[ink] (9.0000,13.8564) circle(1.12pt);
\fill[ink] (9.5000,12.9904) circle(1.12pt);
\draw[rust,very thick] (9.5000,14.7224)--(10.0000,15.5885);
\fill[ink] (9.5000,14.7224) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (10.0000,15.5885)--(10.5000,16.4545)--(10.0000,17.3205)--(9.5000,16.4545)--(10.0000,15.5885);
\draw[sea,thick] (10.5000,16.4545)--(9.5000,16.4545);
\fill[ink] (10.5000,16.4545) circle(1.12pt);
\fill[ink] (9.5000,16.4545) circle(1.12pt);
\fill[ink] (10.0000,15.5885) circle(1.12pt);
\draw[rust,very thick] (10.0000,17.3205)--(10.5000,18.1865);
\fill[ink] (10.0000,17.3205) circle(1.12pt);
\fill[rust] (10.5000,18.1865) circle(5pt);
\draw[rust,very thick] (0.0000,0.0000)--(-1.0000,0.0000);
\fill[rust] (0.0000,0.0000) circle(5pt);
\draw[ink,fill=sea!10,thick] (-1.0000,0.0000)--(-1.5000,0.8660)--(-2.5000,0.8660)--(-2.0000,0.0000)--(-1.0000,0.0000);
\draw[sea,thick] (-1.5000,0.8660)--(-2.0000,0.0000);
\fill[ink] (-1.5000,0.8660) circle(1.12pt);
\fill[ink] (-2.0000,0.0000) circle(1.12pt);
\fill[ink] (-1.0000,0.0000) circle(1.12pt);
\draw[rust,very thick] (-2.5000,0.8660)--(-3.0000,1.7321);
\fill[ink] (-2.5000,0.8660) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-3.0000,1.7321)--(-3.5000,2.5981)--(-4.5000,2.5981)--(-4.0000,1.7321)--(-3.0000,1.7321);
\draw[sea,thick] (-3.5000,2.5981)--(-4.0000,1.7321);
\fill[ink] (-3.5000,2.5981) circle(1.12pt);
\fill[ink] (-4.0000,1.7321) circle(1.12pt);
\fill[ink] (-3.0000,1.7321) circle(1.12pt);
\draw[rust,very thick] (-4.5000,2.5981)--(-5.0000,3.4641);
\fill[ink] (-4.5000,2.5981) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-5.0000,3.4641)--(-5.5000,4.3301)--(-6.5000,4.3301)--(-6.0000,3.4641)--(-5.0000,3.4641);
\draw[sea,thick] (-5.5000,4.3301)--(-6.0000,3.4641);
\fill[ink] (-5.5000,4.3301) circle(1.12pt);
\fill[ink] (-6.0000,3.4641) circle(1.12pt);
\fill[ink] (-5.0000,3.4641) circle(1.12pt);
\draw[rust,very thick] (-6.5000,4.3301)--(-7.0000,5.1962);
\fill[ink] (-6.5000,4.3301) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-7.0000,5.1962)--(-7.5000,6.0622)--(-8.5000,6.0622)--(-8.0000,5.1962)--(-7.0000,5.1962);
\draw[sea,thick] (-7.5000,6.0622)--(-8.0000,5.1962);
\fill[ink] (-7.5000,6.0622) circle(1.12pt);
\fill[ink] (-8.0000,5.1962) circle(1.12pt);
\fill[ink] (-7.0000,5.1962) circle(1.12pt);
\draw[rust,very thick] (-8.5000,6.0622)--(-9.5000,6.0622);
\fill[ink] (-8.5000,6.0622) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-9.5000,6.0622)--(-10.5000,6.0622)--(-11.0000,5.1962)--(-10.0000,5.1962)--(-9.5000,6.0622);
\draw[sea,thick] (-10.5000,6.0622)--(-10.0000,5.1962);
\fill[ink] (-10.5000,6.0622) circle(1.12pt);
\fill[ink] (-10.0000,5.1962) circle(1.12pt);
\fill[ink] (-9.5000,6.0622) circle(1.12pt);
\draw[rust,very thick] (-11.0000,5.1962)--(-11.5000,4.3301);
\fill[ink] (-11.0000,5.1962) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-11.5000,4.3301)--(-12.5000,4.3301)--(-13.0000,3.4641)--(-12.0000,3.4641)--(-11.5000,4.3301);
\draw[sea,thick] (-12.5000,4.3301)--(-12.0000,3.4641);
\fill[ink] (-12.5000,4.3301) circle(1.12pt);
\fill[ink] (-12.0000,3.4641) circle(1.12pt);
\fill[ink] (-11.5000,4.3301) circle(1.12pt);
\draw[rust,very thick] (-13.0000,3.4641)--(-13.5000,2.5981);
\fill[ink] (-13.0000,3.4641) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-13.5000,2.5981)--(-14.5000,2.5981)--(-15.0000,1.7321)--(-14.0000,1.7321)--(-13.5000,2.5981);
\draw[sea,thick] (-14.5000,2.5981)--(-14.0000,1.7321);
\fill[ink] (-14.5000,2.5981) circle(1.12pt);
\fill[ink] (-14.0000,1.7321) circle(1.12pt);
\fill[ink] (-13.5000,2.5981) circle(1.12pt);
\draw[rust,very thick] (-15.0000,1.7321)--(-16.0000,1.7321);
\fill[ink] (-15.0000,1.7321) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-16.0000,1.7321)--(-17.0000,1.7321)--(-17.5000,0.8660)--(-16.5000,0.8660)--(-16.0000,1.7321);
\draw[sea,thick] (-17.0000,1.7321)--(-16.5000,0.8660);
\fill[ink] (-17.0000,1.7321) circle(1.12pt);
\fill[ink] (-16.5000,0.8660) circle(1.12pt);
\fill[ink] (-16.0000,1.7321) circle(1.12pt);
\draw[rust,very thick] (-17.5000,0.8660)--(-18.5000,0.8660);
\fill[ink] (-17.5000,0.8660) circle(1.12pt);
\draw[ink,fill=sea!10,thick] (-18.5000,0.8660)--(-19.5000,0.8660)--(-20.0000,0.0000)--(-19.0000,0.0000)--(-18.5000,0.8660);
\draw[sea,thick] (-19.5000,0.8660)--(-19.0000,0.0000);
\fill[ink] (-19.5000,0.8660) circle(1.12pt);
\fill[ink] (-19.0000,0.0000) circle(1.12pt);
\fill[ink] (-18.5000,0.8660) circle(1.12pt);
\draw[rust,very thick] (-20.0000,0.0000)--(-21.0000,0.0000);
\fill[ink] (-20.0000,0.0000) circle(1.12pt);
\fill[rust] (-21.0000,0.0000) circle(5pt);
\fill[purple] (0.0000,0.0000) circle(7pt);
\node[ink] at (-20.0000,-1.7000){$e_3$};
\node[ink] at (20.0000,1.7000){$e_0$};
\node[ink] at (8.6000,18.0000){$e_1$};
\draw[purple,dashed] (-2.8000,-3.0000)--(3.8000,-3.0000)--(3.8000,3.0000)--(-2.8000,3.0000)--(-2.8000,-3.0000);
\begin{scope}[shift={(-15,14)},scale=2.35]
\fill[ink!25] (-3.0000,1.7321) circle(0.88pt);
\fill[ink!25] (-2.5000,2.5981) circle(0.88pt);
\fill[ink!25] (-3.0000,0.0000) circle(0.88pt);
\fill[ink!25] (-2.5000,0.8660) circle(0.88pt);
\fill[ink!25] (-2.0000,1.7321) circle(0.88pt);
\fill[ink!25] (-1.5000,2.5981) circle(0.88pt);
\fill[ink!25] (-3.0000,-1.7321) circle(0.88pt);
\fill[ink!25] (-2.5000,-0.8660) circle(0.88pt);
\fill[ink!25] (-2.0000,0.0000) circle(0.88pt);
\fill[ink!25] (-1.5000,0.8660) circle(0.88pt);
\fill[ink!25] (-1.0000,1.7321) circle(0.88pt);
\fill[ink!25] (-0.5000,2.5981) circle(0.88pt);
\fill[ink!25] (-2.5000,-2.5981) circle(0.88pt);
\fill[ink!25] (-2.0000,-1.7321) circle(0.88pt);
\fill[ink!25] (-1.5000,-0.8660) circle(0.88pt);
\fill[ink!25] (-1.0000,0.0000) circle(0.88pt);
\fill[ink!25] (-0.5000,0.8660) circle(0.88pt);
\fill[ink!25] (0.0000,1.7321) circle(0.88pt);
\fill[ink!25] (0.5000,2.5981) circle(0.88pt);
\fill[ink!25] (-1.5000,-2.5981) circle(0.88pt);
\fill[ink!25] (-1.0000,-1.7321) circle(0.88pt);
\fill[ink!25] (-0.5000,-0.8660) circle(0.88pt);
\fill[ink!25] (0.0000,0.0000) circle(0.88pt);
\fill[ink!25] (0.5000,0.8660) circle(0.88pt);
\fill[ink!25] (1.0000,1.7321) circle(0.88pt);
\fill[ink!25] (1.5000,2.5981) circle(0.88pt);
\fill[ink!25] (-0.5000,-2.5981) circle(0.88pt);
\fill[ink!25] (-0.0000,-1.7321) circle(0.88pt);
\fill[ink!25] (0.5000,-0.8660) circle(0.88pt);
\fill[ink!25] (1.0000,0.0000) circle(0.88pt);
\fill[ink!25] (1.5000,0.8660) circle(0.88pt);
\fill[ink!25] (2.0000,1.7321) circle(0.88pt);
\fill[ink!25] (2.5000,2.5981) circle(0.88pt);
\fill[ink!25] (0.5000,-2.5981) circle(0.88pt);
\fill[ink!25] (1.0000,-1.7321) circle(0.88pt);
\fill[ink!25] (1.5000,-0.8660) circle(0.88pt);
\fill[ink!25] (2.0000,0.0000) circle(0.88pt);
\fill[ink!25] (2.5000,0.8660) circle(0.88pt);
\fill[ink!25] (3.0000,1.7321) circle(0.88pt);
\fill[ink!25] (1.5000,-2.5981) circle(0.88pt);
\fill[ink!25] (2.0000,-1.7321) circle(0.88pt);
\fill[ink!25] (2.5000,-0.8660) circle(0.88pt);
\fill[ink!25] (3.0000,0.0000) circle(0.88pt);
\fill[ink!25] (2.5000,-2.5981) circle(0.88pt);
\fill[ink!25] (3.0000,-1.7321) circle(0.88pt);
\draw[rust,very thick] (0.0000,0.0000)--(0.5000,-0.8660);
\fill[rust] (0.0000,0.0000) circle(3.3325pt);
\draw[ink,fill=sea!10,thick] (0.5000,-0.8660)--(1.0000,-1.7321)--(2.0000,-1.7321)--(1.5000,-0.8660)--(0.5000,-0.8660);
\draw[sea,thick] (1.0000,-1.7321)--(1.5000,-0.8660);
\fill[ink] (1.0000,-1.7321) circle(2.15pt);
\fill[ink] (1.5000,-0.8660) circle(2.15pt);
\fill[ink] (0.5000,-0.8660) circle(2.15pt);
\draw[rust,very thick] (2.0000,-1.7321)--(3.0000,-1.7321);
\fill[ink] (2.0000,-1.7321) circle(2.15pt);
\fill[rust] (3.0000,-1.7321) circle(3.3325pt);
\draw[rust,very thick] (0.0000,0.0000)--(0.5000,0.8660);
\fill[rust] (0.0000,0.0000) circle(3.3325pt);
\draw[ink,fill=sea!10,thick] (0.5000,0.8660)--(1.5000,0.8660)--(2.0000,1.7321)--(1.0000,1.7321)--(0.5000,0.8660);
\draw[sea,thick] (1.5000,0.8660)--(1.0000,1.7321);
\fill[ink] (1.5000,0.8660) circle(2.15pt);
\fill[ink] (1.0000,1.7321) circle(2.15pt);
\fill[ink] (0.5000,0.8660) circle(2.15pt);
\draw[rust,very thick] (2.0000,1.7321)--(3.0000,1.7321);
\fill[ink] (2.0000,1.7321) circle(2.15pt);
\fill[rust] (3.0000,1.7321) circle(3.3325pt);
\draw[rust,very thick] (0.0000,0.0000)--(-1.0000,0.0000);
\fill[rust] (0.0000,0.0000) circle(3.3325pt);
\draw[ink,fill=sea!10,thick] (-1.0000,0.0000)--(-1.5000,0.8660)--(-2.5000,0.8660)--(-2.0000,0.0000)--(-1.0000,0.0000);
\draw[sea,thick] (-1.5000,0.8660)--(-2.0000,0.0000);
\fill[ink] (-1.5000,0.8660) circle(2.15pt);
\fill[ink] (-2.0000,0.0000) circle(2.15pt);
\fill[ink] (-1.0000,0.0000) circle(2.15pt);
\draw[rust,very thick] (-2.5000,0.8660)--(-3.0000,1.7321);
\fill[ink] (-2.5000,0.8660) circle(2.15pt);
\fill[rust] (-3.0000,1.7321) circle(3.3325pt);
\fill[purple] (0.0000,0.0000) circle(3.3pt);
\node[purple] at (-0.2600,0.5200){$v$};
\end{scope}
\node[ink] at (-15.0000,22.5000){At the center};
\end{tikzpicture}%
}
\caption{At a junction, tilting one initial bond separates the arms whose prescribed directions differ by $60^\circ$. The three bonds incident on $v$ now make pairwise angles of $120^\circ$. The inset shows the first diamond of each arm.}\label{fig:junction}
\end{figure}

\paragraph{At a junction.}
Write $u=x+y/2$ for the horizontal coordinate and $y$ for the row. In the first blocks, excluding the center, the left arm has $u\le-1$ and the other two have $u\ge1/2$. Only the two right arms need a closer look.

The lower arm stays below row zero until it returns at $u=19$ in diamond 9. The upper arm is a straight start rotated by $60^\circ$, sending $(u,y)$ to $(u/2-3y/4,u+y/2)$. Before rotation $1\le u\le21$, $-7\le y\le0$, and $u+y/2$ starts at one and never decreases. Thus after rotation $1/2\le u\le15.75$ and $y\ge1$. The arms are at least two rows apart except on the return to row zero, where their horizontal separation exceeds one.

\paragraph{Farther away.}
All blocks stay within distance seven of their segment. Past the first block a point projects at least 20 along its ray. Even for a $60^\circ$ angle the distance to the other arm is at least $20\sin(60^\circ)-14>1$. Two nonincident mesh segments were at least $\sqrt3/2$ apart before scaling, by the spacing of parallel lattice rows and the fact that unit edges do not cross. After scaling the separation is at least $(20t+1)\sqrt3/2-14>1$. This covers all pairs.

\subsection{An example with contacts on all six sides}

Take a star with six edges of weight three (\Cref{fig:example}). How large is the resulting graph? With $q=15$ the seven tiles have $7(85+84)=1183$ centers. They use $7(84+83)=1169$ path wires, seven links between paths and $6\cdot3=18$ contacts, for a total of $1194$ wires.

\begin{figure}[!htbp]
\centering
\resizebox{.97\linewidth}{!}{%
\begin{tikzpicture}[font=\small,line cap=round,scale=0.832]
\draw[purple,very thick] (-6.0200,0.0000)--(-4.2300,0.0000);
\fill[ink] (-4.2300,0.0000) circle(2.55pt);
\node[text=purple,fill=white,inner sep=1pt,font=\footnotesize] at (-4.9600,0.0000){3};
\draw[purple,very thick] (-6.0200,0.0000)--(-5.1250,1.5502);
\fill[ink] (-5.1250,1.5502) circle(2.55pt);
\node[text=purple,fill=white,inner sep=1pt,font=\footnotesize] at (-5.4900,0.9180){3};
\draw[purple,very thick] (-6.0200,0.0000)--(-6.9150,1.5502);
\fill[ink] (-6.9150,1.5502) circle(2.55pt);
\node[text=purple,fill=white,inner sep=1pt,font=\footnotesize] at (-6.5500,0.9180){3};
\draw[purple,very thick] (-6.0200,0.0000)--(-7.8100,0.0000);
\fill[ink] (-7.8100,0.0000) circle(2.55pt);
\node[text=purple,fill=white,inner sep=1pt,font=\footnotesize] at (-7.0800,0.0000){3};
\draw[purple,very thick] (-6.0200,0.0000)--(-6.9150,-1.5502);
\fill[ink] (-6.9150,-1.5502) circle(2.55pt);
\node[text=purple,fill=white,inner sep=1pt,font=\footnotesize] at (-6.5500,-0.9180){3};
\draw[purple,very thick] (-6.0200,0.0000)--(-5.1250,-1.5502);
\fill[ink] (-5.1250,-1.5502) circle(2.55pt);
\node[text=purple,fill=white,inner sep=1pt,font=\footnotesize] at (-5.4900,-0.9180){3};
\fill[ink] (-6.0200,0.0000) circle(2.75pt);
\node[ink] at (-6.0200,2.3500){Source graph};
\node[ink] at (-6.0200,-2.3700){Six weighted edges};
\draw[ink,->,thick] (-3.8000,0.0000)--(-2.9700,0.0000);
\draw[sea,semithick] (4.9155,-0.3145)--(4.8896,1.0781)--(3.0611,2.0889)--(1.2715,1.0108)--(1.3104,-1.0781)--(3.1389,-2.0889)--(4.8092,-1.0826);
\draw[ink,semithick] (4.7936,-0.2471)--(4.7703,1.0063)--(3.0637,1.9497)--(1.3934,0.9434)--(1.4297,-1.0063)--(3.1363,-1.9497)--(4.8066,-0.9434)--(4.7962,-0.3863);
\draw[rust,ultra thick] (4.7936,-0.2471)--(4.9155,-0.3145);
\draw[sea,semithick] (8.6555,-0.3145)--(8.6296,1.0781)--(6.8011,2.0889)--(5.0115,1.0108)--(5.0504,-1.0781)--(6.8789,-2.0889)--(8.5492,-1.0826);
\draw[ink,semithick] (8.5336,-0.2471)--(8.5103,1.0063)--(6.8037,1.9497)--(5.1334,0.9434)--(5.1697,-1.0063)--(6.8763,-1.9497)--(8.5466,-0.9434)--(8.5362,-0.3863);
\draw[rust,ultra thick] (8.5336,-0.2471)--(8.6555,-0.3145);
\draw[sea,semithick] (6.7855,2.9245)--(6.7596,4.3171)--(4.9311,5.3278)--(3.1415,4.2497)--(3.1804,2.1608)--(5.0089,1.1500)--(6.6792,2.1563);
\draw[ink,semithick] (6.6636,2.9919)--(6.6403,4.2452)--(4.9337,5.1886)--(3.2634,4.1823)--(3.2997,2.2327)--(5.0063,1.2893)--(6.6766,2.2956)--(6.6662,2.8526);
\draw[rust,ultra thick] (6.6636,2.9919)--(6.7855,2.9245);
\draw[sea,semithick] (3.0455,2.9245)--(3.0196,4.3171)--(1.1911,5.3278)--(-0.5985,4.2497)--(-0.5596,2.1608)--(1.2689,1.1500)--(2.9392,2.1563);
\draw[ink,semithick] (2.9236,2.9919)--(2.9003,4.2452)--(1.1937,5.1886)--(-0.4766,4.1823)--(-0.4403,2.2327)--(1.2663,1.2893)--(2.9366,2.2956)--(2.9262,2.8526);
\draw[rust,ultra thick] (2.9236,2.9919)--(3.0455,2.9245);
\draw[sea,semithick] (1.1755,-0.3145)--(1.1496,1.0781)--(-0.6789,2.0889)--(-2.4685,1.0108)--(-2.4296,-1.0781)--(-0.6011,-2.0889)--(1.0692,-1.0826);
\draw[ink,semithick] (1.0536,-0.2471)--(1.0303,1.0063)--(-0.6763,1.9497)--(-2.3466,0.9434)--(-2.3103,-1.0063)--(-0.6037,-1.9497)--(1.0666,-0.9434)--(1.0562,-0.3863);
\draw[rust,ultra thick] (1.0536,-0.2471)--(1.1755,-0.3145);
\draw[sea,semithick] (3.0455,-3.5534)--(3.0196,-2.1608)--(1.1911,-1.1500)--(-0.5985,-2.2282)--(-0.5596,-4.3171)--(1.2689,-5.3278)--(2.9392,-4.3216);
\draw[ink,semithick] (2.9236,-3.4860)--(2.9003,-2.2327)--(1.1937,-1.2893)--(-0.4766,-2.2956)--(-0.4403,-4.2452)--(1.2663,-5.1886)--(2.9366,-4.1823)--(2.9262,-3.6253);
\draw[rust,ultra thick] (2.9236,-3.4860)--(3.0455,-3.5534);
\draw[sea,semithick] (6.7855,-3.5534)--(6.7596,-2.1608)--(4.9311,-1.1500)--(3.1415,-2.2282)--(3.1804,-4.3171)--(5.0089,-5.3278)--(6.6792,-4.3216);
\draw[ink,semithick] (6.6636,-3.4860)--(6.6403,-2.2327)--(4.9337,-1.2893)--(3.2634,-2.2956)--(3.2997,-4.2452)--(5.0063,-5.1886)--(6.6766,-4.1823)--(6.6662,-3.6253);
\draw[rust,ultra thick] (6.6636,-3.4860)--(6.7855,-3.5534);
\draw[purple,very thick] (4.9129,-0.1752)--(5.0348,-0.2426);
\fill[purple] (4.9129,-0.1752) circle(1.25pt);
\fill[purple] (5.0348,-0.2426) circle(1.25pt);
\draw[purple,very thick] (4.9103,-0.0359)--(5.0322,-0.1033);
\fill[purple] (4.9103,-0.0359) circle(1.25pt);
\fill[purple] (5.0322,-0.1033) circle(1.25pt);
\draw[purple,very thick] (4.9078,0.1033)--(5.0297,0.0359);
\fill[purple] (4.9078,0.1033) circle(1.25pt);
\fill[purple] (5.0297,0.0359) circle(1.25pt);
\draw[purple,very thick] (4.1582,1.4825)--(4.2775,1.5543);
\fill[purple] (4.1582,1.4825) circle(1.25pt);
\fill[purple] (4.2775,1.5543) circle(1.25pt);
\draw[purple,very thick] (4.0363,1.5498)--(4.1556,1.6217);
\fill[purple] (4.0363,1.5498) circle(1.25pt);
\fill[purple] (4.1556,1.6217) circle(1.25pt);
\draw[purple,very thick] (3.9144,1.6172)--(4.0337,1.6891);
\fill[purple] (3.9144,1.6172) circle(1.25pt);
\fill[purple] (4.0337,1.6891) circle(1.25pt);
\draw[purple,very thick] (2.3453,1.6577)--(2.3427,1.7969);
\fill[purple] (2.3453,1.6577) circle(1.25pt);
\fill[purple] (2.3427,1.7969) circle(1.25pt);
\draw[purple,very thick] (2.2260,1.5858)--(2.2234,1.7250);
\fill[purple] (2.2260,1.5858) circle(1.25pt);
\fill[purple] (2.2234,1.7250) circle(1.25pt);
\draw[purple,very thick] (2.1066,1.5139)--(2.1040,1.6532);
\fill[purple] (2.1066,1.5139) circle(1.25pt);
\fill[purple] (2.1040,1.6532) circle(1.25pt);
\draw[purple,very thick] (1.2871,0.1752)--(1.1652,0.2426);
\fill[purple] (1.2871,0.1752) circle(1.25pt);
\fill[purple] (1.1652,0.2426) circle(1.25pt);
\draw[purple,very thick] (1.2897,0.0359)--(1.1678,0.1033);
\fill[purple] (1.2897,0.0359) circle(1.25pt);
\fill[purple] (1.1678,0.1033) circle(1.25pt);
\draw[purple,very thick] (1.2922,-0.1033)--(1.1703,-0.0359);
\fill[purple] (1.2922,-0.1033) circle(1.25pt);
\fill[purple] (1.1703,-0.0359) circle(1.25pt);
\draw[purple,very thick] (2.0418,-1.4825)--(1.9225,-1.5543);
\fill[purple] (2.0418,-1.4825) circle(1.25pt);
\fill[purple] (1.9225,-1.5543) circle(1.25pt);
\draw[purple,very thick] (2.1637,-1.5498)--(2.0444,-1.6217);
\fill[purple] (2.1637,-1.5498) circle(1.25pt);
\fill[purple] (2.0444,-1.6217) circle(1.25pt);
\draw[purple,very thick] (2.2856,-1.6172)--(2.1663,-1.6891);
\fill[purple] (2.2856,-1.6172) circle(1.25pt);
\fill[purple] (2.1663,-1.6891) circle(1.25pt);
\draw[purple,very thick] (3.8547,-1.6577)--(3.8573,-1.7969);
\fill[purple] (3.8547,-1.6577) circle(1.25pt);
\fill[purple] (3.8573,-1.7969) circle(1.25pt);
\draw[purple,very thick] (3.9740,-1.5858)--(3.9766,-1.7250);
\fill[purple] (3.9740,-1.5858) circle(1.25pt);
\fill[purple] (3.9766,-1.7250) circle(1.25pt);
\draw[purple,very thick] (4.0934,-1.5139)--(4.0960,-1.6532);
\fill[purple] (4.0934,-1.5139) circle(1.25pt);
\fill[purple] (4.0960,-1.6532) circle(1.25pt);
\node[purple] at (3.1000,0.0000){18 contacts};
\end{tikzpicture}%
}
\caption{Each spoke of weight three gives three separate contacts. No contacts join the outer tiles, even where they face one another. Each thin path represents a sequence of wires.}\label{fig:example}
\end{figure}

For illustration take $t=12$, $L=98$ and $h=2$. In the reduction the desired precision determines $t$. Multiplying each wire count by its length gives the number of diamonds,
\[
 m_{\rm total}=1169\cdot99+7\cdot102+18\cdot104=118{,}317 .
\]
Each diamond contributes four sites and five internal edges. A wire of $m$ diamonds adds $m+1$ connecting edges, giving $1183+4m_{\rm total}=474{,}451$ sites and $6m_{\rm total}+1194=711{,}096$ edges.

\end{document}